\documentclass{amsart}
\usepackage[a4paper,margin=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{url}
\usepackage{xcolor}
\usepackage{hyperref}
    
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\allowdisplaybreaks

\newcommand{\R}{\mathbb R}

\newcommand{\1}{\mathbf 1}

\title{On the eventual nonexistence of planar crescent configurations}
\author{Yifei Wang}
\email{\textcolor{blue}{\href{mailto:yifeiwang.math@gmail.com}{yifeiwang.math@gmail.com}}}
\address{School of Mathematical Sciences and LPMC, Nankai University, Tianjin 300071, China}
\date{}
\begin{document}

\begin{abstract}
Erd\H os conjectured that, for all sufficiently large $n$, no $n$ points in the plane with no three collinear and no four concyclic determine distances of multiplicities $1,2,\ldots,n-1$.
I propose a proof of this conjecture and of a stronger assertion about repeated multiplicities.
For some absolute $c>0$, every sufficiently large set of $n$ points in general position has an interval of $k$ consecutive positive integers containing the multiplicities of at least $k+cn$ distinct distances.
After an algebraic realization of the distance pattern, the argument associates a rotation to each isosceles triangle and expresses its logarithmic height in terms of the relative positions of the three vertices at all places of a number field.
A determinant estimate and a conditional entropy argument then give incompatible bounds for the mean rotation height.
No explicit threshold is obtained.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Place $n$ equally spaced points on a line.
For each $1\le j<n$, exactly $n-j$ pairs lie $j$ steps apart, and different steps give different distances.
The same count holds for points spaced at equal angles along an arc subtending less than $\pi$ radians.
Erd\H os asked how large $n$ can be if these multiplicities are prescribed and both collinear triples and concyclic quadruples are forbidden \cite{Erdos80,Erdos86}.

For a finite set $P\subset\mathbb R^2$ of $n$ points, write $\mathcal D(P)$ for its set of positive distances and put
\[
  D(P)=|\mathcal D(P)|,\qquad
  m_d=\#\bigl\{\{x,y\}\subset P:|x-y|=d\bigr\}
       \quad(d\in\mathcal D(P)).
\]
The set $P$ is in \emph{general position} if no three points are collinear and no four are concyclic.
Following Burt et al.~\cite{Burt}, I call such a set a \emph{planar crescent configuration} if its multiplicities, listed in increasing order, are
\[
                         1,2,\ldots,n-1.
\]
I refer to this list as the \emph{staircase}.
The distances themselves may occur in any order.
Since the entries already sum to $\binom n2$, requiring each of these multiplicities to occur at least once gives the same definition.

My main result is the eventual nonexistence conjecture of Erd\H os \cite{Erdos87,Erdos}.

\begin{theorem}\label{thm:main}
There exists an absolute integer $n_0$ such that for every $n\ge n_0$ there is no planar crescent configuration of size $n$.
\end{theorem}

In my earlier paper~\cite{Wang}, I proved that no planar crescent configuration has nine points.
Together with the constructions reviewed below, this shows that nine is the smallest excluded size.
An exclusion at one size does not give an induction.
For instance, Pomerance's five-point configuration contains an equilateral triangle \cite[pp.~53--54]{Erdos83}, which is not itself a three-point crescent.
Thus the prescribed multiplicities need not survive passage to a subset.
My argument does not determine the least possible $n_0$.

\subsection{Repeated multiplicities}\label{sec:repeated}

If the multiplicities are pairwise distinct, then
\[
                   \binom{D(P)+1}{2}\le \sum_{d\in\mathcal D(P)}m_d
                       =\binom n2.
\]
Thus $D(P)\le n-1$, with equality precisely for the staircase.
Clemen, Dumitrescu and Liu \cite[Section~5]{CDL} constructed arbitrarily large planar sets with pairwise distinct multiplicities and $D(P)<n-1$.
They also realized the staircase by adjoining the center to $n-1$ points spaced at equal angles on an arc subtending less than $\pi/3$.
Every chord is shorter than the radius, so the center contributes a new distance of multiplicity $n-1$.
This example has no three collinear points, but $n-1$ points lie on a circle.

In general position, even the weaker requirement of pairwise distinct multiplicities fails by a linear margin.

\begin{theorem}\label{thm:interval}
There is an absolute constant $c>0$ such that, for all sufficiently large $n$, every set $P$ of $n$ points in the plane in general position admits integers $1\le a\le b$ with
\[
             \#\{d\in\mathcal D(P):a\le m_d\le b\}
                       \ \ge\ b-a+1+cn .
\]
In particular,
\[
             D(P)-\bigl|\{m_d:d\in\mathcal D(P)\}\bigr|\ge cn .
\]
\end{theorem}

Thus one must discard at least $cn$ distance classes to make the remaining multiplicities pairwise distinct.
The interval formulation is useful in the proof.
If the excess on every interval is at most an integer $E=o(n)$ and $r_1\le\cdots\le r_{D(P)}$ are the multiplicities, then $[1,r_j]$ gives $j\le r_j+E$.
Summing $r_j\ge j-E$ over $j>E$ yields $D(P)\le n-1+E$.
I first prove Theorem~\ref{thm:main} for the staircase and then explain in Appendix~\ref{app:stability} how to adapt the proof to Theorem~\ref{thm:interval}.

\subsection{Constructions and related distance problems}\label{sec:background}

Planar examples exist for every $2\le n\le8$.
The cases up to four are elementary.
Erd\H os \cite[p.~52]{Erdos80} described Pomerance's five-point construction and later recorded a six-point example \cite[p.~151]{Erdos86}.
Liu \cite{Liu} and Pal\'asti \cite{Palasti7} independently found seven-point configurations.
Pal\'asti \cite{Palasti8} realized eight points on the triangular lattice.
Burt et al.~\cite{Burt} searched larger patches of the same lattice.

One can instead classify partitions of the edges of the complete graph into equal-length classes.
Up to relabeling, Chen et al.~\cite{Classification} found exactly $3$, $31$ and $6$ realizable \emph{strict distance classes} on four, five and six vertices, respectively.
To rule out nine-point configurations in~\cite{Wang}, I analyzed overlapping six-point subsets and their algebraic extensions without assuming strictness.
My proof of Theorem~\ref{thm:main} uses no finite classification.

The dimension is essential.
In $\mathbb R^d$ the usual general-position conditions exclude $d+1$ points on a hyperplane and $d+2$ points on a sphere.
Burt et al.~\cite{Burt} constructed $n$-point crescents in $\mathbb R^{n-2}$ for $n\ge4$.
Chen \cite{Chen} obtained them in $\mathbb R^3$ for every $n\ge3$ by sampling a helix at equally spaced parameters.
Thus Theorem~\ref{thm:main} and Chen's construction give three as the least ambient dimension for all sufficiently large $n$.
For variants in normed planes, including a stronger general-position condition, see Fish et al.~\cite{Fish}.

For the unrestricted distinct distances problem of Erd\H os \cite{Erdos46}, Guth and Katz \cite{GK} proved $D(P)\gg n/\log n$ in the plane.
For a set in general position, even the distances from one point give $D(P)\ge(n-1)/3$, since each circle contains at most three points of $P$.
Erd\H os, F\"uredi, Pach and Ruzsa \cite{EFPR} constructed sets in general position with $D(P)\le n\exp(C\sqrt{\log n})$ for an absolute $C$.
As Erd\H os observed \cite{Erdos87}, an eventual lower bound $D(P)\ge n$ in general position would imply Theorem~\ref{thm:main}.
My argument uses the distribution of the $m_d$ and does not establish that lower bound.

\subsection{From isosceles triangles to heights}\label{sec:overview}

Suppose that planar crescents exist along a sequence of sizes $n\to\infty$.
The number of ordered quadruples $(p,p',q,q')\in P^4$ with $|p-p'|=|q-q'|>0$ is
\[
          4\sum_{d\in\mathcal D(P)}m_d^2
           =4\sum_{r=1}^{n-1}r^2=\tfrac23 n(n-1)(2n-1).
\]
This is of order $n^3$, consistent with the elementary upper bound $3n^3$ obtained by fixing three endpoints.
To exploit the staircase, I first count repetitions at a single point, called a \emph{pin}.
I return to the quadruples later, restricting the two pairs by the positions of their endpoints.

Let $\mathcal I$ consist of the ordered triples $I=(a,i,j)$ of distinct points with $|a-i|=|a-j|$.
I call $a$ the apex and $i,j$ the leaves.
Szemer\'edi's isosceles triangle argument counts triples by their bases \cite{AB,Erdos75}.
Counting them first by their apices gives a lower bound from the large multiplicities.
Write $d_r(x)$ for the degree of $x$ in the graph formed by the $r$ pairs of the unique distance of multiplicity $r$.
Since $\sum_x d_r(x)=2r$ and $k(k-1)\ge2(k-1)_+$ for nonnegative integers $k$, it follows that
\[
  |\mathcal I|=\sum_{r=1}^{n-1}\sum_{x\in P}d_r(x)(d_r(x)-1)
       \ \ge\ 2\sum_{r=1}^{n-1}(2r-n)_+
       =2\left\lfloor (n-1)^2/4\right\rfloor .
\]
Here $u_+=\max(u,0)$.
A base admits at most two apices on its perpendicular bisector.
Given the apex and one leaf, there are at most two other points on the corresponding circle.
Hence $|\mathcal I|\asymp n^2$, and each two-coordinate marginal of counting measure on $\mathcal I$ is bounded by twice counting measure on ordered pairs.

I call the original distance of a pair, or equivalently its square, its \emph{true label}.
Only the partition into true labels and the general-position conditions need to be preserved.
After fixing two points at $0$ and $1$, these are polynomial sign conditions over $\mathbb Q$.
I may therefore choose real algebraic Cartesian coordinates by transfer over real closed fields \cite{Marker}.
Writing $z_i=x_i+\mathrm i y_i$ and $w_i=x_i-\mathrm i y_i$, I obtain
\[
 |i-j|^2=(z_i-z_j)(w_i-w_j),\qquad
 \lambda_I=\frac{z_i-z_a}{z_j-z_a}=\frac{w_j-w_a}{w_i-w_a}.
\]
In the original plane $\lambda_I$ is the rotation taking the directed segment $aj$ to $ai$.
The two ratios remain equal under every embedding, even when the two coordinates cease to be complex conjugates.

Let $K$ be a number field containing the coordinates and $\mathrm i$.
At a place $v$ of $K$, normalize $|\cdot|_v$ to extend the real or $p$-adic absolute value on $\mathbb Q$ and write $w_v$ for the local degree divided by $[K:\mathbb Q]$.
Let $Z_v,W_v$ denote the respective diameters of the $z$- and $w$-coordinates at $v$.
With the normalization of \cite[Chapter~1]{BG}, set
\[
 h(\alpha)=\sum_v w_v\log\max(1,|\alpha|_v),\qquad
 B=\frac{1}{|\mathcal I|}\sum_{I\in\mathcal I}h(\lambda_I),
 \qquad H=\sum_v w_v\log Z_v .
\]
For each partition, I choose $H$ within one unit of the infimum over its normalized algebraic realizations (Section~\ref{sec:heighttrdeg}).
There is no bound on the degrees or ramification of the fields as $n$ varies.
All logarithms are natural.

To interpret $h(\lambda_I)$ geometrically, define the joint depth of $i$ and $j$ at $v$ by
\[
 l_v(i,j)=-\log\max\left\{
         \frac{|z_i-z_j|_v}{Z_v},\frac{|w_i-w_j|_v}{W_v}\right\}.
\]
Separate translations and rescalings preserve the depth and both rotation ratios. They multiply every product of differences by a common nonzero factor.
Proposition~\ref{prop:angleheight} gives the identity
\begin{equation}\label{eq:intro-rotation}
 h(\lambda_I)=\sum_v w_v\bigl(l_v(i,j)-\min\{l_v(i,a),l_v(j,a)\}\bigr).
\end{equation}
Indeed, the expression in parentheses is $\log\max(1,|\lambda_I|_v)-\log|1-\lambda_I|_v$, and the second term sums to zero by the product formula.
At a finite place the expression is nonnegative.
At an infinite place it is bounded below by $-\log 2$.

\subsection{Bounds for the mean rotation height}\label{sec:strategy}

I need two lower bounds for $B$.
Sections~\ref{sec:line}--\ref{sec:complexcompact} study the configuration under all complex embeddings.
After normalization, the resulting arrays have uniformly bounded covering numbers at every fixed scale, and their limiting distributions on $\mathbb C^2$ have no atoms.
The holomorphic parametrizations of Section~\ref{sec:analyticfamily} then force all but $o(n^2)$ rotations to have height at least a fixed positive power of $\log n$.
In Section~\ref{sec:heightdesign}, I show that many rotations of small height would give low-height linear representations of a positive proportion of the points in terms of boundedly many others.
To obtain these representations, I use walks between leaves followed by linear elimination.
The near-minimality of $H$ rules this out by Lemma~\ref{lem:minimum}.
Together, Theorems~\ref{thm:analyticangle} and~\ref{thm:heightdesign} give, for an absolute $\gamma>0$,
\begin{equation}\label{eq:intro-lower}
                 B\ge(\log n)^\gamma,\qquad B\gg H/(\log n)^2.
\end{equation}

For the upper bound, let $\Delta_v(t)$ be the largest fraction of points in any ball $\{j:l_v(i,j)\ge t\}$ centered at a point $i$ of the configuration.
Write $T_v(\delta)$ for the supremum of the positive depths $t$ with $\Delta_v(t)\ge\delta$, taking zero if there are none.
The determinant estimate of Section~\ref{sec:jointdeficit} bounds the mean contribution to \eqref{eq:intro-rotation} from depths at which both balls centered at the leaves have mass at most $\eta$.
It uses evaluations of the monomials $z^a w^b$ on a random sample of points.
The distinct distance bound of Pach and de Zeeuw \cite{PdZ} controls the probability that this determinant vanishes.
By Corollary~\ref{cor:heavyiso}, the error in retaining only the large balls is
\[
                  O\bigl(1+H\sqrt\eta+\eta\log(1/\eta)\bigr).
\]
For $\eta=(\log n)^{-6}$ this is $o(B)$ by \eqref{eq:intro-lower}.
At each remaining depth there are at most $n^2\Delta_v(t)$ ordered pairs of nearby leaves and at most two apices per pair.
Consequently
\begin{equation}\label{eq:intro-upper}
           B\ll\sum_v w_v\int_0^{T_v(\eta)}\Delta_v(t)\,dt+o(B).
\end{equation}

Put $A_\delta=\sum_v w_v T_v(\delta)$.
For fixed $\delta>0$, Sections~\ref{sec:graphrotations}--\ref{sec:deepcriterion} give $A_\delta=o(B)$ (Corollary~\ref{cor:fixedvanish}).
At finite places the proof finds subsets whose coordinates agree simultaneously to increasing depths.
Two distinct rotations would then be close at many places, and the product formula for their difference bounds the total depth of this agreement.
At infinity the absence of atoms suffices.
This argument gives no rate as $\delta\downarrow0$.

For shrinking masses, Theorem~\ref{thm:sumtest} gives an absolute $\xi>0$ such that for every sequence of integers $b\to\infty$ with $b\le6\log\log n$,
\begin{equation}\label{eq:intro-saving}
                    A_{e^{-b-1}}\le B e^{(1-\xi)b}
                    \qquad\text{for all sufficiently large }n .
\end{equation}
At depths where $e^{-b-1}\le\Delta_v(t)\le e^{-b}$ the integral in \eqref{eq:intro-upper}, summed with its weights, is at most $e^{-b} A_{e^{-b-1}}$.
The resulting bound $B e^{-\xi b}$ is summable in $b$.
Section~\ref{sec:finalstep} first uses the fixed-mass estimate up to a fixed index and then lets that index tend to infinity.
This yields the contradiction $B=o(B)$.

\subsection{Why the places must be treated together}\label{sec:entropyoverview}

As the field varies, the number of places contributing to $A_\delta$ may grow. The proof of \eqref{eq:intro-saving} exploits the fact that all places see the same partition into true labels.
I develop the approach to pinned distances and valuations in \cite{Earlier}, reproducing the finite-place argument in Section~\ref{sec:topgap}.

To see the constraint this imposes, partition $P$ into $r$ parts of size at most $2n/r$, with $r$ in the range of Corollary~\ref{cor:blocks}.
Suppose a function of the true distance is also determined by the ordered pair of parts containing the endpoints.
If each output occurs on at most $r^2/K_0$ ordered pairs of parts, the number of triples consisting of a distance and its two endpoint parts is at most $(n-1)r^2/K_0$.
Corollary~\ref{cor:blocks} gives the lower bound $\gg nr^{3/2}/\log n$ for the same count.
Hence $K_0\ll r^{1/2}\log n$, so
\[
                        \log K_0\le\tfrac12\log r+O(\log\log n).
\]
Lemma~\ref{lem:wordgk} gives the entropy analogue for unequal probabilities and different laws of the endpoints.

The count uses the motion-space method of Elekes and Sharir \cite{ES} and the line parametrization of Guth and Katz \cite{GK}, with the two-rich-point estimate in the form of \cite{CPS}.
I use the localization of matches developed by Pham and Shen \cite{PS}.
Their distance theorem assumes that every triangle is scalene, whereas the sets considered here contain $\gg n^2$ isosceles triples.
Section~\ref{sec:matches} adapts the localization argument and controls motions with many matches by the affine group estimates of \cite{MP,PRRW}.
All these line incidences are in the motion space of the original real plane.

For each relevant place, I record the two coordinates of a point at a coarse and a fine resolution.
By the covering estimate of Theorem~\ref{thm:logquant}, I can choose the resolutions so that the finer record adds little entropy.
The corresponding observation of the product of differences is determined by the true distance.
It can also be read from the two fine records, up to bounded uncertainty at infinity.
The preceding incidence bound thus limits the information shared by the pair of records and the distance.
Katz and Tardos \cite{KT} also used entropy in the distinct distances problem, through inequalities for restricted sumsets.

A reverse estimate comes from using two pins.
Away from exceptional coordinate classes, the two observed products determine the coarse position of the remaining point up to bounded ambiguity.
This gives the same factor $1/2$ as in the upper bound, now as a lower bound for conditional entropy.
The key is to rule out near equality when a new observation retains substantial entropy after conditioning on earlier ones.
At finite places near equality yields many pairs with few products at the prescribed precision.
Section~\ref{sec:valuedinverse} extracts approximate symmetries from these pairs and derives restrictions on the depth and residue characteristic.
At infinite places the corresponding obstruction is an incidence problem for complex lines and translates of $ZW=d$.
The exact incidence bounds of Solymosi and Tao \cite{ST} and Sheffer, Szab\'o and Zahl \cite{SSZ} have the relevant exponents. Section~\ref{sec:complexst} treats points lying within a prescribed small distance of the curves.

Sections~\ref{sec:axisdeep}--\ref{sec:testentropy} and~\ref{sec:archtests} treat the exceptional coordinate classes and combine the conditional estimates.
Corollary~\ref{cor:historyselection} and Theorem~\ref{thm:archtests} produce a common record $U$ with $\exp(o((\log n)^{1/8}))$ possible values such that, given $U$, each fine record has conditional entropy $o(b)$.
Lemmas~\ref{lem:historychord} and~\ref{lem:archchord} then compare distinct rotations simultaneously by the product formula.
Section~\ref{sec:testselection} uses the first bound in \eqref{eq:intro-lower} to handle small primes at moderate depths and completes the proof of \eqref{eq:intro-saving}.

\clearpage
\pdfbookmark[1]{Contents}{contents}
{\small\tableofcontents}
\clearpage

\section{Counting matches of rigid motions}\label{sec:matches}

Write \(M_2(P)\) for the largest number of points of \(P\) on the zero set of a nonzero polynomial of degree at most two. The uniform curve theorem of Pach and de Zeeuw \cite{PdZ} gives
\[
 M_2(P)\ll 1+D(P)^{3/4}.
\]
Indeed the exceptional lines and circles have bounded occupancy, as do pairs of lines, and any other irreducible conic with \(m\) points determines \(\gg m^{4/3}\) distances.

For a motion \(g\), a match from \(P\) to \(Q\) is a pair \((p,q)\in P\times Q\) with \(g(p)=q\). If \(Q=P\), put \(k_g=|gP\cap P|\). Each ordered quadruple
\[
 (p,p',q,q')\in P^4,\qquad |p-p'|=|q-q'|>0
 \tag{Q}\label{eq:quad}
\]
has a unique realizing motion of each determinant \(s=\pm1\) sending \(p,p'\) to \(q,q'\). Fixing any three endpoints gives at most three choices for the fourth by general position. In particular, for each sign,
\[
 \sum_{g:\,\det g=s,\, k_g\ge2} k_g(k_g-1)\le 3n^3.
 \tag{E}\label{eq:energy}
\]
Here and below the determinant of an isometry means that of its linear part.

For large \(t\) write
\[
 F(t)=(\log t)^{1/8}.
\]
All logarithms are natural unless otherwise indicated. Only a
fixed positive power of $\log t$ is needed here. I use the
following consequence of Sanders's Bogolyubov--Ruzsa lemma.

\begin{lemma}\label{lem:doubling}
If \(Y\subset\mathbb R^2\) has \(m\) points and no three are collinear, then
\(\log(|Y+Y|/m)\gg F(m)\) for all sufficiently large \(m\).
\end{lemma}
\begin{proof}
Put \(K=|Y+Y|/m\), \(L_0=\log(3K)\).
Apply \cite[Theorem 1.1]{Sanders} to the discrete abelian
group generated by \(Y\), taking both sets in that theorem
to be \(Y\). Then \(2Y-2Y\) contains a proper symmetric
coset progression \(P_0\) of rank \(d\ll L_0^6\) with
\[
                  |P_0|\ge m\exp(-O(L_0^8)).
\]
The finite subgroup is trivial by torsion-freeness.
In the box of parameters for this progression each coordinate
interval gives an arithmetic progression \(J\subset P_0\) of
the same cardinality, by setting all other parameters to zero.
Any point of \(Y+J\) has at most two representations, because
the possible first summands lie on a line when \(|J|>1\).
Consequently the Pl\"unnecke--Ruzsa inequalities \cite{TV} give
\[
       m|J|/2\le |Y+J|\le |3Y-2Y|\le K^5m .
\]
Thus \(|P_0|\le (2K^5)^d\), also when \(d=0\). Comparing
the two bounds gives \(\log m\ll L_0^8\).
\end{proof}

\begin{lemma}\label{lem:strong}
There is an absolute \(c>0\) such that, with
\[
 L(n)=\exp\big(cF(n)\big),
\]
the following holds for all sufficiently large \(n\). For any two sets \(P,Q\) in general position of size at most \(n\), fewer than \(n/L(n)\) isometries of a prescribed determinant have at least \(n/L(n)\) matches from \(P\) to \(Q\).
\end{lemma}
\begin{proof}
I combine the affine group method of Mansfield and Passant \cite{MP} with Lemma~\ref{lem:doubling}. Reflect \(Q\) if necessary. Suppose that for \(2\le K\le \exp(F(n))\) there is a family \(S\) of \(m=\lceil n/K\rceil\) direct isometries, each with at least \(n/K\) matches from \(P\) to \(Q\). I show that \(\log K\gg F(n)\) with an absolute implied constant.

The source sets \(P\cap g^{-1}Q\), \(g\in S\), have total ordered pairwise overlap at least \(nm^2/K^2\) by Cauchy--Schwarz. Hence \(\gg m^2/K^2\) pairs \(g,h\) have overlap at least \(n/(2K^2)\). For those pairs \(gh^{-1}\) maps at least \(n/(2K^2)\) points of \(Q\) back into \(Q\), so by \eqref{eq:energy} there are \(O(nK^4)\) possible quotients. Cauchy--Schwarz yields
\[
 \#\{(g,h,u,v)\in S^4:gh^{-1}=uv^{-1}\}
 \gg \frac{m^4}{nK^8}\gg\frac{m^3}{K^9}.
\]

Identify the plane with \(\mathbb C\) and represent \(g(z)=az+b\) by \((a,b)\in\mathbb C^2\), \(|a|=1\). Let \(V,H\) be maximum occupancies of a vertical and a nonvertical complex affine line, respectively. By the affine group energy bound of Petridis, Roche-Newton, Rudnev and Warren \cite[Theorem 2.1]{PRRW}, the preceding count is
\[
 \ll V^{1/2}m^{5/2}+\max(H,V)m^2 .
\]
If the quotient is written in the opposite convention, apply the bound to \(S^{-1}\). Inversion \((a,b)\mapsto(1/a,-b/a)\) preserves the two types of lines in the chart \(a\ne0\).

A nonvertical line prescribes \(g(z_0)=w_0\) for fixed \(z_0,w_0\). For each \(z\in P\setminus\{z_0\}\) there are at most three possible targets on the circle about \(w_0\) of radius \(|z-z_0|\), each determining at most one such direct motion. Thus \(H(n/K-1)\le3n\). Since \(K=n^{o(1)}\), comparison of bounds forces \(V\gg m/K^{18}\gg n/K^{19}\). These motions have the same multiplier \(a\). Consequently
\[
 \sum_b \#\{(p,q)\in P\times Q:q-ap=b\}^2\gg n^3/K^{21}.
\]
The sum is the inner product of the difference representation counts of \(aP\) and \(Q\). The sum of squares of the former is at most \(n^3\). Thus the additive energy of \(Q\) is \(\gg n^3/K^{42}\). By the polynomial Balog--Szemer\'edi--Gowers theorem and the Pl\"unnecke--Ruzsa inequalities \cite{TV}, there is a set \(Y\subset Q\) with
\[
 |Y|\ge n/K^{O(1)},\qquad M:=|2Y-2Y|\le K^{O(1)}|Y|,
\]
where \(2Y-2Y=\{y_1+y_2-y_3-y_4:y_i\in Y\}\). All constants are absolute.

Since \(|Y+Y|\le M\) and \(\log|Y|=(1-o(1))\log n\), Lemma~\ref{lem:doubling} gives \(\log K\gg F(n)\). Taking \(K=L(n)\) with \(c\) sufficiently small gives the contradiction.
\end{proof}

\begin{lemma}[Localization of matches]\label{lem:local}
Suppose \(M_2(P)=o(n)\) along a sequence in general position. Let \(V\subset P\times P\) be any set of possible matches, with labels \(b(p,q)\in\mathbb R^d\) for a fixed \(d\). Suppose
\[
 \lim_{\delta\downarrow0}\limsup_{n\to\infty}
 \sup_{u\in\mathbb R^d}\frac{\#\{(p,q)\in V: |b(p,q)-u|\le\delta\}}{n^2}=0 .
\]
Take any family of \eqref{eq:quad} in which both matches lie in \(V\) and their labels differ by \(o(1)\) uniformly. For either prescribed sign, only \(o(n^3)\) members of this family have a realizing isometry with at most \(K\) matches in \(V\), for any fixed \(K\).
\end{lemma}
\begin{proof}
I use the motion-space reduction of Elekes and Sharir \cite{ES}, the line representation of Guth and Katz \cite{GK} and the localization idea in \cite[Section 3.4]{PS}. For the chosen sign, postcompose by one of two opposite orthogonal maps \(U,-U\) of that determinant, so the resulting direct motion has nonzero rotation angle. Count separately for each choice. For \(J\) rotation by \(\pi/2\), the line
\[
 \ell_{p,Uq}:\quad c=(p+Uq)/2+\tau J(Uq-p)/2,\qquad \tau\in\mathbb R
\]
in \((c,\tau)\)-space represents rotations taking \(p\) to \(Uq\). Here \(c\) is the center and \(\tau\) the cotangent of half the rotation angle. These lines are distinct for distinct matches. A selected rotation is incident to exactly as many of the lines as its original motion has matches in \(V\).

I now explain how to ensure that every plane and every regulus contains \(o(n)\) lines. A plane \(a\cdot c+b\tau=e\) with \(|a|=1\) contains a line precisely when, in coordinates \(a,Ja\),
\(Uq=(2e-p_1,p_2+2b)\). This determines an orientation-reversing isometry, which in turn determines the plane. Horizontal planes contain no lines of this family. For any fixed \(\sigma>0\), Lemma~\ref{lem:strong} gives \(o_\sigma(n)\) planes containing at least \(\sigma n\) lines. Each contains at most \(n\) lines. Delete all their lines, losing \(o_\sigma(n^3)\) ordered intersections because a line has at most \(3n\) neighbors by the three-choice bound. By a diagonal choice \(\sigma=\sigma_n\to0\) the total loss is \(o(n^3)\).

For completeness, on each ruling of a regulus the Pl\"ucker coordinates are homogeneous quadratics of a projective parameter, as seen from the spans of \((u,0,v,0),(0,u,0,v)\) on the model split quadric and projective changes of coordinates. For \(c=A+\tau B\), the direction and moment are
\((B_1,B_2,1)\) and \((A_2,-A_1,A_1B_2-A_2B_1)\). The formulas \(p=A+JB\), \(Uq=A-JB\) make each endpoint a linear projective projection. At least one projection is nonconstant on the ruling if it contains a line of this family, since the two endpoints together recover the line on the open chart. Its image lies on a curve of degree at most two, and each fiber has at most two parameters, by pulling back a line through the image point not containing the image curve. Thus there are at most \(4M_2(P)\) lines in a regulus, as in \cite[Lemma 3.13]{PS}.

Use the two-rich-point estimate of Guth and Katz in the form \cite[Theorem 3.4]{CPS}. For \(m\) lines with at most \(B\) in any plane or regulus the number of distinct intersection points is \(O(m^{3/2}+Bm)\). Partition label space into cubes of side \(\delta\) enlarged by their neighbors. The two matches in each retained quadruple belong together to one enlarged cube for large \(n\). The subfamily sizes \(m_I\) satisfy \(\sum_I m_I\le3^dn^2\). Each selected intersection accounts for at most \(K^2\) ordered pairs. Hence the upper bound after deletion is
\[
 O_d\big(K^2(\sqrt{\max_I m_I}+o(n))n^2\big).
\]
First let \(n\) tend to infinity and then \(\delta\) tend to zero.
\end{proof}

\begin{proposition}\label{prop:restricted}
For \(n\) sufficiently large suppose \(P\) is in general position with \(D(P)\le nL(n)\). For \(V\subset P\times P\) let \(E(V)\) count ordered quadruples \eqref{eq:quad} with \((p,q),(p',q')\in V\). Then
\[
 E(V)\ll |V|^{3/2}\log n+n^3/L(n).
\]
\end{proposition}
\begin{proof}
Put \(H=n/L(n)\). Remove all matches carried by any isometry of either determinant with at least \(H\) matches from \(P\) to itself. By Lemma~\ref{lem:strong} this removes at most \(2nH\) matches. Each occurs in at most \(6n\) ordered quadruples by the three-choice bound.

Use the lines in Lemma~\ref{lem:local} for the remaining matches, taking \(U=\mathrm{Id}\) and \(U=-\mathrm{Id}\) in turn. These cover the direct realizers, since one postcomposition has nonzero rotation angle. In each representation at most \(H\) lines pass through any point or lie in any plane by the removal of matches for both determinants. Each regulus contains at most
\(4M_2(P)\ll (nL(n))^{3/4}=o(H)\) lines. For a family of \(m\le|V|\) remaining lines the bound of \cite[Theorem 3.4]{CPS} gives \(O(m^{3/2}+Hm)\) points incident to at least two lines. By \cite[Theorem 4.5]{GK}, for \(k\ge3\) the number incident to at least \(k\) lines is
\[
 O\big(m^{3/2}k^{-2}+mHk^{-3}+mk^{-1}\big).
\]
Each point incident to \(j\) lines contributes \(j(j-1)\) ordered pairs. Count multiplicity two separately and sum the other estimates with weights \(4k^2\) over \(k=3,6,12,\ldots\) up to \(H\). This gives \(O(m^{3/2}\log n+mH)\), as required since \(m\le n^2\).
\end{proof}

\begin{corollary}\label{cor:blocks}
Under the hypotheses of Proposition~\ref{prop:restricted}, partition \(P\) into \(b\le L(n)^{2/3}\) parts of size at most \(2n/b\). If \(\mathcal A\) is a collection of at least \(\theta n^2\) ordered pairs of distinct points, then the number of distinct triples
\[
 \big(|p-p'|,\ \text{part containing }p,\ \text{part containing }p'\big),
 \qquad (p,p')\in\mathcal A,
\]
is \(\gg\theta^2 n b^{3/2}/\log n\).
\end{corollary}
\begin{proof}
Take \(V=\bigcup_I I\times I\) over the parts. Then \(|V|\le 2n^2/b\), and the sum of the squares of the triple multiplicities is at most \(E(V)\ll n^3b^{-3/2}\log n\). Apply Cauchy--Schwarz.
\end{proof}

I record the following consequence of
Proposition~\ref{prop:restricted}. If a family of matches is
divided into disjoint bins, each containing at most $b n^2$
matches, the number of equal-distance comparisons with both
matches in the same bin is
\begin{equation}\label{eq:residuebin}
                    O(n^3\sqrt b\log n+n^3/L(n)).
\end{equation}
Indeed make the deletions in that proposition once in the full
family. On the retained matches the estimate for a bin of size $m$
is $O(m^{3/2}\log n+mn/L(n))$. Sum using $\sum m\le n^2$
and add the loss of the global deletions.

For any fixed $K$, comparisons for which the realizing motion
of a designated sign has at most $K$ matches in the corresponding
bin satisfy the same estimate with the factor $\log n$ omitted,
with a constant depending on $K$. Indeed, take the line
representations of Lemma~\ref{lem:local} for this sign, and
use just the two-rich point bound with at most $K^2$ contributions
per point after the same deletions.

\section{The choice of the algebraic realization}
\label{sec:heighttrdeg}

Normalize two specified sites to $0,1$ by a direct similarity,
identifying the real plane with $\mathbb C$.
A realization with real algebraic Cartesian coordinates exists
whenever a real realization exists. Indeed, specifying the
distance equality partition and the normalizations, and excluding
collisions, collinear triples and concyclic quadruples, are
polynomial sign conditions over $\mathbb Q$. Use the real closed
field of the real algebraic numbers \cite{Marker}. I will choose among
algebraic realizations of this same labeled partition.

Use $z_i=x_i+\mathrm i y_i$, $w_i=x_i-\mathrm i y_i$, and
a number field of definition containing $\mathrm i$ and the
Cartesian coordinates. I use the usual product formula \cite[Chapter~1]{BG}
$\sum_v w_v\log|a|_v=0$ for $a\ne0$, with the rational absolute
values extended to the field and the local weights given by
local degree divided by global degree. Thus the sum of the
weights over any one rational place is one. Write $h(a)$ for
the absolute logarithmic Weil height, the same sum with $\log$
replaced by $\log^+$, with $h(0)=0$. For a vector $a$ write
$h_0(a)$ for the analogous sum using the maximum of the entry
moduli and one. These definitions are independent of the field
of definition. Products and quotients of nonzero numbers have
height at most the sum of the heights of the operands. A sum
costs at most an additional $\log 2$. A root of any nonzero
polynomial of fixed degree has height at most the sum of
the coefficient heights plus $O(1)$ by dividing by the leading
coefficient and using the local root bound.

For $Z=(z_i)_i$, $W=(w_i)_i$ use the simultaneous height
\[
       H=\sum_v w_v\log Z_v,\qquad
       Z_v=\max_{i,j}|z_i-z_j|_v,\quad
       W_v=\max_{i,j}|w_i-w_j|_v.
\]
It has the same value using $W_v$, by conjugation, and is
invariant under algebraic similarities by the product formula.
Since the sites include zero and one, $h(z_i),h(w_i)\le H$.
For each pattern in a putative sequence of growing crescents
choose an algebraic realization with $H$ within one of its
infimum. I refer to these as the chosen realizations. Their
heights tend to infinity by Corollary~\ref{cor:analyticcells}
below, whose proof does not require this choice.

\begin{lemma}\label{lem:finitechoices}
In a fixed number of real variables, suppose a finite list of
polynomials of bounded degrees with real algebraic coefficients
of individual heights at most $T$ has a prescribed simultaneous
sign pattern at some real point. There is a real algebraic
point with the same signs and individual heights $O(1+T)$.
The implicit constant is independent of the length of the list.
\end{lemma}
\begin{proof}
Use induction on the number of variables. In the last variable
record which polynomials vanish identically, the degree and
leading sign of each other polynomial, the ordered list of
multiplicities of its distinct real roots, and the relative
order with ties of the real roots of each pair of nonzero
polynomials. Each individual or pairwise record is given by
polynomial sign tests on the coefficients, of bounded degrees
with bounded integer coefficients. Indeed for each possible
record use quantifier elimination over real closed fields on
one or two formal polynomials of the given bounded degree,
expressing the enumerated roots, their orders and the absence
of further real roots. There are only boundedly many formal
tests before substituting the coefficients of a particular
pair. This is the usual Tarski--Seidenberg theorem, see
\cite{Marker}. Substitution gives polynomials in one fewer
variable of bounded degrees and coefficient heights $O(1+T)$.
By induction choose the earlier coordinates preserving all those
signs. The ordered union of roots, with the polynomial signs
there and between them, is preserved by the records.
The root bound gives height $O(1+T)$ for every new real root.
Take a specified root, a midpoint, an extreme root shifted
outwards by one, or zero if there are no roots. This works
also as the one-variable base case.
\end{proof}

\begin{lemma}\label{lem:minimum}
For chosen realizations with $H\to\infty$, it is impossible
on any subsequence to have a set $S$ of at least a fixed
positive proportion of the sites and boundedly many sites
$s_1,\ldots,s_b$ such that
\[
          z_i=\sum_{j=1}^b a_{ij}z_{s_j}\quad(i\in S),
             \qquad \max_{i,j} h(a_{ij})=o(H)
\]
with algebraic coefficients.
\end{lemma}

\begin{proof}
Treat the real coordinates of the $s_j$ as variables.
Every member of $S$ then has Cartesian coordinates given
by real linear forms with coefficient heights $o(H)$, using
conjugation. For each site $p$ let $R_p$ be the list of
different positive squared distances to members of $S$.
Its size is at least $(|S|-1)/3$. Choose a maximal family
of sites $p_1,\ldots,p_r$ whose lists intersect pairwise
in at most two values. The size $r$ is bounded, since for
any fixed $m$ such sites the union has size at least
$m(|S|-1)/3-2\binom m2$, and at most $n-1$.
Allow also the Cartesian coordinates of these $r$ sites as
variables.

Every other site outside $S$ shares three different squared
distances with some chosen $p_j$. Fix their three respective
endpoints $a_l\in S$ at the site in question and $b_l\in S$
at $p_j$. In the three equations
\[
        |p|^2-2p\cdot a_l=|p_j-b_l|^2-|a_l|^2
                 \qquad (1\le l\le3)
\]
the $3$ by $3$ coefficient matrix in $|p|^2,x_p,y_p$
is invertible by noncollinearity. Thus all sites are given
by rational expressions of bounded degree in boundedly many
variables, with real algebraic coefficient heights uniformly
$o(H)$. In making these assignments fix one expression per
site which gives its actual coordinates at the starting values
of the variables.

Substitute those expressions in all the conditions of the
first paragraph, clearing denominators, and require also the
nonvanishing of the denominators. The numbers of arithmetic
operations per coefficient are bounded since the variable
count and degrees are bounded. By Lemma~\ref{lem:finitechoices}
there is a realization of the same pattern, still with the
same two normalized sites, in which the maximum of the
individual coordinate heights is $o(H)$.

Write $Z'_v$ for the first coordinate diameter of this new
realization. By Theorem~\ref{thm:place} below there is an
absolute $\eta>0$ such that at every finite place at least
$\eta n$ sites satisfy $|z'_i|_v=Z'_v$, using the residue
of the site at zero. At every infinite place at least
$\eta n$ sites have $|z'_i|_v\ge\eta Z'_v$, after decreasing
$\eta$, by the nonconstant first marginal in
Theorem~\ref{thm:complexcompact} below. Indeed failure for a
sequence of parameters tending to zero would give a constant
first coordinate in a bounded subsequential limit. Neither
result uses minimality. As $Z'_v\ge1$, integrating these
bounds gives
\[
      \sum_v w_v\log Z'_v\le
       \eta^{-1}n^{-1}\sum_i h(z'_i)+\log(1/\eta)=o(H).
\]
This contradicts the choice within one of the infimum.
\end{proof}

\subsection{Limiting conventions}

I occasionally use a nonprincipal ultrafilter $\mathcal U$ on
the sequence indices. Internal sets are sequences of subsets
taken modulo equality on a member of $\mathcal U$.
A site $p$ in the ultraproduct is a sequence of choices of sites modulo equality on a member of $\mathcal U$. Its coordinates $z_p,w_p$ lie in the ultraproduct $\mathbb F$ of the corresponding fields of definition. I use uniform Loeb probability \cite{Loeb} for the sites and, for a fixed number of independent samples, the Loeb probability of the finite Cartesian powers with their uniform probabilities. More explicitly, on an internal set represented by subsets $E_n$ of the $k$-fold powers, its probability is $\lim_{\mathcal U}|E_n|/n^k$. Only the sigma algebra generated by internal sets is needed. The indicated probabilities extend to that sigma algebra by the measure extension theorem. Indeed a decreasing sequence of nonempty internal sets has nonempty intersection, by choosing the representing samples to satisfy the first $j$ conditions with $j\to\infty$ sufficiently slowly along $\mathcal U$. This gives countable additivity on the internal algebra. For sets in the generated sigma algebra one may fix a block of coordinates and integrate the probabilities of the sections to obtain the full probability. This is immediate for internal sets by finite averaging and bounded ultralimits, and extends by the monotone class theorem. In particular it does not require identifying this sigma algebra with a product sigma algebra.

\section{The marginal gap over a finite place}
\label{sec:topgap}

I include the argument from \cite{Earlier}, using the preceding
estimates. Write $\nu=-\log|\cdot|_v$ for a nonarchimedean
order. On disjoint positive populations $A,B$ suppose
\[
 \nu(z_a-z_b)=u_a,\qquad \nu(w_a-w_b)=v_b
                         \qquad(a\in A,\ b\in B).
\]
Here a positive population has cardinality at least a fixed
positive fraction of $n$. Neither list can have largest
fiber of size $o(n)$.

Indeed suppose this happened for the first, with largest
fiber size $m$. Equal cross lengths $ab,a'b'$ supply
$\gg n^3$ comparisons by Cauchy--Schwarz. Use direct motions
taking $a\mapsto b', b\mapsto a'$, whose multipliers $\alpha$
belong to the field generated by the two coordinates, by division. Then
\[
       u_{a'}-u_a=\nu(\alpha),\qquad u_a+v_b=u_{a'}+v_{b'} .
\]
At a motion with matches in both families, all sources of
the first type are in a common $u$-fiber, and likewise all
targets of the second type. If $k_1,k_2$ count these matches,
the sum of $k_1(k_1-1)+k_2(k_2-1)$ over such motions is
$O(n^2 m)$ by counting ordered pairs in the same fiber and
using at most $3n$ completions for each. This also controls
$k_1 k_2$ within a factor two whenever $k_1+k_2\ge3$.
For counts one and one, bin the matches by $u_a-v_{b'}$
and $u_{a'}-v_b$ respectively. These bins agree in a comparison,
and their sizes are at most $2nm=o(n^2)$. Thus the bounded-count
incidence estimate gives only $o(n^3)$ comparisons, impossible.
Exchange the coordinates for the other assertion.

\begin{theorem}\label{thm:place}
There are absolute constants $c>0,n_0$ with the following property. Let $P$ be any planar crescent of size $n\ge n_0$ in complex coordinates in a conjugation-stable field $F$. For any real-valued nonarchimedean valuation $v$ on $F$, separately subtract the minima on distinct sites from $v(z_p-z_q)$ and $v(\bar z_p-\bar z_q)$. For each normalized order the positive-order relation, with equality included, is an equivalence relation. Each of its classes has size at most $(1-c)n$. The statement is uniform in the field, the valuation, the normalization and the configuration.
\end{theorem}
\begin{proof}
Write $d_1,d_2$ for the two normalized orders. Their sum depends only on the physical length and both off-diagonal minima are zero. Let $b(t)$ be the number of sites outside a largest joint class for $d_1>t,d_2>t$. Let $a_i(t)$ be the corresponding marginal minorities. Every joint-core edge has sum order greater than $2t$. Hence any color of sum order at most $2t$ occurs only on edges touching the $b(t)$ outsiders and has multiplicity at most $3b(t)$. Since true multiplicities are distinct, there are at most $3b(t)$ such colors.

I first check $b(0)\le10a_i(0)$. For a largest marginal class of size $n-a_i(0)$ choose a pin outside it. Every edge to it has $d_i=0$. Colors of sum zero avoid its internal pairs, so there are at most $3a_i(0)$ such colors and the pin has at most $9a_i(0)$ neighbors on them. All remaining class members have positive opposite order to the pin and belong to a single joint class.

Next $b(2t)\le19b(t)$ for $t\ge0$. In each coordinate a zero-order pair exists by normalization. At least one of its endpoints has order zero to a fixed core site. Use that endpoint as a pin for this coordinate. This pin lies outside that marginal class, and its order to the whole joint core is zero. Its neighbors in the core outside at most $9b(t)$ sites have opposite order above $2t$, by the first paragraph. Intersect the two surviving subsets for the two pins to obtain a joint class of size at least $n-19b(t)$. If $b(t)<n/10$, every site belongs to at least one of the core's marginal classes. Otherwise it has fixed orders at most $t$ to the entire core, so all its core neighbors use the low colors and number at most $9b(t)<n-b(t)$. The two marginal classes containing the joint core are necessarily the largest. Their two disjoint sets of exterior sites have sizes $a_1(t),a_2(t)$, with sum $b(t)$. Moreover $b(t)\le10a_i(t)$: take a pin of zero $i$-order to that marginal class. At most $3a_i(t)$ colors have sum order at most $t$, since they avoid internal pairs of that marginal class. The same pin argument as at zero gives a joint class at cutoff $t$ of size at least $n-10a_i(t)$.

Suppose a sequence had $b_*:=\min_i a_i(0)=o(n)$. Then $b_0=b(0)=o(n)$. Rescale both orders so the smallest positive order is one. If neither has any positive value there is no large class. Start at a dyadic cutoff below one and let $T$ be the last dyadic cutoff with $b(T)\le n/20$. The doubling bound gives $n/380<b(T)\le n/20$. Fix a reference in this terminal joint core. The unique large classes at all earlier dyadic cutoffs contain the reference and nest. On its two terminal arms $A,B$ put $u_a=d_1(a,\mathrm{ref})$ and $v_b=d_2(b,\mathrm{ref})$, respectively. Both arms have size $\gg n$, and the cumulative counts of these depths at $t\le T$ are the corresponding marginal minorities. Each cumulative count grows by a factor at most $190$ from one dyadic cutoff to the next, by the bounds above. As it starts at at most $b_0$ and ends at $\gg n$, the number of distinct occupied depths on either arm tends to infinity. A strict ultrametric comparison gives $d_1(a,b)=u_a$ and $d_2(a,b)=v_b$ for every cross edge. If the largest $u$-fiber has size $m$, each pin at one of the different $v$-values sees at least $m/3$ true colors to that fiber. Colors from these different pins are disjoint since $u+v$ differs. There are only $n-1$ colors, so $m=o(n)$. Passing back to the actual valuations of the two coordinate differences only changes the lists by a common positive factor and an additive constant in each coordinate, so the fibers are unchanged. The preceding swapped comparison argument gives $m\gg n$, a contradiction. This contradiction-sequence proof gives uniform absolute constants.
\end{proof}

\section{Excluding diffuse limits on a line}\label{sec:line}

\begin{theorem}\label{thm:line}
Let \(P_n\) be planar sets in general position with \(|P_n|=n\to\infty\) and \(D(P_n)\le C_0 n\). After arbitrary similarities their empirical probability measures cannot converge to a nonatomic probability supported on a bounded line segment.
\end{theorem}

The difficulty is that the width of the sets may go to zero arbitrarily slowly. Lemma~\ref{lem:local} disposes of motions of bounded multiplicity. I use both choices of determinant to control the other motions. In particular, I never sum a constant loss over a growing number of multiplicity ranges.

\begin{proof}
Assume the contrary and take the segment to be \([0,1]\times\{0\}\). Discard \(o(n)\) points so that all remaining points are within \(o(1)\) of it. This is possible by a diagonal choice of neighborhoods. Rename the remaining cardinality \(n\) and enlarge \(C_0\) by a fixed factor. Write \(\lambda\) for the nonatomic horizontal limit.

\medskip
\noindent\textbf{Coordinates and a measure on quadruples.}
Take a strip of smallest half-width \(h=h_n\) containing at least \(0.99n\) points. The minimum is attained by compactness of the direction circle and finiteness of the choices of subsets. General position gives \(h>0\) for large \(n\), and \(h\to0\). The central line tends to the horizontal axis, since any limiting line must carry at least \(0.99\) of the limiting probability. By an additional rotation and translation tending to the identity, let this central line be the horizontal axis. Write \((x,Y)\) for a point and use the marked coordinates \((x,y)=(x,Y/h)\). Put \(\overline{\mathbb R}=[-\infty,\infty]\) with its compact order topology. Pass to a subsequence with marked empirical limit
\[
 \mu(dx,dy)=\lambda(dx)\rho_x(dy),\qquad \mu\{|y|\le1\}\ge0.99.
\]
Here \(\rho_x\) is a measurable conditional probability. All measure disintegrations below are on standard Borel spaces.

Retain the quadruples \eqref{eq:quad} for which the horizontal differences \(x_{p'}-x_p\) and \(x_{q'}-x_q\) have the same strict sign. Put mass \(n^{-3}\) on each marked quadruple and let \(Q\) be a subsequential weak limit. Each three-coordinate marginal is bounded above by \(3\mu^{\otimes3}\), since three endpoints leave at most three choices. In particular every pair marginal is bounded by \(3\mu^{\otimes2}\). For \(Q\)-almost every quadruple, in the order \(p,p',q,q'\), the horizontal coordinates are
\[
 x,\quad x',\quad x+t,\quad x'+t,\qquad x\ne x'.
\]
Indeed all unscaled vertical coordinates tend uniformly to zero, and coincidence of two limiting abscissae has zero measure.

For every Borel set \(H\) of ordered pairs of marked points I have
\begin{equation}\label{eq:positive}
 Q\{(p,p')\in H,\ (q,q')\in H\}
 \ \ge\ \frac{(\mu\otimes\mu)(H)^2}{2C_0}.
\end{equation}
For a continuity set, count the ordered pairs in \(H\) by length and horizontal sign. At most \(O(n)\) pairs have equal abscissae, since vertical lines contain at most two sites. Apply Cauchy--Schwarz to the at most \(2C_0n\) classes, and pass to the limit. The marginal bounds make the event a \(Q\)-continuity set as well. Approximation in \(\mu^{\otimes2}\)-measure by continuity sets proves the general assertion.

\medskip
\noindent\textbf{Two representations by independent matches.}
Fix \(s\in\{1,-1\}\). Write a realizing motion as
\[
 f\binom{x}{Y}=
 \begin{pmatrix}c&-s d\\d&s c\end{pmatrix}\binom{x}{Y}
 +\binom{t_f}{b_f},\qquad c^2+d^2=1 .
\]
The label \(x_q-x_p\) on \(P_n^2\) has a nonatomic limiting law, the difference of two independent samples of \(\lambda\). For the two matches of each retained quadruple these labels differ uniformly by \(o(1)\), since replacing a length by the absolute horizontal difference makes an \(o(1)\) error. Lemma~\ref{lem:local} applies since \(M_2(P_n)=o(n)\). Thus for both signs I lose only \(o(n^3)\) quadruples on requiring \(k_f\ge K_n\), where \(K_n\to\infty\) sufficiently slowly.

For either sign, using all ordered distinct matches of all \(f\) with \(c\ge0\) and \(k_f\ge K_n\) changes the count by \(o(n^3)\) in symmetric difference. In fact, when the horizontal separation of the sources exceeds any fixed \(\eta>0\), the sign condition is equivalent to \(c\ge0\) for sufficiently large \(n\), because the source and target unit vectors are both asymptotically horizontal. The remaining fraction is bounded by the three-choice estimate and tends to zero as \(\eta\downarrow0\), by diffuseness of \(\lambda\).

For each such motion let \(\nu_f\) be uniform on the \(k_f\) marked matches \((p,q)\). Give mass \(k_f^2/n^3\) to the parameter with normalized coefficient triple
\[
 F_f=\left(c,d,t_f,\frac{(d/h,b_f/h,1)}{\|(d/h,b_f/h,1)\|},\nu_f\right).
\]
The total mass is bounded by \eqref{eq:energy}. The parameters live in a compact space, using a fixed bounded interval for abscissae and horizontal translations and the weak topology for probabilities on the compact space of marked pairs. Sampling twice independently from \(\nu_f\) instead of counting distinct matches adds mass at most \(O(1/K_n)\). Consequently, along a common subsequence, the two limits \(\pi_s\) of the parameter measures represent the same \(Q\) by projecting
\begin{equation}\label{eq:mix}
 d\pi_s(F)\,d\nu_F(p,q)\,d\nu_F(p',q').
\end{equation}
The projection retains the four marked endpoints and forgets \(F\). I may keep both parameters jointly with the quadruple by taking a weak limit of the original quadruple measures carrying both parameters, omitting the negligible exceptions. The one-sign marginals are exactly \eqref{eq:mix} by continuity of the product map on probability measures.

Write \((A,B,C)\) for the limiting coefficient triple. I have \(c=1,d=0\) almost surely under either \(\pi_s\), since two independent matches have nonzero horizontal separation almost surely and the same orientation along the horizontal axis. Thus \(\nu_F\) is supported on pairs with target abscissa \(x+t\) for the limiting shift \(t\). Let \(\alpha_F,\gamma_F\) be its source and target marginals. The pair bounds give
\begin{equation}\label{eq:dom}
 \int\alpha_F\otimes\alpha_F\,d\pi_s(F)\le3\mu\otimes\mu,
 \qquad
 \int\gamma_F\otimes\gamma_F\,d\pi_s(F)\le3\mu\otimes\mu .
\end{equation}
In particular the abscissa distributions of these marginals are almost surely nonatomic, by testing the equal-abscissa diagonal.

\medskip
\noindent\textbf{No loss of vertical mass at infinity.}
For a single match write \(y,z\) for the source and target marks. The exact equation is
\[
 z=(d/h)x+s c y+b_f/h.
\]
On pairs of finite limiting marks this gives \(Cz=Ax+sCy+B\). This limit is justified by restricting to finite coordinates, where the relation with normalized coefficients is continuous. If \(\nu_F\) gives positive mass to finite-to-finite matches, then \(C>0\). Otherwise the nontrivial equation \(Ax+B=0\) holds on a set of positive mass for a diffuse abscissa law.

If finite and infinite marks both have positive \(\mu\)-mass, apply \eqref{eq:positive} with \(H\) the pairs having finite first mark and infinite second mark. There is positive joint mass where \(p,q\) are finite and \(p',q'\) infinite. By \eqref{eq:mix} both parameters then have \(C>0\) almost surely on that event. In particular both unnormalized coefficients \(d/h,b_f/h\) converge to finite values in each sign. On the second match, subtracting the two exact equations eliminates the target mark. The factor multiplying the source mark is \(c_++c_-\to2\) and the other terms stay bounded, a contradiction. Formally every point of the support of the joint limit is approached by a sequence of finite samples, so this subtraction takes place before passing to infinite marks. It follows that \(\mu\) is concentrated on finite marks. I now have \(C>0\) almost surely, and
\begin{equation}\label{eq:signed}
 z=s y+a_F x+b_F,\qquad a_F=A/C,\quad b_F=B/C
 \quad\text{for }\nu_F\text{-almost every match}.
\end{equation}

\medskip
\noindent\textbf{A diagonal estimate.}
It follows from \eqref{eq:dom} that \(\alpha_F=h_F\mu\) almost surely, with
\begin{equation}\label{eq:trace}
 \int\|h_F\|_{L^2(\mu)}^2\,d\pi_s(F)\le3 .
\end{equation}
Indeed for any finite partition \(\mathcal P\) the integral of
\(\sum_{E\in\mathcal P}\alpha_F(E)^2/\mu(E)\) is at most \(3\sum_E\mu(E)=3\). Null cells have zero \(\alpha_F\)-mass almost surely. On refining finite generating partitions the step densities form a bounded \(L^2\) martingale on the product of parameter space and marked source space. Its limit gives the desired densities by testing on the countable union of the partition algebras. The same argument works for \(\gamma_F\).

For dyadic partitions \(\mathcal J\) of the horizontal interval set
\[
 W_{\mathcal J}(x,x')=\sum_{J\in\mathcal J:\lambda(J)>0}
 \frac{\mathbf1_J(x)\mathbf1_J(x')}{\lambda(J)},\qquad \psi(y)=\arctan y.
\]
I claim that as the mesh tends to zero,
\[
 \int W_{\mathcal J}(x,x')(\psi(y)-\psi(y'))^2\,dQ\longrightarrow0.
\]
Indeed if both slopes in \eqref{eq:signed} are at most \(R\) in absolute value, subtracting the two sign identities on both matches gives \(|y-y'|\le R|x-x'|\). The integral of the weight alone is at most three. On the exceptional event that one slope exceeds \(R\), the integral of the weight is bounded, uniformly in the mesh, by
\[
 \sum_{s=\pm1}\int_{|a_F|>R}\|h_F\|_2^2\,d\pi_s(F)
\]
by Cauchy--Schwarz on each cell and \eqref{eq:mix}. This tends to zero by \eqref{eq:trace}. The boundedness of \(\psi\) finishes the estimate.

Using either sign representation, the limit of the same integral equals
\[
 \int d\pi_s(F)\int d\lambda(x)
 \iint(\psi(y)-\psi(y'))^2 h_F(x,y)h_F(x,y')\,d\rho_x(y)d\rho_x(y').
\]
To see this, expand the square and use convergence in \(L^2(d\pi_s\,d\lambda)\) of dyadic conditional expectations of
\(\int \psi(y)^j h_F(x,y)\,d\rho_x(y)\) for \(j=0,1,2\).
Thus for almost every \(F\), the source mark is determined by the abscissa \(\alpha_F\)-almost surely. It is an atom of \(\rho_x\), since the conditional measure is proportional to \(h_F(x,y)\rho_x(dy)\) whenever the proportionality is needed. The target mark is likewise an atom of \(\rho_{x+t}\), by \eqref{eq:signed}, the translation of abscissae and \(\gamma_F\ll\mu\).

\medskip
\noindent\textbf{The two signs force a single straight line.}
Choose a Borel version of the conditional measures supported on finite marks, modifying them on a null set of abscissae as necessary, and set them to zero outside the horizontal interval. For each shift \(t\) and sign \(s\), form the finite measure on the \((x,w)\)-plane obtained from
\[
 \lambda(dx)\rho_x(dy)\rho_{x+t}(dz),\qquad w=z-sy.
\]
At most countably many affine graphs \(w=ax+b\) have positive measure, since different graphs meet at at most one abscissa and \(\lambda\) is diffuse. For almost every \(F\), the graph \(w=a_F x+b_F\) has positive measure for its shift and sign. Indeed it is realized by two conditional atoms for a positive \(\lambda\)-measure set of abscissae, by the preceding paragraph. The test of positive graph mass is measurable by kernel integration.

Disintegrate the joint law over its common shift \(t\), and fix a typical \(t\). Under a typical positive-sign parameter, two independent \(\nu_F\)-matches have their points \((x,z+y),(x',z'+y')\) on the same one of the countably many negative-sign graphs, by the other representation. A single match lies on at most one such graph almost surely because the abscissa law is diffuse. Independence then forces one common graph for almost all matches. Combining it with \(z-y=a_Fx+b_F\) shows that the source marks lie on a single affine graph for this parameter.

Each such source graph has positive \(\mu\)-mass by \(\alpha_F\ll\mu\), so there are again only countably many. I conclude that \(Q\)-almost every source pair lies on a common graph in this countable family. Apply \eqref{eq:positive} to the complement of that event for a source pair. It follows that \(\mu^{\otimes2}\)-almost every pair lies on a common graph. Once more, by independence and null intersections, \(\mu\) is concentrated on one affine graph \(y=ax+b\). By weak convergence \(1-o(1)\) of the original points satisfy
\[
 |Y-h(ax+b)|<h/2.
\]
This is a strip of half-width at most \(h/2\), contradicting the minimality of \(h\).
\end{proof}

\section{Diffuse limits inside a separated cluster}

\begin{theorem}\label{thm:separation}
Let $P_n$ be planar sets in general position, with $|P_n|=n\to\infty$ and at most $Cn$ distinct positive distances for some fixed $C$. Suppose that there are disjoint subsets $A_n,B_n\subset P_n$ with $|A_n|,|B_n|\ge c n$ for some $c>0$. Suppose, after similarities, that $A_n$ and $B_n$ are contained in balls of radii $o(1)$ centered at $0$ and a fixed unit vector $e$, respectively. Then no sequence of similarities applied to $A_n$ can give a nonatomic weak limit of its empirical probability measures.
\end{theorem}

\begin{proof}
Suppose there is such a limit. By restricting to a ball of positive limiting measure whose boundary has zero measure, and taking a subsequence, I may assume that the rescaled sets are uniformly bounded. The restriction still has positive relative size, and its limiting probability law is nonatomic. By compactness of the orthogonal group, I may use rescaled coordinates
\[
X_p=(p-a_n)/h_n,\qquad p\in A_n,
\]
where $a_n\to 0$, $h_n\to 0$, and $|X_p|\le R$ for a fixed $R$. Indeed, a scale bounded below could only give a point mass. Write $\mu$ for the limiting probability measure of the $X_p$. It assigns zero mass to every line. Otherwise one can restrict to points in shrinking closed neighborhoods of a line $L$ of positive mass, with widths tending to zero sufficiently slowly that the restricted empirical probabilities converge to $\mu|_L/\mu(L)$. This follows by first passing to the limit at fixed continuity widths and then taking a diagonal sequence. The restricted sets have positive relative size, so Theorem~\ref{thm:line} gives a contradiction. In particular the projection of $\mu$ onto $e$ is nonatomic.

I first count ordered quadruples with $p,q\in A_n$, $p',q'\in B_n$, and $|p-p'|=|q-q'|$. There are at least $|A_n|^2|B_n|^2/(Cn)\gg n^3$ by Cauchy--Schwarz. Each quadruple determines a unique orientation-preserving isometry $f$ taking $(p,p')$ to $(q,q')$. Its linear part tends to the identity uniformly, since $p'-p$ and $q'-q$ both tend uniformly to $e$. Its translation part tends uniformly to zero as well. I may work with the point set $A_n\cup B_n$, on which such an $f$ has no matches between the two clusters for large $n$.

Label the matches $(p,q)$ in $A_n$ and $(p',q')$ in $B_n$ by
\[
L_A(p,q)=e\cdot(X_p-X_q),\qquad
L_B(p',q')=\frac{|p'-a_n|-|q'-a_n|}{h_n}.
\]
The Taylor expansion
\[
|p'-p|=|p'-a_n|-h_n e\cdot X_p+o(h_n)
\]
is uniform, without any assumption on the size of $B_n$ relative to $h_n$. Consequently the two labels differ by $o(1)$ on the selected quadruples. The limiting law of $L_A$ on $A_n^2$ is nonatomic, being the difference of two independent nonatomic projections.

For clarity, the possible concentration of the second label does not affect the application of Lemma~\ref{lem:local}. I can restrict $L_B$ to $[-2R-1,2R+1]$, since all contributing matches lie there for large $n$. Pass to a weak limit of its measures counting pairs with weight $n^{-2}$. For $\eta>0$ list its atoms, and form nested finite unions $U_j$ of relatively open intervals by adding at stage $j$ one interval around the $j$th atom with limiting $L_A$-measure below $2^{-j}\eta$ and endpoints of zero mass for both measures. If there are finitely many atoms, stop adding intervals once they are covered. For fixed $j$, discarding the $B_n$-pairs in $U_j$ costs at most $(3\eta+o(1))n^3$ quadruples, since the corresponding $A_n$-labels are within $o(1)$ of $U_j$ and each $A_n$-pair has at most $3n$ completions. Taking $j=j(n)\to\infty$ sufficiently slowly ensures both this bound and convergence of the remaining $B_n$-label measures to the original limit restricted to the complement of $\bigcup_j U_j$. The latter measure is nonatomic. Applying Lemma~\ref{lem:local} to the two retained families and then letting $\eta\downarrow0$ shows that the quadruples with bounded richness contribute $o(n^3)$.

Write $k_A(f)=|\{p\in A_n:f(p)\in A_n\}|$ and define $k_B(f)$ similarly. For either cluster $H=A_n,B_n$,
\[
\sum_{f:k_H(f)\ge 2} k_H(f)^2
\le 2\sum_f k_H(f)(k_H(f)-1)\le 6n^3.
\]
Indeed, an ordered pair of distinct matches determines the isometry of the specified orientation, and any three endpoints have at most three completions. The same estimate holds for orientation-reversing isometries. For a fixed $K>2$, the cross quadruples with $k_A+k_B>K$ and $k_A=1$ contribute at most $6n^3/(K-1)$, and similarly if $k_B=1$. Taking $K$ sufficiently large, I obtain
\[
\sum_{f\in\mathcal F_n} k_A(f)k_B(f)\gg n^3,
\]
where $\mathcal F_n$ consists of the orientation-preserving isometries matching at least two points in each cluster. Cauchy--Schwarz and the preceding bound for $B_n$ now give
\[
\sum_{f\in\mathcal F_n}k_A(f)(k_A(f)-1)\gg n^3.
\]
Thus there are $\gg n^3$ ordered quadruples entirely in $A_n$ with equal positive lengths and
\begin{equation}\label{eq:equalincrements}
\big|(X_q-X_p)-(X_{q'}-X_{p'})\big|=o(1)
\end{equation}
uniformly, since the linear parts of these $f$ tend uniformly to the identity.

For each such quadruple take the unique orientation-reversing isometry $g$ in the rescaled coordinates mapping $(X_p,X_{p'})$ to $(X_q,X_{q'})$. Apply Lemma~\ref{lem:local} on the rescaled $A_n$, with the scalar label $e\cdot(X_q-X_p)$. Its limiting law is nonatomic and the labels agree up to $o(1)$ by \eqref{eq:equalincrements}. Hence I still have $\gg n^3$ selected quadruples with $k(g)\ge K_n$ for a sequence $K_n\to\infty$ chosen sufficiently slowly, where $k(g)$ counts all matches in the rescaled $A_n$.

For completeness, I pass from the selected quadruples to all pairs of matches of these isometries. Let $\alpha_g$ be the uniform probability on the matched sources and give $(g,\alpha_g)$ weight $k(g)^2/n^3$. The total weight is bounded by $6$, and the parameters range over a compact space since the sources and targets lie in a fixed closed ball. Pass to a weak limit $\pi$ of these weighted measures, writing $(g,\alpha)$ for its parameters. The joint law obtained by sampling two sources independently has limit
\[
d\pi(g,\alpha)\,d\alpha(X)\,d\alpha(X').
\]
The diagonal contribution of identical matches is $O(1/K_n)$. For two distinct specified sources there are at most $3n$ choices of the two targets. Consequently
\[
\int \alpha\otimes\alpha\,d\pi\le 3\mu\otimes\mu.
\]
This implies $\alpha\ll\mu$ for $\pi$-almost every parameter. Indeed, on a finite partition $\mathcal P$, ignoring the null cells which have zero $\alpha$-mass almost surely, I have
\[
\int\sum_{E\in\mathcal P}\frac{\alpha(E)^2}{\mu(E)}\,d\pi\le 3.
\]
For nested finite generating partitions the step functions taking value $\alpha(E)/\mu(E)$ on each cell form an $L^2$-bounded martingale on the product of the parameter space and the source space. Its limit supplies the asserted densities, by testing on the countable union of the partition algebras.

The selected quadruples have positive limiting mass in the closed relation
\[
g(X)-X=g(X')-X'
\]
by \eqref{eq:equalincrements}, using first any fixed closed tolerance and then letting the tolerance decrease to zero. On the other hand, if $U_g$ is the linear part of $g$, then $U_g-I$ has rank one. Given $X$, the allowed $X'$ therefore lie on a line. Almost every $\alpha$ gives zero mass to every line since $\alpha\ll\mu$, contradicting the positive mass.
\end{proof}

\section{Separated clusters at unrelated scales}\label{sec:entropy}

An atomic limit may conceal a hierarchy of smaller clusters. I exclude hierarchies with bounded entropy at each split. This permits arbitrarily unbalanced masses and unbounded numbers of children. Only the scales along individual paths must separate. The proof uses the fact that at most three sites can be at one positive distance from a given pin.

\begin{theorem}\label{thm:hierarchy}
Let \(P_n\) be planar sets of \(n\to\infty\) points with no four concyclic. Fix an infinite rooted tree in which every node \(u\) has \(2\le b(u)<\infty\) children, numbered \(1,\ldots,b(u)\). Suppose \(P_n\) is recursively partitioned along this tree to depth \(d_n\to\infty\), with \(P_{\varnothing}=P_n\) and \(P_u=\bigsqcup_{a=1}^{b(u)}P_{ua}\), where \(P_u=P_u(n)\). Assume that for all fixed nodes the following conditions hold.
\begin{enumerate}
\item Every limiting relative mass \(p_{u,a}=\lim_{n\to\infty}|P_{ua}|/|P_u|\) exists and is positive. For some constant \(B<\infty\),
\[
 \sup_u\sum_{a=1}^{b(u)}p_{u,a}\log_2(1/p_{u,a})\le B .
\]
\item There are positive scales \(r_u=r_u(n)\) with \(r_{ua}/r_u\to0\) for every child. For each \(u\) there are distinct vectors \(v_{u,1},\ldots,v_{u,b(u)}\in\R^2\) such that for \(a\ne b\),
\[
 y-x=r_u\big(v_{u,b}-v_{u,a}+o(1)\big)
 \qquad (x\in P_{ua},\ y\in P_{ub})
\]
uniformly in the two points.
\end{enumerate}
Then \(D(P_n)/n\to\infty\).
\end{theorem}

\begin{proof}
Suppose along a subsequence that \(D(P_n)\le Cn\). Pass to a diagonal subsequence so that all ratios of two fixed node scales have limits in \([0,\infty]\). Call two scales comparable if the limit is positive and finite. Their equivalence classes are totally ordered, with strictly decreasing classes along each path.

Write \([u]\) for the cylinder of infinite paths with prefix \(u\), and let \(\pi\) be the path law defined by the limiting child probabilities. In particular \(\pi([u])=\lim |P_u|/n\). This measure has no atoms. Indeed, if a path had mass \(p>0\), then at each of its first \(k\) splits, pin a point in a sibling of the child on the path. Its distances to the sites of that child give at least \(pn/6\) distinct lengths for large \(n\). For fixed \(k\) these \(k\) sets of lengths are disjoint for large \(n\), by the separation of successive scales and the nonzero limiting displacements. Taking \(k>6C/p\) is impossible.

All logarithms and entropies in this proof are to base two. For a discrete variable \(Z\), write \(H(Z)=-\sum_z\Pr(Z=z)\log\Pr(Z=z)\), and use conditional entropy averaged over the conditioning variable. Write \(I(Z;W)=H(Z)-H(Z\mid W)\) for mutual information.

\medskip
\noindent\textbf{A bound for the changes in the distance law.}
Fix an ordered pair of sibling nodes \(A,F\), temporarily arbitrary. For \(X,Y\) independent and uniform in \(P_A,P_F\), respectively, put \(D=|X-Y|\). At each fixed \(X\) the maximum atom of \(D\) is at most \(3/|P_F|\), so
\begin{equation}\label{eq:infobudget}
 I(D;X)\le \log(Cn)-\log(|P_F|/3)=O_F(1).
\end{equation}
For a node \(w\) in the subtree rooted at \(A\), let \(\nu_w\) be the conditional law of \(D\) given \(X\in P_w\). For a child \(wh\) write
\[
 \delta_{wh}(n)=\|\nu_{wh}-\nu_w\|_{\rm TV},
\]
where total variation is the supremum of the absolute difference on events. Suppress the dependence on \(A,F\) for now.

For every fixed depth \(k>|A|\), where \(|A|\) denotes the original depth of \(A\), I have
\[
 \sum_{\substack{w\text{ below or equal to }A\\ |w|< k}}
 \sum_{h=1}^{b(w)}\frac{|P_{wh}|}{|P_A|}\,\delta_{wh}(n)^2
 \le \tfrac12 I(D;X).
\]
Indeed the information at node \(w\) is the weighted mean, over its children, of the relative entropies \(D_{\rm KL}(\nu_{wh}\Vert\nu_w)\), with weights \(|P_{wh}|/|P_w|\). Each relative entropy is at least \(2\delta_{wh}(n)^2\). To see this, merge outcomes into an event attaining the total variation and its complement. The log-sum inequality ensures that this can only decrease relative entropy. For event probabilities \(p,q\) the binary relative entropy
\[
 p\log(p/q)+(1-p)\log((1-p)/(1-q))
\]
is minimized at \(p=q\), where it vanishes, and its second derivative in \(p\) is at least four. The boundary cases follow by limits. Sum over nodes using the entropy chain rule for the successive child indices to obtain the displayed estimate.

Take a further diagonal subsequence on which all \(\delta_{wh}(n)\) have limits \(\delta_{wh}\) for every ordered sibling pair and every edge below its first node. For each fixed pair, letting \(n\to\infty\) and then \(k\to\infty\) gives
\begin{equation}\label{eq:tvbudget}
 \sum_{w\text{ below or equal to }A}\sum_h
 \pi([wh])\,\delta_{wh}^{\,2}<\infty .
\end{equation}

\medskip
\noindent\textbf{Retaining a subtree.}
Enumerate the ordered sibling pairs by positive integers \(j\). For the \(j\)-th pair choose positive thresholds \(\varepsilon_k\to0\) sufficiently slowly that the series in \eqref{eq:tvbudget} still converges after multiplying each summand by \(\varepsilon_{|w|}^{-2}\). For instance one can use threshold \(1/l\) on successive blocks of depths whose starting tails of \eqref{eq:tvbudget} are at most \(2^{-l}\). At all sufficiently large depths remove the cylinders \([wh]\) for which \(\delta_{wh}>\varepsilon_{|w|}\), starting so deep that their total mass is at most \(2^{-j-2}\). The thresholds and the starting depth may depend on the pair. Do this for every pair and let \(\sigma\) be the restriction of \(\pi\) to the paths left, normalized to have mass one. It is nonatomic. For each fixed pair \(A,F\),
\begin{equation}\label{eq:retainedtv}
 \delta_{wh}\longrightarrow0
 \quad\text{uniformly as }|w|\to\infty
 \quad\text{over edges below }A\text{ with }\sigma([wh])>0.
\end{equation}
The laws used in this estimate are still the original conditional laws with \(Y\) uniform in the whole of \(P_F\).

Keep the nodes of positive \(\sigma\)-mass and suppress stretches having only one positive child. More precisely, start at the first node with at least two positive children. From each such node \(w\), retain each original positive child \(wh\) as a branch and proceed down that branch to the first further node with at least two positive children. Every such stretch is finite, since an infinite stretch would give an atom. This defines a tree of splits with finitely many branches, at least two per split. A prefix of \(m\) splits is represented by the original cylinder \([wh]\) immediately after its last split. Distinct prefixes of \(m\) splits give disjoint original cylinders, and at every fixed depth there are only finitely many of them. At the \(i\)-th split of a path, let \(V_i\) be the difference of the sibling vectors for the first two positive children at that node, in their original numbering.

\medskip
\noindent\textbf{Two fixed clusters and a common cutoff.}
For an unoriented direction \(e\), call a path good at \(m\) for \(e\) if at least \(m/4\) of \(V_1,\ldots,V_m\) have nonzero projection onto \(e\). Each path can fail this condition for at most one direction.

Along a subsequence of \(m\to\infty\), the \(\sigma\)-mass of good paths in each cylinder has a limit for every direction between two sibling vectors, since there are only countably many choices. There are two positive sibling branches \(A,F\) for which these limits are both positive in the direction \(e\) between them. Indeed, if this were false, take any two branches at the first split. One would have limiting good mass zero in their direction \(d\). Every positive subcylinder there would have the same property, hence full limiting good mass in every other fixed direction. Thus all differences of the positive sibling vectors within that branch would have to be parallel to \(d\). But then paths there are good for \(d\) for large \(m\), a contradiction. Use the original sibling nodes immediately after the selected split as \(A,F\).

Let \(j\) be the index of that split. At each sufficiently large fixed \(m>j\) take, in each of \([A],[F]\), a median of the scale class at the \(m\)-th split under \(\sigma\), conditional on the good paths in that cylinder. Interchanging the two nodes if necessary and passing to a subsequence, assume the median for \(A\) is at least that for \(F\). Let \(R=R(n,m)\) represent the former class. In \([A]\) a \(\sigma\)-mass bounded below independently of \(m\) is good and reaches its \(m\)-th split at a class at least that of \(R\). In \([F]\) the good paths reaching that split at a class at most that of \(R\) also have mass bounded below.

For the latter paths in \([F]\) take the union \(F_m\subset P_F\) of the \emph{whole original cells} representing their prefixes of \(m\) splits. There is a fixed \(\beta>0\) with \(|F_m|\ge\beta n\), first taking \(m\) large and then \(n\) sufficiently large, since \(\pi\) dominates a fixed positive multiple of \(\sigma\). Each of these finitely many cells has diameter \(o(R)\), by comparison with a sibling point at its last split. Orient \(e\) from \(A\) to \(F\). Every unit direction from \(P_A\) to \(P_F\) converges uniformly to this orientation.

\medskip
\noindent\textbf{Visible splits.}
Keep \(X\) uniform on \(P_A\), with \(Y\) still uniform on \(P_F\). Fix a large integer \(M\). Among split nodes \(w\) within \([A]\) at split indices \(j+1,\ldots,m\), consider those whose scale class is at least that of \(R\) and for which
\[
 a_w=|e\cdot V_i|>0
\]
at their split index \(i\). Discard a fixed initial number of split indices, depending on \(M,A,F\), so that by \eqref{eq:retainedtv} the two positive children defining \(V_i\) have limiting total variation distances from \(\nu_w\) at most \(1/(4M^2)\). Denote the remaining collection by \(\mathcal W\). For sufficiently large \(m\) along the chosen subsequence and then for sufficiently large \(n\), I obtain
\begin{equation}\label{eq:visentropy}
 \sum_{w\in\mathcal W}\Pr(X\in P_w)\ge c_0 m
\end{equation}
with \(c_0>0\) independent of \(M\). Indeed the good paths just selected in \([A]\) encounter at least \(m/4-j-O_M(1)\) such nodes. Integrate this count against \(\sigma\), use domination by \(\pi\) up to a fixed factor, then pass to the finite sets at fixed \(m\).

\medskip
\noindent\textbf{A small translation spreads the distance law.}
For each scale class \(i\) represented in \(\mathcal W\), let \(\mathcal W_i\) denote its nodes in this collection. Take dyadic widths \(h_i,H_i\) with
\[
 h_i\le \tfrac1{10}\min_{w\in\mathcal W_i} a_w r_w,\qquad
 H_i\ge 10M\max_{w\in\mathcal W_i} a_w r_w,
\]
taking the largest and smallest dyadic widths satisfying the respective inequalities. Both are comparable to any scale of this class for fixed \(m,M\).

At \(w\in\mathcal W_i\), couple the two selected child laws by taking the same \(Y\) and a uniform point from each child. In a suitable order the resulting distances \(D^-,D^+\) satisfy
\[
 D^+-D^-=t+o(r_w),\qquad t=a_wr_w,
\]
uniformly. Indeed integrate the derivative of distance to \(Y\) on the segment between the two points. The direction to \(Y\) along this segment tends uniformly to \(e\), since its length is \(O(r_w)\), negligible relative to the scale at the split of \(A,F\). For large \(n\) each child law is within \(1/(2M^2)\) of \(\nu_w\) in total variation. Thus with \(\eta=1/(100M)\), for every finite union \(S\) of intervals,
\[
 \nu_w(S)\le \nu_w\big(S+t+[-\eta t,\eta t]\big)+1/M^2.
\]

Select at most one fine bin of width \(h_i\) from each coarse bin of width \(H_i\), using the half-open grids based at zero. Let \(S\) be the union of those selected in the even coarse bins. The sets \(S+kt+[-k\eta t,k\eta t]\) for \(0\le k<M\) are pairwise disjoint. For one fine bin this follows from \(h_i\le t/10\) and \(2M\eta\le1/50\), and bins chosen from different even coarse bins are separated by at least \(H_i\ge10Mt\). Iterating the preceding inequality and summing gives \(\nu_w(S)\le2/M\). The same bound holds for odd coarse bins, so the union of any such finite selection has \(\nu_w\)-mass at most \(4/M\).

Now take \(Y'\) uniform on \(F_m\), independent of \(X\), and put \(D'=|X-Y'|\), \(D'_s=\lfloor D'/s\rfloor\). Conditional on \(X\in P_w\), the law of \(D'\) is dominated by \((|P_F|/|F_m|)\nu_w\le\beta^{-1}\nu_w\). Select a most probable fine bin under this law in each occupied coarse bin. The total mass of the selected bins is at most \(4/(\beta M)\). Equivalently this bounds the mean, over the coarse bin, of the greatest conditional fine-bin probability. Entropy is at least the negative logarithm of the greatest atom, so Jensen's inequality gives
\[
 H(D'_{h_i}\mid D'_{H_i},\, X\in P_w)\ge\log(\beta M/4).
\]

\medskip
\noindent\textbf{Summing over scale classes.}
Nodes of a common scale class are incomparable in the tree. For each \(i\), condition on the partition of \(P_A\) into the \(P_w\) for \(w\in\mathcal W_i\) and their complement. This can only decrease \(H(D'_{h_i}\mid D'_{H_i})\) on average. Summing and using \eqref{eq:visentropy} gives, for \(M>4/\beta\),
\[
 \sum_i H(D'_{h_i}\mid D'_{H_i})\ge c_0m\log(\beta M/4).
\]
For fixed \(M,m\) the dyadic partitions are nested and the bands \([h_i,H_i]\) from different classes are disjoint for large \(n\). The sum is at most the entropy at the finest selected width \(h_*\gg_{M,m}R\). Given \(X\) and the selected cell of \(Y'\), the distance lies in an interval of length \(o(h_*)\). Let \(W\) denote this cell. I check that \(H(W)\le mB/\beta+o(1)\) for fixed \(m\) as \(n\to\infty\).

For a prefix \(\ell\) of \(m\) splits, let \(q_\ell\) be the product of the original limiting probabilities \(p_{w,h}\) of the chosen children at just these \(m\) split nodes, omitting all intervening edges. Then \(\sum_\ell q_\ell\le1\) because the retained child probabilities at each split sum to at most one. The entropy of \(W\) is at most \(\mathbb E\log(1/q_W)\) by the log-sum inequality. At each split index \(i\) the corresponding original split nodes \(w\) are incomparable. In the limiting law of \(W\), the chance of using \(wh\) is at most \(\pi([wh])/\beta\) since \(F_m\) has limiting mass at least \(\beta\). The contribution of index \(i\) to the limiting expectation is therefore at most
\[
 \frac{1}{\beta}\sum_{w}\pi([w])\sum_h p_{w,h}\log(1/p_{w,h})
 \le B/\beta.
\]
This proves the entropy estimate. Using \eqref{eq:infobudget} with \(F_m\) in place of \(P_F\) gives
\[
 H(D'_{h_*})\le H(D'_{h_*}\mid X)+I(D';X)
 \le mB/\beta+1+\log(3C/\beta)+o(1).
\]
Choose \(M\) with \(c_0\log(\beta M/4)>B/\beta\), then \(m\) sufficiently large on the selected subsequence and finally \(n\) sufficiently large. This is the desired contradiction.
\end{proof}

\section{A quantitative incidence bound inside a hierarchy}\label{sec:tree-incidence}

In this section take the hierarchy of Theorem~\ref{thm:hierarchy} with the bound on the split entropies omitted. Assume general position and \(D(P_n)\le Cn\). The finite numbers of children, their probabilities and the scales in different branches are unrestricted. Pass to a subsequence on which the ratios of every two fixed scales have limits. As in Theorem~\ref{thm:hierarchy}, the path probability \(\pi\) is nonatomic. I use natural logarithms.

\begin{theorem}\label{thm:tree-tail}
Let \(\mathcal G_n\) be any collection of direct motions with at least two matches whose linear parts tend uniformly to the identity. There are absolute constants \(c,C_1>0\) such that for every \(K\ge 2\),
\[
 \limsup_{n\to\infty}
 \frac{1}{n^3}\sum_{g\in\mathcal G_n:\,k_g\ge K} k_g^2
 \le C_1\exp(-c\sqrt{\log K}).
\]
\end{theorem}

\begin{corollary}\label{cor:tree-local}
Let \(A,F\) be fixed sibling nodes. Restrict \eqref{eq:quad} to \(p,q\in P_A\) and \(p',q'\in P_F\). Suppose both matches must be in a set \(V_n\subseteq P_n^2\) with \(\limsup |V_n|/n^2\le a\le1\), \(a>0\). Then the number of these quadruples, divided by \(n^3\), has upper limit
\[
 \ll a^{3/2}(1+\log(1/a))^2.
\]
\end{corollary}
\begin{proof}
Their direct motions have linear parts tending uniformly to the identity, since both oriented segments are asymptotic to the same nonzero vector times the scale of the parent of \(A,F\). For motions with at most \(K\) matches, the proof of Proposition~\ref{prop:restricted} with dyadic summation only up to \(K\) gives an upper limit \(O(a^{3/2}\log(2K))\). For the rest apply Theorem~\ref{thm:tree-tail}. Take \(\log K\) a sufficiently large absolute multiple of \((1+\log(1/a))^2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree-tail}]
Give each motion weight \(w_g=k_g^2/n^3\) and let \(\rho_g\) be its uniform probability on the matches. The resulting measure on motions and a sampled match has mass at most six by \eqref{eq:energy}. Its marginal on the match is bounded by six times uniform probability on \(P_n^2\). Indeed, fixing \(p\mapsto q\), there are at most \(3n\) choices of a second match, each determining the direct motion, and \(k_g\le 2(k_g-1)\). I use this domination even when the motions are restricted.

\medskip
\noindent\textbf{Finite events and order.}
Take a fixed finite truncation of the tree, stopped at a cut of cylinders meeting every path. List its split scales in decreasing order of their comparability classes. At each such event all nodes of that class split, and every other cell keeps a single child of probability one. Follow the two paths of a match only until one first reaches the cut. At an event with both cells still active, let \(u,v\) be these cells and \(a=\pi([u]), b=\pi([v])\). The whole mass of \(\rho_g\) in source cell \(u\) goes into target cell \(v\), and conversely. Indeed, two sites of \(u\) are at distance negligible compared with every previous event scale, whereas a target outside \(v\) diverged from it at one of those scales. This applies also to targets in cells already stopped. The same reasoning gives a partial bijection between occupied children at the current event, including the stopping event. For a split this uses the negligible diameter within a child and the nonzero scaled gap between different children.

Choose a common representative scale for each event. Multiply the child vectors by the limiting ratio of their node scale to this representative, and at unary steps use the vector zero. Write \(x_i,y_j\) for the resulting child vectors of \(u,v\). The difference \(y_j-x_i\) is the same for all child pairs used by a given \(g\) in this rectangle. Indeed, the differences of two matched source points and of the corresponding targets agree up to an error negligible at this scale, since the linear part tends uniformly to the identity. There are only finitely many limiting vector differences in this fixed truncation, so this equality of vectors holds for all sufficiently large \(n\). In particular the partial bijection is increasing for the orders by projection on any fixed direction separating every list of distinct child vectors in the truncation.

\medskip
\noindent\textbf{A bound from ordered child ranks.}
At such a pair of cells let \(p_i,q_j\) denote the child probabilities under \(\pi\) in the chosen orders. Set
\[
 s_i=\sum_{h<i}p_h+p_i/2,\qquad
 t_j=\sum_{h<j}q_h+q_j/2,\qquad Z_{ij}=(s_i-t_j)^2.
\]
Write \(r_{ij}\) for the conditional child-pair probabilities under \(\rho_g\). Their positive entries form an increasing partial matching. If \(d_1,d_2\) are the total variation distances of the two marginal laws from \(p,q\), respectively, then \(|s_i-t_j|\le d_1+d_2\) on this matching. In fact the two midpoint ranks for the actual marginal laws coincide, and each differs from the corresponding reference midpoint rank by at most the total variation distance. The elementary inequality
\[
 \sum_i\sqrt{a_i b_i}\le 1-\tfrac12\|a-b\|_{\rm TV}^2
\]
for probability vectors follows by Cauchy--Schwarz on the difference and sum of their square roots. Apply it to both marginals and take their geometric mean. Another Cauchy--Schwarz on the matched entries gives
\[
 \sum_{i,j} r_{ij}^{1/2}(p_iq_j)^{1/4}\exp(Z_{ij}/8)
 \le \exp\big((d_1+d_2)^2/8-(d_1^2+d_2^2)/4\big)\le1.
\]
Multiply these transition estimates on the finite tree of matched paths, stopping at the first cut. If \(a_*,b_*\) denote the final source and target cylinder probabilities and \(r_*\) their common matched mass, this gives
\begin{equation}\label{eq:matched-rank}
 \mathbb E_{\rho_g}\left[\frac{(a_*b_*)^{1/4}}{r_*^{1/2}}
                 \exp\left(\tfrac18\sum Z\right)\right]\le1.
\end{equation}
Here \(\sum Z\) sums the scores actually encountered through stopping. The product of conditional matched probabilities is \(r_*\) by the partial bijections.

For two independent \(\pi\)-paths put \(\delta_u=1-\max_i p_i\), \(\delta_v=1-\max_j q_j\). Under the independent transitions the two midpoint ranks have means \(1/2\) and their variances are \((1-\sum_i p_i^3)/12\) and \((1-\sum_j q_j^3)/12\), by subdividing the uniform law on \([0,1]\). Thus the conditional mean of \(Z\) is at least \((\delta_u+\delta_v)/12\). Since \(0\le Z\le1\), the chord bound for \(e^{-Z}\) and multiplication of transition estimates give, with \(c_0=(1-e^{-1})/12\),
\begin{equation}\label{eq:independent-rank}
 \mathbb E_{\pi\otimes\pi}\exp\left(c_0\sum(\delta_u+\delta_v)-\sum Z\right)\le1.
\end{equation}
Throughout the argument independent path events on a fixed truncation have physical probabilities tending to their \(\pi\otimes\pi\) probabilities.

\medskip
\noindent\textbf{Controlling matched masses.}
Fix a large \(K\) and use motions with \(k_g\ge K\). Order sites by any tree order for which each cylinder of this truncation is a consecutive interval. Divide them into \(m=\lfloor K^{1/3}\rfloor\) consecutive bins of nearly equal sizes. For the source marginal \(\rho_g^1\),
\[
 \limsup_{n\to\infty}\sum_g w_g\,m\sum_B\rho_g^1(B)^2
 \le 3+6m/K.
\]
For distinct matched sites in \(B\), the count is at most \(3n|B|^2\), by fixing the sources and one target. Sampling the same match twice contributes at most \(6m/K\). The bound holds equally for the target marginal \(\rho_g^2\).

For \(R>1\), outside a set of motion and match samples of upper limiting mass \(O(1/R)\), along both paths every cylinder \(U\) satisfies
\begin{equation}\label{eq:matched-mass}
 R^{-1}\pi(U)\le \rho_g^i(U)\le R\max(\pi(U),K^{-1/5})
 \qquad (i=1\text{ or }2\text{ on its respective path}).
\end{equation}
For the lower bound, take the maximal violating cylinders, which are disjoint and have total marginal mass at most \(1/R\). For the upper bound, mark bins of marginal mass greater than \(R/(20m)\). Their total marginal mass averaged with weights \(w_g\) is \(O(1/R)\) by the second moment estimate. A cylinder of probability \(a\) meets at most \(2ma+3\) bins for all sufficiently large \(n\) at fixed truncation. Unmarked bins therefore contribute at most \(R\max(a,K^{-1/5})/2\) for large \(K\). At least half the marginal mass of every violating cylinder is in marked bins, so taking maximal violating cylinders proves the assertion.

\medskip
\noindent\textbf{A preliminary vanishing tail.}
I first show
\begin{equation}\label{eq:vanishing-tail}
 \lim_{K\to\infty}\limsup_{n\to\infty}\sum_{g:\,k_g\ge K}w_g=0 .
\end{equation}
On a \(\pi\)-path the sum of \(1-\max p_i\) diverges almost surely. Indeed, if the sum is finite, almost surely the path eventually takes a largest child at every step, breaking ties by a fixed rule. To see this, stop just before the sum first exceeds a fixed integer. The expected number of other choices before that stop is at most that integer by conditioning, and one can then take the union over integers. Eventual largest choices with finite sum would give positive mass to that path by the infinite product formula, contradicting nonatomicity.

Truncate at a common depth tending to infinity. At the first stop one path has traversed this full depth, so \(\sum(\delta_u+\delta_v)\) tends to infinity in independent path probability. By \eqref{eq:independent-rank}, the same holds for \(\sum Z\). Fix \(R\) and a large score threshold \(H\), then fix a depth for which the independent probability of \(\sum Z<H\) is arbitrarily small. The match domination at the start of the proof bounds the mass of these samples. For \(K\) sufficiently large all cylinder masses of the fixed truncation exceed \(K^{-1/5}\). Apart from the exceptions in \eqref{eq:matched-mass}, \(r_*\le R\min(a_*,b_*)\), so \eqref{eq:matched-rank} bounds the remaining mass by \(6\sqrt R e^{-H/8}\). Taking \(R\) large, then \(H\) large in terms of \(R\), proves \eqref{eq:vanishing-tail}.

\medskip
\noindent\textbf{A single range of multiplicities.}
Now restrict to \(K\le k_g<2K\). Put
\[
 s=\sqrt{\log K},\quad T=(\log K)/10,\quad
 \theta=e^{-s/2},\quad \eta=e^{-s/100},\quad R=e^{c_2s}
\]
with \(c_2>0\) a sufficiently small absolute constant. Stop each path when its cylinder probability first falls to or below \(e^{-T}\), and as before stop the pair when one path stops. This gives a finite truncation by nonatomicity and finite branching. I show the upper limiting mass of this range is \(O(e^{-c_3s})\) for an absolute \(c_3>0\). Discard the exceptions in \eqref{eq:matched-mass}.

First suppose every chosen transition probability on both paths through stopping is larger than \(e^{-s}\). For independent paths define the cost of a child choice to be \(B_i=\min(1,\log(1/p_i)/s)\), with the same definition on the second path. At a node of largest probability \(1-\delta\) the conditional mean of \(B_i\) is at most \(2\delta\) for \(s\ge1\), since \((1-\delta)\log(1/(1-\delta))\le\delta\). The chord bound on \(e^{B_i}\) shows that
\[
 \mathbb E_{\pi\otimes\pi}\exp\left(\sum (B_i+B_j)-4\sum(\delta_u+\delta_v)\right)\le1.
\]
Here \(B_j\) refers to the second path. In the case considered the first sum is at least \(T/s=s/10\). Hence apart from independent probability \(O(e^{-c_4s})\), I have \(\sum(\delta_u+\delta_v)\ge s/80\), and then \(\sum Z\ge c_0s/160\) by \eqref{eq:independent-rank}, except on another such exceptional event. The mass of the exceptional events is controlled by match domination. Both final masses exceed \(e^{-T-s}\ge K^{-1/5}\) for large \(K\), so \eqref{eq:matched-rank} and \eqref{eq:matched-mass} bound the remaining mass by
\[
 6\sqrt R \exp(-c_0s/1280).
\]
Choose \(c_2<c_0/1280\).

Otherwise some transition has probability at most \(e^{-s}\), say \(p_i\le e^{-s}\). At that event \(a,b>e^{-T}\) and \(a\le R^2 b\) by \eqref{eq:matched-mass} and equality of the matched parent masses. Equality also holds for the matched child masses, so
\[
 b q_j\le R^2\max(a p_i,K^{-1/5}),\qquad
 q_j\le R^4e^{-s}+R^2 K^{-1/10}\le\theta.
\]
This argument is symmetric. Thus at some event both choices have conditional probability at most \(\theta\).

For a parent \(u\) put \(Q_u=\sum_{i:p_i\le\theta}p_i\), with the analogous notation for \(v\). Under independent paths the probability of an event where both choices have probability at most \(\theta\) and both \(Q_u,Q_v<\eta\) is at most
\[
 \mathbb E_{\pi\otimes\pi}\sum_{\text{events through stopping}}
     \1_{Q_u,Q_v<\eta}\,Q_u Q_v
 \le \eta(1+2T/s).
\]
Indeed the expected sum of \(Q_v\) is the expected number of such small choices on the second path alone, at most \(1+2T/s\) since each costs at least \(s/2\) in negative log probability. Match domination disposes of this case too.

\medskip
\noindent\textbf{Localizing at a large collection of small children.}
It remains to bound samples encountering a parent \(u\) with \(Q_u\ge\eta\) and taking a child of probability at most \(\theta\) there, or the symmetric target event. Count the former. The number of such eligible parents on a single path through stopping is at most \(N=1+T/\eta\), even allowing any child at those parents. Indeed, the largest child probability there is at most \(\max(1-\eta,\theta)=1-\eta\).

At each event take all pairs of active parents \(u,v\) with \(Q_u\ge\eta\). Write \(k_{g,uv}\) for the count of matches in this rectangle whose source child has probability at most \(\theta\). For fixed \(g\), summing over the rectangles with \(k_{g,uv}>0\) gives
\begin{equation}\label{eq:tree-weight}
 \sum_{u,v}\sqrt{ab}\le N.
\end{equation}
In fact the sum of \(a\) over them is at most \(N\), by uniqueness of the corresponding target parent at an event and the bound on source paths. The sum of \(b\) is also at most \(N\). Along any target path the corresponding occupied source parents are nested, since the matched sources of a smaller target cell lie in the corresponding larger source cell whenever the target cells are nested. This follows from the two-way correspondence of occupied parent cells established above. Thus there are at most \(N\) of them, and integration then Cauchy--Schwarz proves \eqref{eq:tree-weight}.

In each rectangle group all possible matches with the indicated source restriction by the vector \(z=y_j-x_i\). The limiting size divided by \(n^2\) of the group is
\[
 m_{uv,z}=ab\sum_{i,j:\ p_i\le\theta,\ y_j-x_i=z}p_i q_j
 \le ab\theta.
\]
Here for each \(j\) at most one \(i\) occurs. Moreover \(\sum_z m_{uv,z}\le ab\). For a fixed motion, all its matches counted in \(k_{g,uv}\) belong to just one such group. The proof of Proposition~\ref{prop:restricted} with summation up to \(2K\), applied separately to these finitely many groups, therefore yields
\[
 \limsup_{n\to\infty}n^{-3}\sum_g k_{g,uv}(k_{g,uv}-1)
 \ll (\log(2K))\sum_z m_{uv,z}^{3/2}
 \le (\log(2K))(ab)^{3/2}\sqrt\theta.
\]

Set \(h_g\) equal to the count of matches encountering at least one of the indicated events. Motions with \(h_g\le K e^{-s/100}\) contribute at most \(6e^{-s/100}\) to \(\sum_g w_g h_g/k_g\). For the others, Cauchy--Schwarz and \eqref{eq:tree-weight} give
\[
 h_g^2\le N\sum_{u,v}\frac{k_{g,uv}^2}{\sqrt{ab}}.
\]
The contribution of the diagonal terms \(k_{g,uv}\) on the right is at most \(N^2 e^T k_g\), since \(a,b>e^{-T}\) and each match occurs at most \(N\) times. This is less than \(h_g^2/2\) for large \(K\). Also \(k_g h_g\le2e^{s/100}h_g^2\) on these motions. Finally, summing over all eligible rectangles even without any occupancy restriction gives \(\sum_{u,v}ab\le N\) by integration over independent paths. Hence the upper limiting mass from this case is
\[
 \ll e^{s/100}N^2\sqrt\theta\log(2K)+6e^{-s/100}
 \ll e^{-c_5s}
\]
for some absolute \(c_5>0\). The target case follows by interchanging the paths. This finishes the single-range estimate.

Sum over any finite set of consecutive dyadic ranges from \(K\) upwards and use \eqref{eq:vanishing-tail} for the remainder. The resulting series \(\sum_{j\ge0}\exp(-c_3\sqrt{\log K+j\log 2})\) is \(O(\exp(-c\sqrt{\log K}))\) for some \(c>0\). Enlarging the absolute constant for bounded \(K\) proves the theorem.
\end{proof}

\section{Exclusion of all separated hierarchies}\label{sec:tree-exclusion}

\begin{theorem}\label{thm:tree-exclusion}
Suppose the sets in Theorem~\ref{thm:hierarchy} are in general position. Then \(D(P_n)/n\to\infty\) even with the hypothesis on the entropies of the splits omitted.
\end{theorem}

I use the estimates of Section~\ref{sec:tree-incidence} to limit the information carried by a distance about two endpoint labels. The key choice is to retain a path's full history up to its final split, and only a scalar projection at that split. A large jump in the negative log probability can then help the lower bound even if many branches have identical projections.

\begin{lemma}\label{lem:tree-info}
Under the hypotheses of Section~\ref{sec:tree-incidence}, let \(A,F\) be fixed siblings. Let \(X,Y\) be independent uniform sites in subsets of \(P_A,P_F\), each subset of size at least \(\beta n\) for a fixed \(\beta>0\). Let \(U=U(X), V=V(Y)\) be labels with nonnegative integer costs \(J=J(U), L=L(V)\), where \(J\ge L\) for all choices. At each cost \(j\) let the number of possible labels on either side be at most \(B e^j\). If the costs are bounded independently of \(n\), then
\[
 \limsup_{n\to\infty}\Big(I((U,V);|X-Y|)-
 \mathbb E[J/2+11\log(1+J)]\Big)\le C_{B,\beta,C}.
\]
The constant is independent of the upper bound on the costs. All logarithms and information quantities in this section use base \(e\).
\end{lemma}
\begin{proof}
Within each cost \(j\) subdivide each label into parts of at most \(\lceil n e^{-j}\rceil\) sites. The number of refined labels there is at most \((B+1)e^j\). Refining only increases the information, so I continue with these labels.

Fix \(j\ge l\) and consider pairs at costs \(j,l\). Possible matches within a common first label have upper limiting density at most \(e^{-j}\) in \(P_n^2\). Matches within a common second label have upper limiting density at most \(e^{-l}\). Partition the latter family arbitrarily into \(\lceil e^{j-l}\rceil\) parts of nearly equal sizes. Apply Corollary~\ref{cor:tree-local} to the union of the first family with each part. Its upper limiting density is at most \(2e^{-j}\), and one may also use the bound one. Summing, I find that ordered pairs of edges with the same two labels and the same distance at these costs number at most
\[
 O\big(n^3 e^{-l-j/2}(1+j)^2\big)+o(n^3)
\]
at fixed costs.

Write \(D=|X-Y|\), \(W=(U,V)\), and \(b_{jl}=\Pr(J=j,L=l)\). Conditional on these costs when \(b_{jl}>0\), the law of the edge is uniform on at least \(b_{jl}\beta^2 n^2\) pairs. The preceding count divided by the square of this last lower bound thus bounds the sum of squared probabilities of \((W,D)\) under the conditioning. Entropy is at least the negative logarithm of this sum by Jensen's inequality. Consequently
\[
 H(W,D\mid J=j,L=l)
 \ge \log n+l+j/2-2\log(1+j)+2\log b_{jl}-O_\beta(1).
\]
Since there are only finitely many costs, the estimate holds for all sufficiently large \(n\) with a constant independent of their maximum. On the same event \(H(W)\le j+l+2\log(B+1)\) and \(H(D)\le\log(Cn)\), where here both entropies refer to the conditional law. Applying the chain rule to the cost pair and using \(I((J,L);D)\le H(J,L)\) yields
\[
 I(W;D)\le \mathbb E[J/2+2\log(1+J)]+3H(J,L)+O_{B,\beta,C}(1).
\]
Compare the cost law with the probability on \(j\ge l\ge0\) proportional to \((1+j)^{-3}\). The log-sum inequality gives \(H(J,L)\le3\mathbb E\log(1+J)+O(1)\), proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree-exclusion}]
Suppose \(D(P_n)\le Cn\) along a subsequence. Use the proof of Theorem~\ref{thm:hierarchy} up to and including the construction of the tree of splits, in particular \eqref{eq:retainedtv}. This gives the original nonatomic probability \(\pi\), its normalized restriction \(\sigma\) to a set of positive probability, and the resulting tree with single-child stretches suppressed. At a split \(w\) write \(p_{w,h}\) for the conditional child probabilities under \(\sigma\) on this tree. Only positive children are used. I use the original node \(w\) at which the genuine split occurs and its original vectors \(v_{w,h}\). The mass just before the split equals \(\sigma([w])\). A finite prefix after the split is represented by the original child cylinder, whose \(\sigma\)-mass is unchanged up to the next genuine split.

\medskip
\noindent\textbf{Stopping and projected costs.}
On a \(\sigma\)-path let \(S_i\) denote the negative logarithm of the mass of the prefix after \(i\) splits, with \(S_0=0\). Given a positive integer \(T\), stop at the first \(\tau\) such that \(S_\tau\ge T\). The stopping depth is bounded at fixed \(T\), and tends uniformly to infinity as \(T\) grows, by finite branching and nonatomicity.

For an unoriented direction \(e\), define
\[
 q_{w,h}^e=\sum_{b:\ e\cdot v_{w,b}=e\cdot v_{w,h}}p_{w,b}.
\]
Write \(P_i^e\) for the sum of \(-\log q_{w,h}^e\) along the first \(i\) transitions. Let \(d_e\) count the splits through stopping at which the positive children have at least two distinct projected values along \(e\). Put
\[
 a=S_{\tau-1},\qquad g=S_\tau-S_{\tau-1},\qquad
 h_e=P_\tau^e-P_{\tau-1}^e,\qquad
 m_e=\max(T,a+h_e)+2\log(1+\tau).
\]
All these are functions of the stopped path. Call it good for \(e\) if
\begin{equation}\label{eq:tree-good}
 P_\tau^e+d_e\ \ge\ m_e/2+20\log(2+m_e).
\end{equation}

There is a sequence of \(T\to\infty\) along which, for any two distinct fixed directions \(e,f\), the probability of failing for both tends to zero. To see this, for an integer \(N\) choose \(T\) among the integers in \([N,2N]\) so that
\begin{equation}\label{eq:tree-overshoot}
 \Pr_\sigma\{\tau+S_\tau-T<N^{1/3}\}=O(N^{-1/3}).
\end{equation}
For each path the displayed event requires a stopping index at most \(N^{1/3}\), and for any such index at most \(1+N^{1/3}\) integers lie within the permitted distance of its \(S_i\). Averaging proves the choice.

At any node, the two projections along distinct directions determine the child. Thus
\[
 \sum_h p_{w,h}\frac{q_{w,h}^e q_{w,h}^f}{p_{w,h}}\le1.
\]
In particular \(\exp(S_i-P_i^e-P_i^f)\) is a nonnegative supermartingale starting at one. Stopping on first exceeding \(N\) shows that outside probability at most \(1/N\), simultaneously at all indices up to \(\tau\),
\[
 P_i^e+P_i^f\ge S_i-\log N.
\]
Using this at \(\tau\) and \(\tau-1\) gives
\[
 P_\tau^e+P_\tau^f\ge a+\max(g,h_e+h_f)-\log N.
\]
Since \(g\ge T-a\), the elementary inequality
\[
 \max(T-a,h_e)+\max(T-a,h_f)\le T-a+\max(g,h_e+h_f)
\]
holds by considering which entries exceed \(T-a\). Also \(d_e+d_f\ge\tau\) because each split has distinct child vectors. It follows that
\[
 P_\tau^e+d_e+P_\tau^f+d_f-(m_e+m_f)/2
 \ge (S_\tau-T)/2+\tau-2\log(1+\tau)-\log N .
\]
Both \(m_e,m_f\le S_\tau+2\log(1+\tau)\), since each projected cost is at most the full cost. Outside the exceptions in \eqref{eq:tree-overshoot} the last lower bound exceeds \(20\log(2+m_e)+20\log(2+m_f)\) for large \(N\). Indeed \(z=S_\tau-T+\tau\ge N^{1/3}\) and the logarithms being subtracted or compared are \(O(\log(2+N+z))=o(z)\) uniformly there. This proves the assertion for each fixed pair of directions.

Pass to a diagonal subsequence on which the good mass in each cylinder converges for each of the countably many sibling directions. There are two fixed positive sibling branches \(A,F\) with positive limiting good mass on both sides for their mutual direction \(e\). Otherwise choose any two branches at the first split. One has limiting good mass zero for their direction \(f\). In every positive subcylinder of this branch every other fixed sibling direction has full limiting good mass by the assertion for two directions. Consequently all positive sibling differences inside this branch are parallel to \(f\). Then \(P_\tau^f=S_\tau-O(1)\) and \(d_f\ge\tau-O(1)\) there. Since \(S_\tau\ge T\) and \(m_f\le S_\tau+2\log(1+\tau)\), these paths are good for \(f\) for large \(T\), a contradiction. Use the original sibling cylinders as \(A,F\). Write \(j_0\) for the split index at which they diverge.

\medskip
\noindent\textbf{Choosing the two populations.}
For every sufficiently large \(T\) on the subsequence both branches have good mass at least \(b>0\) in direction \(e\). Take medians of the scale class of the stopping split conditional on these good paths within each branch. Interchanging \(A,F\) if necessary, I arrange one of the following cases with a common scale class represented by \(R\).
\begin{enumerate}
\item There is good mass at least \(b/4\) in \(A\) stopping at or above the class of \(R\), and good mass at least \(b/4\) in \(F\) stopping strictly below it.
\item There is good mass at least \(b/4\) in both branches stopping exactly at this class.
\end{enumerate}
If the medians differ, take the larger as the class of \(R\) and make its branch \(A\). For equal medians take their common class. If either branch has the specified mass strictly below it, make that branch \(F\). Otherwise the second case holds. In case 1 select the paths indicated. In case 2 further compare the medians of \(m_e\) among the indicated paths in the two branches. Make the larger median's branch \(A\) and select those at or above that median in \(A\), and those at or below the same value in \(F\). The selected masses are at least \(b/8\), and each selected \(m_e\) on the first side is at least every selected \(m_e\) on the second.

For selected paths in \(A\), use as a label the original node \(w\) of their stopping split and the scalar projection \(e\cdot v_{w,h}\) of the child chosen there. Its integer cost is \(J=\lfloor m_e\rfloor\), well defined since the label determines \(a,\tau,h_e\). In case 2 use the same labeling in \(F\), with cost \(L=\lfloor m_e\rfloor\). For either labeling, the number of labels of cost \(j\) is at most \(B e^j\) for an absolute \(B\). Indeed, assign each such label weight
\[
 \frac{\sigma([w])q_{w,h}^e}{(1+\tau)^2}
 =\frac{\exp(-a-h_e)}{(1+\tau)^2}\ge e^{-m_e}.
\]
At fixed \(\tau\) these weights sum to at most \((1+\tau)^{-2}\), counting each projected value just once. Summing over \(\tau\) proves the bound even when only some children of a projection class stop.

For \(F\) in case 1 use the original cells immediately before the indicated stopping splits. Each has \(\sigma\)-mass greater than \(e^{-T}\) and diameter \(o(R)\) since the stopping scale is strictly smaller. Keep only the maximal such cells under inclusion. They are disjoint, at most \(e^T\) in number, and their union covers the indicated paths. Use the cell as the label, with cost \(L=T\). Thus \(J\ge L\) for all choices in both cases.

Construct finite populations realizing these labels. On the first side, each selected stopping prefix, including its actual final child, is represented by a disjoint original cell. Retain an arbitrary subset of \(\lfloor c_* n\sigma(\text{prefix})\rfloor\) sites in that cell, with \(c_*>0\) fixed so that \(\pi\ge 2c_*\sigma\). This is possible for all large \(n\) at fixed \(T\). Use the union of these subsets. Its uniform law on prefixes tends to \(\sigma\) conditioned on the selection. Do the same on the second side in case 2. In case 1 use the whole maximal cells in \(F\). The resulting two populations each have size at least \(\beta n\) for a constant \(\beta>0\) independent of \(T\). Denote independent uniform samples by \(X,Y\), their label pair by \(W\), and their distance by \(D\). In the rest of the proof write \(\mathbb E_*\) for expectation over the limiting selected prefix law in \(A\).

By Lemma~\ref{lem:tree-info},
\begin{equation}\label{eq:tree-info-upper}
 \limsup_{n\to\infty} I(W;D)
 \le \mathbb E_*\big[m_e/2+11\log(1+m_e)\big]+O_{\beta,C}(1).
\end{equation}
For fixed \(T\) all costs are bounded by finiteness of the stopped tree.

\medskip
\noindent\textbf{Reading the distance only on the scales used by each label.}
I prove
\begin{equation}\label{eq:tree-info-lower}
 \liminf_{n\to\infty} I(W;D)
 \ge \mathbb E_*[P_\tau^e+d_e]-O(1),
\end{equation}
with a constant independent of \(T\). At a split \(w\) after index \(j_0\) in \(A\), let \(E_w\) be the event that the selected path of \(X\) traverses the split, possibly as its stopping split. This is a function of \(W\) since the first label specifies the final parent. For \(E_w\) of positive probability let \(Z_w\) be the projection of the chosen child, considered under that conditional law. Every traversed split has scale class at least that of \(R\).

Call \(w\) visible if its positive children in the retained tree have more than one projected value, whether or not all these children are used by the selection. Let \(a_w\) be the span of those values and \(\xi_w\) the minimum positive gap. Set \(t_w=a_wr_w\). Fix \(M\) large enough that \(\log(\beta M/5)-\log 42-\log 2\ge1\). Ignore a fixed number of initial split indices so that for every remaining traversed node all its positive children have limiting total variation discrepancy less than \(1/(4M^2)\) from the original parent distance law for the pair \(A,F\), by \eqref{eq:retainedtv}. This choice can be made for either orientation of the fixed pair.

Group the remaining traversed visible nodes by scale class \(i\), writing \(\mathcal W_i\) for a nonempty group. Take dyadic widths \(H_i,h_i\) respectively the smallest at least \(10M\max_{w\in\mathcal W_i}t_w\) and largest at most \(\min_{w\in\mathcal W_i}\xi_wr_w/100\). For each \(w\in\mathcal W_i\) take a dyadic width \(l_w\in(t_w/20,t_w/10]\). Write \(D_h=\lfloor D/h\rfloor\).

I detail the entropy estimates at \(w\) to account for the restricted populations. Coupling the two original child laws at the extreme projections using a common point in \(P_F\) produces distances differing by \(t_w+o(r_w)\) up to sign. This follows by integrating the gradient of distance, which converges uniformly to the signed direction \(e\). Thus the small translation argument in Theorem~\ref{thm:hierarchy} gives original parent probability at most \(4/M\) to a choice of at most one \(l_w\)-bin per \(H_i\)-bin, even if each chosen bin is enlarged by \(t_w/100\) at both ends. Indeed their enlarged widths are at most \(0.12t_w\), so the \(M\) translates with the accumulated errors are still disjoint within either parity of the coarse bins. Each original positive child law gives the enlarged set probability at most \(4/M+1/(2M^2)\) for large \(n\). With the same second point in \(P_F\), any reweighting inside such a child changes the distance by at most its diameter \(o(r_w)\) in a coupling. Finally restricting the second point to the selected population costs a factor at most \(1/\beta\). Selecting a most probable middle bin in each occupied coarse bin and using Jensen's inequality as in Theorem~\ref{thm:hierarchy} gives
\[
 H(D_{l_w}\mid D_{H_i},E_w)\ge\log(\beta M/5).
\]
For fixed \(Y\), distinct projected child values give distances differing by at least \(\xi_wr_w/2\) for large \(n\), and the full range has diameter at most \(2t_w\). Thus \(D_{h_i}\) determines \(Z_w\) given \(Y,E_w\), and at most \(42\) values of \(D_{l_w}\) are possible there. Independence, conditioning and nesting yield
\[
 H(D_{h_i}\mid D_{l_w},E_w)
 \ge H(D_{h_i}\mid Y,E_w)-H(D_{l_w}\mid Y,E_w)
 \ge H(Z_w)-\log 42.
\]

On the other hand, on \(E_w\) the value of \(W\) confines \(D\) to an interval of length \(o(h_i)\). To verify this, the final parent of the first label has scale no larger in class than that of \(w\). Two first sites of that label have difference \(O(r_{\rm final})\) with projection \(o(r_{\rm final})\) along \(e\), by the common projected child value. Changing the first site thus changes distance by \(o(r_{\rm final})\) uniformly, by the same gradient estimate. Two second sites of their common label change the distance by \(o(R)\), using either their cell diameter in case 1 or their common projected child value at scale class \(R\) in case 2. These estimates hold uniformly on the finite truncation at fixed \(T\). Therefore
\[
 H(D_{h_i}\mid D_{H_i},W,E_w)\le\log 2.
\]
Combining the bounds gives
\[
 I(W;D_{h_i}\mid D_{H_i},E_w)\ge H(Z_w)+1.
\]

Within one class the events \(E_w\) are disjoint, since scales strictly decrease along a path. Their partition together with the complement is determined by \(W\). The chain rule thus bounds \(I(W;D_{h_i}\mid D_{H_i})\) from below by the sum of the last lower bounds weighted by \(\Pr(E_w)\). The bands for different classes are nested in order without overlap for sufficiently large \(n\) at fixed \(T\), so their conditional mutual informations sum to at most \(I(W;D)\). This step requires resolution of the distance by a label only through its own stopping scale.

Pass to the limiting selected prefix law on the finite truncation. Relative entropy of this law with respect to the original stopped \(\sigma\)-law is at most \(\log(8/b)\), by conditioning. At each node let \(r\) be the selected transition law there, and \(r_e,p_e\) the projections of \(r\) and the reference \(\sigma\)-transition law \(p\). Then
\[
 H(r_e)=\mathbb E_r[-\log q_{w,h}^e]-D_{\rm KL}(r_e\Vert p_e)
 \ge \mathbb E_r[-\log q_{w,h}^e]-D_{\rm KL}(r\Vert p).
\]
Weighted by traversal probabilities, the relative entropies on the right sum to at most \(\log(8/b)\) by the chain rule. Invisible nodes have zero projected cost. The omitted initial indices contribute a bounded amount to both the projected cost and the count, since they involve a fixed finite tree. Summing the estimates proves \eqref{eq:tree-info-lower}.

Every selected path in \(A\) satisfies \eqref{eq:tree-good}. Consequently \eqref{eq:tree-info-upper} and \eqref{eq:tree-info-lower} imply
\[
 9\log(1+T)\le 9\mathbb E_*\log(1+m_e)\le O(1),
\]
which is impossible along the chosen sequence \(T\to\infty\). This proves the theorem.
\end{proof}

\section{Uniform compactness over complex embeddings}
\label{sec:complexcompact}

Normalize the real crescent at two sites as in Section~\ref{sec:heighttrdeg}.
For any embedding $\sigma$ into $\mathbb C$ of a number field containing
the coordinates and $\mathrm i$, let $Z_i=\sigma(z_i)$, $W_i=\sigma(w_i)$.
For this section the two coordinates need not be conjugate. Define
\[
 U_\sigma(i)=\left(
 \frac{Z_i-\frac1n\sum_j Z_j}{\max_{j,k}|Z_j-Z_k|},
 \frac{W_i-\frac1n\sum_j W_j}{\max_{j,k}|W_j-W_k|}
 \right),\qquad
 \|U\|_\infty=\max_i\|U(i)\| ,
\]
using the maximum norm on $\mathbb C^2$.

\begin{theorem}\label{thm:complexcompact}
For every $\epsilon>0$ there is a constant $C_\epsilon$ such that
for every sufficiently large planar crescent the arrays $U_\sigma$
are covered by $C_\epsilon$ balls of radius $\epsilon$ in
$\|\cdot\|_\infty$. This holds uniformly in the field of definition.

Every weak limit of the empirical laws of such arrays as $n\to\infty$
is nonatomic, with both coordinate marginals nonconstant. It gives
zero mass to each complex affine line of finite nonzero slope and to
each conic $(Z-a)(W-b)=c$ with $c\ne0$. It cannot give positive
mass both to a horizontal complex line and to a vertical complex line.
\end{theorem}

I write $X_i=(Z_i,W_i)$, allowing arbitrary translations and separate
nonzero complex scalings of the two coordinates. Set
\[
   Q(Z,W)=ZW,\qquad
   L_e(X)=e_Z X_W+e_W X_Z.
\]
The value $Q(X_i-X_j)$, called a label below, specifies precisely the
original distance class. No coordinate takes the same value twice,
no three points lie on a complex line, and the real matches of either
sign making up an equal-distance quadruple correspond to complex
motions
\begin{equation}\label{eq:complexmotions}
 (Z,W)\mapsto (\alpha Z+b,\alpha^{-1} W+c)
 \quad\text{or}\quad
 (Z,W)\mapsto (\alpha W+b,\alpha^{-1} Z+c),
 \qquad \alpha\ne0 ,
\end{equation}
respectively. Indeed a direct motion matching two prescribed sources
to their targets has multiplier given by the quotient of the two
$Z$-differences, and a reversing motion by the target $Z$-difference
divided by the source $W$-difference. These formulas, the incidences
with further matches and the noncollinearity determinants are preserved
by the embedding. If the embedding interchanges $\mathrm i,-\mathrm i$,
the formulas still correspond to the same two choices of sign on the
original pair of coordinates $z,w$. Translations and separate scalings
conjugate the formulas into the same families.

In particular, Lemma~\ref{lem:local} and all the bounded-multiplicity
estimates using its real lines apply to any families of matches
defined in these complex coordinates, always using the original
real sites for the incidence bound. Here $M_2=o(n)$ holds for the
original sites as in Theorem~\ref{thm:line}. Any fixed positive
fraction of the sites can be used, with $O(n)$ labels. For either sign
and a family of matches $V$, let $k_V(g)$ count the matches in $V$ of
$g$. I repeatedly use
\begin{equation}\label{eq:complexenergy}
 \sum_{g:k_V(g)\ge2} k_V(g)^2\le6n^3 .
\end{equation}
For distinct matches, three endpoints leave at most three choices.
In particular if the two sources of distinct matches for a family
of motions must belong to a set of $o(n^2)$ ordered pairs, the sum
over this family is $o(n^3)$. The same is true for targets.

Here is a useful consequence. Suppose a collection of $\gg n^3$
equal-label comparisons uses one match from $V$ and one from $V'$,
which are disjoint. Suppose their realizing motions of a chosen sign
with $k_V+k_{V'}\le K$ account for $o(n^3)$ comparisons for every fixed
$K$. Then for motions realizing at least one comparison and having
both counts at least two,
\begin{equation}\label{eq:complexmixed}
              \sum_g k_V(g)(k_V(g)-1)\gg n^3 ,
\end{equation}
and likewise for $V'$. In fact the comparisons with one count one and
the other at least $K-1$ cost at most $12n^3/(K-1)$ by
\eqref{eq:complexenergy}. Take $K$ large and use Cauchy--Schwarz on
the product of the two counts.

\subsection{Scales of coordinate differences}

I use the ultrafilter and counting probabilities described in
Section~\ref{sec:heighttrdeg}. All limit assertions may be taken
along this ultrafilter. A scale is a positive real sequence up to
comparability, meaning that the ratio has finite positive ultralimit.
Write $r\asymp s$ for comparability and $r\prec s$
for $r/s\to0$ along the ultrafilter. Events of comparability with a
given sequence are countable unions of internal events. A positive
population means a set of sites of positive limiting probability.
When using a fixed countable set of limits, one can pass to an ordinary
subsequence satisfying all of them by diagonal selection.

\begin{lemma}\label{lem:complexscales}
For any center $a\in\mathbb C$ varying arbitrarily with $n$,
the scale of $|Z_i-a|$ belongs to a countable list for almost every
site $i$. The same holds for $W$. For two random sites the scales
of both coordinate gaps and of the maximum norm distance also
belong to countable lists almost surely.
\end{lemma}
\begin{proof}
I first record the elementary selection underlying the first
assertion. For a positive internal population and a real-valued
sequence of marks on it, either the marks lie almost surely within
bounded difference of countably many sequences, or there is a
positive internal subpopulation on which every unit interval
contains $o(n)$ marks uniformly. In fact list the classes modulo
bounded difference with positive probability, of which there are
at most countably many. If they miss mass $p>0$, delete intervals
of radius $m$ around representatives of the first $m$ classes,
taking $m\to\infty$ sufficiently slowly so that mass at least $p/2$
is retained. An interval still having positive mass would produce
another positive class disjoint from the list. This is a contradiction.

Suppose there is a positive internal population $A$ on which
$a_i=\log|Z_i-a|$ has this uniform small-interval property. The
possible site equal to a center is always omitted. I claim that for
any sequence of centers $b$, the marks $b_i=\log|W_i-b|$ on $A$
are supported almost surely on countably many classes modulo bounded
difference. Otherwise, restrict further to a positive population
where both marks have the small-interval property. Rank the points
separately by each mark, breaking ties arbitrarily, and divide the
ranks by the population size. The limiting probability on the
unit square has uniform marginals. Choose two small rectangles of
positive mass whose projections on each axis are separated by
positive gaps. Such rectangles exist by picking two typical points
with both coordinates different. On the resulting two populations
$B,D$ I have, for $i\in B$, $j\in D$, uniformly
\[
 a_i-a_j\longrightarrow +\infty,\qquad
 b_i-b_j\longrightarrow +\infty\quad\text{or}\quad
 b_i-b_j\longrightarrow -\infty .
\]
Indeed a bounded interval cannot accommodate a fixed gap in rank.

In the first case $\log|Q(X_i-X_j)|=a_i+b_i+o(1)$ uniformly.
For each $i$ this uses $\gg n$ labels, so the values $a_i+b_i$
are covered by boundedly many intervals of bounded length, by
taking a maximal separated subfamily. This alone allows negative
correlation inside $B$. To remove this possibility, apply the
following second case first to \emph{any} pair of separated
rectangles as above that are oppositely ordered. If no such pair
exists, the limiting rank measure is supported on the increasing
diagonal. Indeed two independent samples have almost surely the
same strict order in the two coordinates, so for almost every
sample the two lower rank probabilities coincide. One can then
choose arbitrarily many positive rectangles along the diagonal,
each above a common lowest rectangle, with all rank projections
strictly separated. Each of the higher rectangles has a pin giving
at least one third as many labels as there are sites in the
\emph{common} lowest rectangle, and the logarithmic label ranges
of these pins are disjoint. Keeping the lowest rectangle fixed
and using the upper half of the diagonal for the others is
impossible with $O(n)$ labels.

In the oppositely ordered case
$\log|Q(X_i-X_j)|=a_i+b_j+o(1)$. Compare two edges $ij,i'j'$
of the same label with $i,i'\in B$, $j,j'\in D$, using the
matches $i\mapsto j'$, $j\mapsto i'$. There are $\gg n^3$
comparisons by Cauchy--Schwarz. The two match marks
$a_i-b_{j'}$ and $a_{i'}-b_j$ differ by $o(1)$ and have the
small-interval property at normalization $n^2$. Lemma~\ref{lem:local}
and \eqref{eq:complexmixed} apply to the direct motions with
$V=B\times D$, $V'=D\times B$. But for each such motion, fixing
one match $j\mapsto i'$ yields
\[
           \log|\alpha|=a_{i'}-a_i+o(1)
\]
for every match $i\mapsto j'$, by taking the quotient of the
$Z$-differences. Thus any two of the latter sources have $a$-marks
within $o(1)$, an $o(n^2)$ set of pairs. This contradicts
\eqref{eq:complexmixed} by \eqref{eq:complexenergy}. This proves
the claim on the $b$-marks.

I give the passage from radii to pair distances for any one of
the metrics under consideration, with probability restricted to
a fixed positive internal population. If distances from every
center are supported on countably many scales, so are pair
distances. List the pair-distance scales of positive probability.
Suppose the probability of missing the list is positive. For
each third site $k$, the event that a missing pair $i,j$ has
distance comparable to that from $i$ or $j$ to $k$ has probability
zero, by the countable list at $k$. By the section property of
counting probabilities, almost every missing pair thus has this
event for zero mass of $k$. But almost every pair at distance
$r$ has positive mass in the ball of radius $r$ about $i$.
Indeed the fraction of $j$ for which this ball has mass below
$\delta$ is at most $\delta$ at each finite stage. For every $k$
in the ball, one of its distances to $i,j$ is between $r/2$ and
$2r$, a contradiction.

Apply this passage to $W$ on $A$. A positive proportion of pairs
there have $W$-gap in $[s,2s]$ for some sequence $s>0$. Except on
a negligible fraction I can orient them so that $a_i>a_j+1$,
retaining a positive proportion. Thus for $\gg n$ pins $i$ there
are $\gg n$ labels with log magnitude $a_i+\log s+O(1)$. This
is impossible by the small-interval property of $a_i$. I have
proved the first assertion, and the pair assertion now follows
by the same passage for both coordinates and taking the maximum.
\end{proof}

\subsection{Restrictions on diffuse limits}

In this subsection a limit is taken on a positive population in a
bounded region after the allowed coordinate changes. The proofs
also apply to a positive part of such a limit, by restricting the
sites accordingly. For instance restriction to a closed set of
positive measure is obtained using continuity neighborhoods tending
to that set sufficiently slowly. More generally any Borel set can
first be approximated in the limiting probability by continuity
sets.

\begin{lemma}\label{lem:complexcurves}
The nonatomic part of any such limit gives zero mass to a complex
affine line of finite nonzero slope or a conic $(Z-a)(W-b)=c\ne0$.
It cannot give positive mass to both a horizontal line and a
vertical line.
\end{lemma}

\begin{proof}
\noindent\textbf{Lines.}
Suppose a positive population has a nonatomic limit on a line of
finite nonzero slope. By translation and scaling put the line at
$Z=W$. In coordinates $x=(Z+W)/2$, $Y=(Z-W)/(2\mathrm i)$
the form is $x^2+Y^2$, and the limiting $x$-law is nonatomic on
a bounded subset of $\mathbb C$. Discard a vanishing proportion
to make $Y=o(1)$ uniformly. I give the adaptations of the proof
of Theorem~\ref{thm:line} to these coordinates, writing $n$ for
the retained size.

Use the least radius $h$ of a tube around a complex affine line
containing $0.99n$ points, with the ordinary Hermitian distance on
$\mathbb C^2$. This minimum exists, is positive by noncollinearity,
and tends to zero. The central line tends to $Y=0$, since any other
limiting line could contain only one point of the given line.
Move it to $Y=0$ by a translation and complex orthogonal map tending
to the identity. For a line $Y=mx+b$ this uses the coordinates
$(x+m(Y-b),Y-b-mx)/\sqrt{1+m^2}$ with the square root near one.
The norm distortion tends to one. Use the mark $y=Y/h$ in the
one-point compactification of $\mathbb C$. Its limiting law has
mass at least $0.99$ in $|y|\le1$.

For equal-label comparisons retain those for which the two
horizontal increments $d_1,d_2$ satisfy
$|d_1-d_2|\le|d_1+d_2|$. Their difference tends uniformly to
zero since $d_1^2-d_2^2=o(1)$. The positivity estimate
\eqref{eq:positive} holds with $4C_0$ in place of $2C_0$, by
grouping increments into four angular quadrants. The match mark
$x_q-x_p$ has diffuse limit, so Lemma~\ref{lem:local} again removes
bounded multiplicities. For a matrix
$\left(\begin{smallmatrix}c&-s d\\ d&s c\end{smallmatrix}\right)$,
$c^2+d^2=1$, $s=\pm1$, the condition for retention agrees, except
on $o(n^3)$ quadruples, with $|c-1|\le1/2$. In fact, away from a
fixed small horizontal source gap the two horizontal increments
have ratio tending uniformly to $1$ or $-1$, and solving the
linear equations for $c,d$ gives this same sign for $c$ up to
$o(1)$, with $d=o(1)$. Small gaps have negligible mass in the
successive limits by the pair bound. The displayed restriction on
$c$ keeps both coefficients bounded.

Consequently the compactness and independent-match construction
of \eqref{eq:mix} works verbatim with the complex coefficient
triple $(d/h,b_f/h,1)$ divided by its Hermitian norm. Both signs
have limiting $c=1,d=0$, and the last normalized coefficient is
real nonnegative. As in the proof of \eqref{eq:signed}, positive
mass of finite-to-finite matches forces it to be strictly positive,
since a nontrivial complex affine equation in $x$ has at most one
solution. If any marks escape to infinity, positivity applied to
finite and infinite source marks in that order gives finite-to-finite
and infinite-to-infinite matches together. Subtracting the two
sign equations on the latter match gives a bounded quantity equal
to $(c_++c_-)y$ with $c_++c_-\to2$, impossible. Thus all limiting
marks are finite and the equations are $z=s y+a_F x+b_F$ for
the target mark $z$.

The trace estimate \eqref{eq:trace} is unchanged. In the diagonal
estimate following it, take dyadic squares of the $x$-plane and
replace $\arctan y$ by the two bounded Lipschitz functions
$\arctan\Re y,\arctan\Im y$, adding the two estimates. The argument
uses $|y-y'|\le R|x-x'|$ for slopes bounded by $R$, valid over
$\mathbb C$. Thus for almost every parameter, source and target
marks are atoms of their respective conditional laws at the
abscissae. The final graph argument of Theorem~\ref{thm:line}
uses only that different affine graphs meet at at most one
abscissa. For each shift the countable collection of positive-mass
negative-sign graphs therefore forces a single such graph for
two independent positive-sign matches. Combining signs gives a
single affine source graph for each parameter. These source graphs
have positive mass, so are countable overall. Positivity applied
to pairs lying on no common graph puts the full law on a single
graph $y=ax+b$. In the moved coordinates $1-o(1)$ of the sites
satisfy $|Y-h(ax+b)|<h/2$. Transforming back gives a tube of
radius less than $h$, a contradiction.

\medskip
\noindent\textbf{Conics.}
After translation and scaling consider the conic $ZW=1$.
Choose two positive subpopulations $B,D$ on small compact parts
of its diffuse law, restricting finite points to approach the
conic uniformly. Write $a,b$ for the first coordinates from
$B,D$. I may assume all ratios $a/b$ are in a compact set
disjoint from its reciprocal and from zero, by choosing two
points with distinct first coordinates not negatives of one
another. For equal labels on $ij,i'j'$ with $i,i'\in B$ and
$j,j'\in D$, use $a,b,a',b'$ for the four first coordinates.
Since $Q(X_i-X_j)=2-a/b-b/a+o(1)$, I have
$a/b-a'/b'=o(1)$ uniformly. Therefore the crossed match marks
$ab'$ and $a'b$ agree up to $o(1)$ and have nonatomic limits.
There are $\gg n^3$ comparisons. Apply Lemma~\ref{lem:local} and
\eqref{eq:complexmixed} to the direct motions on $B\times D$
and $D\times B$. For fixed $j\mapsto i'$ the multiplier obeys
\[
            \alpha=\frac{a'-b'}{b-a}=-\frac{a'}{a}+o(1).
\]
It is bounded away from zero, so any two sources in $B$ have
first coordinates differing by $o(1)$, contradicting
\eqref{eq:complexmixed}.

\medskip
\noindent\textbf{Two coordinate lines.}
Translate their intersection to zero. Take two positive populations
$B,D$ tending to compact parts of the respective diffuse laws
$(a,0),(0,b)$ away from the origin. Equality of cross labels gives
$ab-a'b'=o(1)$. Use the internal matches $i\mapsto i'$,
$j\mapsto j'$ with diffuse marks $a/a'$ and $b'/b$. Now use
reversing motions. Their multipliers have magnitude bounded above
and away from zero, since each motion being counted matches a
point in each of $B,D$ to the same respective population.
Differences in the first coordinate of any two targets in $B$
are $o(1)$ since the source second-coordinate differences are
$o(1)$. This again contradicts \eqref{eq:complexmixed}.
\end{proof}

\begin{lemma}\label{lem:complexseparation}
Suppose positive populations $A,B$ shrink uniformly to $0,e$,
respectively, where $Q(e)\ne0$. Within $A$ every bounded limit
of a positive subpopulation after translation and a common
positive rescaling of the two coordinates is purely atomic.
\end{lemma}
\begin{proof}
Otherwise restrict and relabel $A$ to have a nonatomic limiting
law $\mu$ of $Y_i=(X_i-c)/h$ with $h\to0$, $c\to0$, and
$\|Y_i\|$ uniformly bounded. The projection $L_e$ is diffuse by
Lemma~\ref{lem:complexcurves}, since its level lines have finite
nonzero slope. At least one coordinate of $Y$ has a nonzero
nonatomic part, since otherwise the joint law would be supported
on a countable set. Restrict further so that the first coordinate
$u_i$ has a diffuse law, interchanging coordinates if needed.
Write $v_i$ for the second coordinate.

Consider equal cross labels $Q(X_{i'}-X_i)=Q(X_{j'}-X_j)$ with
$i,j\in A$ and $i',j'\in B$. There are $\gg n^3$ comparisons.
All direct motions of these comparisons have $\alpha\to1$
uniformly. Their two marks
\[
     L_e(Y_i-Y_j),\qquad
     \frac{Q(X_{i'}-c)-Q(X_{j'}-c)}{h}
\]
differ by $o(1)$, by the exact bilinear expansion. The first law
is diffuse. As in Theorem~\ref{thm:separation} one may truncate
the second law to a fixed disk containing all contributing marks
and remove neighborhoods of its atoms at arbitrarily small cost
in comparisons. Indeed the first mark must lie near the same
neighborhoods and every first match has at most $3n$ completions.
Take successively finitely many neighborhoods with null boundaries
and then a slow diagonal limit. Thus Lemma~\ref{lem:local} removes
bounded multiplicities. By \eqref{eq:complexmixed} there are
$\gg n^3$ comparisons entirely inside $A$ realized by direct
motions with $\alpha\to1$ uniformly. In each such comparison
the matches $i\mapsto j$, $k\mapsto l$ satisfy
\begin{equation}\label{eq:complexshift}
      u_l-u_j=\alpha(u_k-u_i),\qquad
      v_l-v_j=\alpha^{-1}(v_k-v_i).
\end{equation}

I prepare bounded charts for the reversing motions on these
comparisons, since a coordinate gap may be infinitesimal.
The finite limiting comparison measure with normalization
$n^{-3}$ has pair marginals bounded by three times the independent
site law. Thus I may restrict to a positive mass with both
$|u_k-u_i|,|u_l-u_j|$ bounded below. Lemma~\ref{lem:complexscales}
and \eqref{eq:complexshift} give a single scale $r>0$ and fixed
bounds $0<c_0<C_0$ with both $|v_k-v_i|,|v_l-v_j|$ in
$[c_0r,C_0r]$ on a positive mass. The $v$-coordinates of $i,k$
may be restricted to one disk of radius $O(r)$, and those of
$j,l$ to another, retaining positive mass. Indeed outside
arbitrarily small pair probability, a source pair with gap at
most $C_0r$ has a ball of radius $C_0r$ about its first site
containing a fixed positive proportion of the population in
that coordinate. This follows by conditioning on the first
site. A maximal disjoint family of such balls has bounded
cardinality, and enlarging them by a factor four covers the
two sites of every eligible pair. The same holds for targets.

Translate $v$ separately on the source and target disks and
divide it by $r$ on both, keeping $u$ unchanged. Use all matches
from the chosen source population to the target population.
The selected reversing motions in these charts still have the
second form in \eqref{eq:complexmotions}, with multiplier bounded
above and away from zero by the gap conditions and with bounded
translations. The mark $u_j-u_i$ has diffuse limiting law, and
the two match marks agree up to $o(1)$ on the selected comparisons
by \eqref{eq:complexshift}. Thus Lemma~\ref{lem:local} permits
requiring a number of matches tending to infinity sufficiently
slowly. Weight each remaining reversing motion by its squared
match count divided by $n^3$ and record its uniform matched-source
probability. As in the last part of Theorem~\ref{thm:separation},
in a subsequential limit two independently sampled sources have
law $d\pi(g,\gamma)d\gamma(Y)d\gamma(Y')$ with
$\gamma$ absolutely continuous relative to the source chart
law almost surely. This follows by the pair bound and
\eqref{eq:trace}.

The selected comparisons still have positive mass. They satisfy
$g(Y)-Y=g(Y')-Y'$ in the limit by \eqref{eq:complexshift}, since
the rescaled second-coordinate gaps remain bounded. But the
kernel of the linear part of $g$ minus the identity is the line
$Z=\alpha W$, of finite nonzero slope. The source chart law is
nonatomic by the first coordinate, and gives zero to each such
affine line by Lemma~\ref{lem:complexcurves}. The relation thus
has zero mass under the independent draws, a contradiction.
\end{proof}

\subsection{The atomic obstruction}

\begin{lemma}\label{lem:complexatoms}
No bounded limit on a positive population has two atoms whose
difference $e$ satisfies $Q(e)\ne0$.
\end{lemma}

\begin{proof}
Suppose there are two such atoms. Retain two positive populations
shrinking to them and make them the two branches at the root.
By Lemma~\ref{lem:complexseparation}, all common-scale zooms of
positive populations in either branch have purely atomic limits
whenever bounded. I construct a hierarchy with vectors in
$\mathbb C^2$, scales along each path separated as in
Theorem~\ref{thm:hierarchy}, finite branching and nonatomic path
law. Care is needed because a zoom can have countably many
atoms and a leading scale might have arbitrarily small relative
mass.

\medskip
\noindent\textbf{Construction of a finite refinement.}
Inside either branch take a positive internal population $E$, with
probabilities normalized on $E$. By Lemma~\ref{lem:complexscales}
fix a countable set of representatives $r$ covering almost all
pair-distance scales for the maximum norm. At each such scale
consider the equivalence classes
\[
             \{j\in E:\|X_j-X_i\|/r\to0\}.
\]
There is at most one class of mass greater than $4/5$ at each
scale. All such heavy classes are nested since the scales are
totally ordered. Their intersection has mass at least $4/5$
if there are any, by countability. Choose $i$ in this intersection,
or anywhere in $E$ if there are none, such that the distance from
$i$ to almost every other site is covered by the list. This is
possible by the section property.

For each scale look at the shell $\|X_j-X_i\|\asymp r$ and the
limiting nonzero vector $(X_j-X_i)/r$ there. The distribution of
this vector is purely atomic. Indeed the shell is a countable
union of bounded internal annuli with inner radii bounded away
from zero after division by $r$, so a nonatomic part would violate
Lemma~\ref{lem:complexseparation}. Each vector atom is a class of
the preceding equivalence relation disjoint from $i$, and hence
has mass at most $4/5$. For any given $0<\eta<1/20$ retain
finitely many of these vector atoms over finitely many scales,
with total mass at least $1-\eta$. The atoms can be represented
by disjoint internal subsets of $E$ of their full limiting masses
with uniform convergence to the designated vectors. In fact
constrain the scaled vectors to lie within $1/m$ of their limits
and let $m$ tend to infinity sufficiently slowly, using continuity
from above of the limiting probabilities. The requirements of
disjointness hold for large $m$ and sufficiently late indices
because the choices are finite and the scales are separated.

Take these scales in decreasing order. At each scale split the
remaining union into the retained vector atoms of that scale
and a single child for all smaller scales, if present, with
vector zero. Suppress any one-child split. This is a finite
refinement with uniform sibling differences as required. Each
terminal cell has mass at most $4/5$ of the original population,
and diameter negligible relative to its last split scale. If $E$
already had negligible diameter relative to an earlier split scale,
all scales used are negligible relative to that earlier scale.

Repeat this refinement on each terminal cell at stage $m$, using
$\eta_m>0$ with $\sum_m\eta_m<1/20$. The eventual mass below each
retained cell is positive since the further relative losses are
summable. After each complete stage every terminal mass is at
most $4/5$ times the mass before that refinement. Thus the
limiting path law, using eventual masses normalized by their
sum, is nonatomic. A diagonal subsequence gives actual finite
trees with these limits. Specifically at stage $m$ use the union
of the retained cells through that stage, replacing each ancestor
by the union of its retained descendants. Choose an index far
enough along the ultrafilter to approximate the masses at every
node through that stage to within $1/m$, the sibling displacement
errors in units of their respective scales to within $1/m$, and
the ratios of every pair of scales through that stage to within
$1/m$ of their limits in a compactification of $[0,\infty)$.
The minimum terminal depth tends to infinity, so these finite
trees can be used to that depth. Rename the total cardinality
$n$. It is still a fixed positive fraction of the original, so
there are $O(n)$ labels.

\medskip
\noindent\textbf{Excluding the constructed tree.}
I spell out how to apply Sections~\ref{sec:tree-incidence}
and~\ref{sec:tree-exclusion}, since successive differences can
now have zero $Q$ even when they are nonzero vectors.

First, the near-identity hypothesis in Theorem~\ref{thm:tree-tail}
means $\alpha\to1$ uniformly in the direct form of
\eqref{eq:complexmotions}. Such maps and their inverses have
uniformly bounded norm on differences. Thus in the finite event
ordering the correspondence between occupied parents and then
between children is again a partial bijection. Differences of
the scaled child vectors of matched pairs are constant within
each occupied rectangle, since the linear parts converge to the
identity. An arbitrary real linear functional on $\mathbb C^2$
separating the finitely many child lists gives the increasing
orders. These facts are the geometric inputs to the matched-rank
estimates. The remaining inputs are the three-choice estimates,
the bounded-multiplicity incidence estimate for sets of matches
from Proposition~\ref{prop:restricted}, and nonatomicity of the
path law. They all hold as above. Thus the same proof gives
Theorem~\ref{thm:tree-tail} here. In cross comparisons within
two fixed siblings, either the first or the second coordinate
of their limiting vector difference is nonzero. Taking the
quotient in this coordinate gives $\alpha\to1$ or
$\alpha^{-1}\to1$, respectively. This proves the same local
estimate as Corollary~\ref{cor:tree-local}, including for
isotropic sibling differences.

Use the original real distance as the variable $D$ in
Lemma~\ref{lem:tree-info} and in the information and total variation
estimates up to \eqref{eq:retainedtv}. These arguments use only
the label partition, the local estimate and the pin bound.
Start the total variation pruning sufficiently deep that both
initial branches retain positive mass, possible since the total
removed probability can be made arbitrarily small.

For the stopping and projected costs in Theorem~\ref{thm:tree-exclusion}
use directions modulo complex proportionality, and replace the
scalar projection onto $e$ by equality of the complex values
$L_e(v)$ on child vectors. Two distinct directions still determine
the child jointly, since their forms are linearly independent.
Thus the stopped supermartingale and the simultaneous failure
estimate for two directions apply. In the argument choosing
fixed sibling branches with positive good mass on both sides,
start with the two root branches of direction $f$ with
$Q(f)\ne0$. If one side has zero limiting good mass for $f$
and no suitable sibling pair exists, all sibling differences
on that side are proportional to $f$, by precisely the
two-direction estimate. But $L_f(f)=2Q(f)\ne0$, so along those
paths every subsequent split is fully distinguished by $L_f$.
This gives the same contradiction to failure for $f$. Thus one
obtains the fixed sibling branches $A,F$ required there, now
possibly of isotropic direction.

Finally, let $e$ be the actual vector difference for these two
branches, directed from $A$ to $F$, and $s$ their parent scale.
Choose a real linear functional $\ell:\mathbb C\to\mathbb R$
distinguishing different values of $L_e$ on every child list,
possible since there are countably many choices to separate.
Use $\ell L_e$ as the scalar projection in the rest of the proof.
In all dyadic bins replace $D$ by the real variable
\[
                  D'=\ell\big(Q(Y-X)\big)/s ,
\]
where $X,Y$ now denote the complex site vectors in $A,F$.
This variable is a function of the original $D$, so all total
variation discrepancies can only decrease and information lower
bounds for $D'$ are also lower bounds for $D$. For any two first
sites $X,\widetilde X$ and fixed second site $Y$, I have uniformly
\[
    D'(\widetilde X,Y)-D'(X,Y)
       =-\ell L_e(\widetilde X-X)+o(\|\widetilde X-X\|),
\]
by the bilinear expansion and $(Y-X)/s\to e$ uniformly. Indeed
the quadratic remainder is $O(\|\widetilde X-X\|^2/s)$ and the
diameter of $A$ is $o(s)$. The corresponding relation for changes of $Y$ has the opposite sign.
These formulas give exactly the extreme-child translations at
each visible node, the minimum gaps at a fixed opposite site,
and the $o(r_{\rm final})$ oscillation within a common label at
the stopping split used in the proof of
\eqref{eq:tree-info-lower}. In particular, the scalar
coarse-to-fine bin argument there works without any lower bound
on $|Q(e)|$. All label counts and upper bounds in
\eqref{eq:tree-info-upper} are unchanged. The contradiction
between the two information bounds in that proof excludes this
tree as well.
\end{proof}

\begin{corollary}\label{cor:complexnonatom}
A bounded limiting probability with both coordinate marginals
nonconstant, on any positive population, has no atoms.
\end{corollary}
\begin{proof}
If $x$ is an atom of mass $p>0$, the support is contained in a
finite union of level sets $Q(y-x)=c$. Indeed take a weak limit
of the measures giving weight $1/n$ to each distinct label within
the population, where $n$ denotes the population size. Taking
pins tending to any support point $y$ shows that this measure
has mass at least $p/3$ at $Q(y-x)$, by the pin bound. The
nonatomic part is therefore supported on the two coordinate lines
through $x$ by Lemma~\ref{lem:complexcurves}. By
Lemma~\ref{lem:complexatoms} all other atoms also lie on these
two lines. If there is another atom, say on the horizontal line,
then applying the same argument there puts the whole law on the
intersection of the two crosses, which is the horizontal line.
If there is just one atom, the last assertion of
Lemma~\ref{lem:complexcurves} again puts the law on a single
coordinate line. Both alternatives are impossible.
\end{proof}

\subsection{Normalizing both coordinate diameters}

\begin{lemma}\label{lem:complexdiam}
Every weak limit of the empirical laws of the arrays $U_\sigma$
as $n\to\infty$ has both coordinate marginals nonconstant.
\end{lemma}
\begin{proof}
Work first in auxiliary coordinates. By Lemma~\ref{lem:complexscales}
I can scale the two coordinates so that a positive fraction of
pairs have both gaps in $[1,2]$. Indeed the countable joint list
of scales covers almost all pairs, and each pair of comparability
classes is the countable union of such dyadic ranges. Take these
pairs as edges of a graph. Some vertex has $\gg n$ neighbors
of degree $\gg n$, by discarding edges meeting a sufficiently
low-degree vertex. Translate that vertex to zero. All edges
incident to those neighbors lie in the fixed ball of radius four.
Hence the population $A$ in this ball has positive mass and, for
either coordinate, any prescribed disk of radius $1/3$ in that
coordinate misses $\gg n$ sites in $A$, since it cannot contain
both ends of any of these $\gg n^2$ edges.

Put $s_i=\max(1,|Z_i|)$ and $t_i=\max(1,|W_i|)$.
The products $s_it_i$ take only finitely many scales. In fact
if one coordinate has modulus greater than eight, the gap in that
coordinate to every point of $A$ is comparable to its modulus.
In the other coordinate, if its modulus is at most eight, at
least a fixed positive fraction of sites in $A$ have gap at least
$1/3$. Hence for every such pin $i$ there are $\gg n$ labels
of magnitude between fixed positive multiples of $s_it_i$. As
there are at most $n$ labels, only boundedly many pairwise
disjoint ranges of this form can occur. Bounded pins add at most
the unit scale.

The scales of each $s_i,t_i$ belong to countable lists on a
set of full probability by Lemma~\ref{lem:complexscales}. I
claim that the joint list of positive-probability classes is
finite. Otherwise fix one product scale with infinitely many
such classes. Among these choose one class $(s_0,t_0)$ and
infinitely many others $(s,t)$ with $s_0\prec s$, exchanging
coordinates if necessary. Then $t\prec t_0$. A pin in each
of the latter classes gives to the \emph{same} initial class
of positive mass labels of magnitude comparable to $s t_0$,
since both gaps are dominated by the larger of the corresponding
coordinate moduli. These scales are distinct. For clarity, one
may restrict the initial class to fixed upper and lower bounds
on the ratios to its representatives, retaining positive mass,
and choose finitely many of the pins at a time. Their label
ranges are disjoint for sufficiently late indices and each uses
at least one third as many labels as the size of the restricted
initial class. Taking sufficiently many pins is impossible.

Divide $Z,W$ by the largest respective scales on the finite
joint list, using representative one for the unit scale. In
these new coordinates both entries have finite limits almost
surely, though exceptional sites might a priori escape. Each
coordinate has nonconstant limiting law. At unit scale this
follows from the population $A$. At a larger scale $A$ goes to
zero in that coordinate and a positive population stays away
from zero. The joint limiting probability is therefore tight,
and so is the law of $Q(X_i-X_j)$ for independent sites.

In fact all sites are uniformly bounded in these coordinates.
Otherwise choose an escaping pin, say with first coordinate
tending to infinity in modulus, and take a limit of its second
coordinate on the Riemann sphere. A fixed positive fraction of
the bounded sites have second-coordinate gap from that pin
bounded below, by nonconstancy of the second marginal. Thus
$\gg n$ different labels escape to infinity. The staircase gives
$\gg n^2$ ordered pairs with these labels, contradicting tightness.
Both diameters are also bounded below by nonconstancy. Hence
centering and dividing by the actual diameters preserves the
assertion, proving the lemma.
\end{proof}

\subsection{Compactness of the list of positions}

\begin{proof}[Proof of Theorem~\ref{thm:complexcompact}]
The asserted restrictions on the limits now follow from
Lemma~\ref{lem:complexdiam}, Corollary~\ref{cor:complexnonatom}
and Lemma~\ref{lem:complexcurves}. I first prove the covering
statement in the norm
$\|U\|_2^2=n^{-1}\sum_i\|U(i)\|^2$.

Suppose for a fixed $\epsilon>0$ there are sequences with lists
of arrays of unbounded length pairwise separated by $\epsilon$
in this norm. Their sizes $n$ must tend to infinity along a
subsequence, since for bounded $n$ all arrays are in a fixed
finite-dimensional compact set. By weak compactness on a compact metrizable product,
take the limiting law $\beta$ of lists $x=(x_j)_{j\ge1}$ of
positions of a common site, padding finite lists by zeros.
Each $x_j\in\mathbb C^2$ has both entries bounded by one.
Then
\[
     \int x_j\,d\beta=0,\qquad
     \int\|x_j-x_k\|^2\,d\beta\ge\epsilon^2\quad(j\ne k).
\]
Take the list of labels $R(x,y)=(Q(x_j-y_j))_j$ and a limiting
measure $\lambda$ of their distinct classes with weight $1/n$
per class. By the pin degree bound, for independent lists $x,y$
the law of $(x,R(x,y))$ is dominated by $3\beta\otimes\lambda$.
Take also a limiting measure $\mathcal I$ of ordered isosceles
triples $(a,b,d)$ of lists, with apex $a$ and mass $n^{-2}$
per triple of distinct sites. Each pair
marginal is dominated by $2\beta\otimes\beta$, and
$Q(a_j-b_j)=Q(a_j-d_j)$ for every $j$.

Moreover, the apex marginal of $\mathcal I$ gives positive mass
to every set of positive $\beta$-measure. Indeed for a finite
subset of $m$ pins, a class with $l$ edges is absent at
$(m-2l)_+$ or more of them. At each pin the number of ordered
isosceles triples is at least twice the number of absent labels,
since there are as many incident edges as labels. Thus the apex
count on the subset is at least
$2\sum_{l=1}^{n-1}(m-2l)_+=m^2/2+O(m)$. This passes to
continuity sets and then to all Borel sets by domination.

By weak compactness of the joint laws of $(x,x_j)$, disintegration over $x$ and continuous approximation of integrable tests of $x$, choose a subsequence of indices
$j\to\infty$ with conditional limits $\alpha_x$ of $x_j$ over
all $L^1(\beta)$ tests of $x$, and put $m(x)=\int u\,d\alpha_x(u)$.
For independent lists the conditional limit on two positions is
$\alpha_x\otimes\alpha_y$. The aggregate law
$\mu_* = \int\alpha_x\,d\beta(x)$ has all the properties in the
first paragraph of this proof by diagonal choice from the
finite arrays. I have
\begin{equation}\label{eq:complexyoung}
  Q(u)-L_{m(y)}(u)\quad\text{constant for }\alpha_x
       \text{-almost every }u,
       \qquad\text{for almost every }(x,y).
\end{equation}
Indeed use
$Q(x_j-y_j)$ as the observed product. The integral
of $(f(x_j)-\alpha_x(f))Q(x_j-y_j)$ times any fixed bounded test
of $x,y$ tends to zero by projecting to $(x,R)$, approximating
the bounded density relative to $\beta\otimes\lambda$ in
$L^1$ by sums of products, and using the one-list convergence.
The two-list limit gives \eqref{eq:complexyoung} since integration
of $Q(u-v)$ over $v$ leaves the indicated expression up to a
constant in $u$.

Write $V$ for the complex affine span of the support of the
law of $m(y)$. It contains zero since $\int m(y)d\beta(y)=0$.
The centers satisfying \eqref{eq:complexyoung} for a fixed $x$
form a closed affine set if nonempty, by subtracting the
expressions at all pairs of support points of $\alpha_x$.
Thus for almost every $x$, both $Q(u)$ and each $L_e(u)$ for
$e\in V$ are constant on that support. If $V=\mathbb C^2$,
every $\alpha_x$ is a point mass at $m(x)$. Then
$\int\|x_j-m(x)\|^2\,d\beta\to0$ by the conditional convergence,
contradicting the separation.

If $V$ is a coordinate line, say $W=0$, the second coordinate
of $u$ is constant on each support and equals that of $m(x)$,
which is zero. This contradicts the second marginal of $\mu_*$
being nonconstant.

For the remaining cases take a further weak limit of
$(a,b,d,a_j,b_j,d_j)$ under $\mathcal I$. Given the original
triple of lists, the last three entries $A,B,D$ have respective
laws $\alpha_a,\alpha_b,\alpha_d$ and are pairwise independent,
by the same pair domination and two-list argument as in
the preceding two-list convergence. More explicitly, any bounded
test of the triple of original lists projects, with its measure,
to a bounded density with respect to $\beta\otimes\beta$ on
each pair. Apply the two-list convergence against this density,
which follows for product tests by independence and then for
all $L^1$ tests by approximation. They satisfy
$Q(A-B)=Q(A-D)$ almost surely.

If $V$ is a nonisotropic complex line, take a vector $e$ spanning
it and a vector $f$ spanning the kernel of $L_e$, normalized
so that $Q(e)=Q(f)=1$. In the resulting basis $Q(s e+t f)=s^2+t^2$.
The measure $\alpha_x$ is supported on $s(x)e\pm t(x) f$, with
equal probabilities if the two points differ, since its mean
is in $V$. Here $s(x)$ and $t(x)^2$ are determined by the mean
and the common $Q$-value. The variable $t(x)^2$ has a nonatomic
law since each level in the plane is contained in at most two
translates of $V$. Conditional on the original triple the centered
squared second moment
$\mathbb E[(Q(A-B)-\mathbb E Q(A-B))^2]$ is
$4t(a)^2t(b)^2$ by pairwise independence. This identity uses the
ordinary complex square. Equality with the corresponding moment
for $A,D$ forces $t(b)^2=t(d)^2$, since $t(a)^2\ne0$ almost surely.
Leaf-pair domination contradicts nonatomicity.

Finally, if $V=\{0\}$, write $q(x)$ for the common value of
$Q(u)$ on the support of $\alpha_x$. Taking conditional means
gives $q(b)=q(d)$, since the three means are zero and the fresh
positions are pairwise independent. By the conic restriction on
$\mu_*$ the only possible atom of $q$ is zero. Thus
$Q(B)=Q(D)=0$ almost surely by leaf-pair domination. The two
coordinate lines through zero cannot both have positive mass,
so the leaves lie on just one of them, say $W=0$. Their first
coordinates are distinct almost surely by domination of their
joint law by $2\mu_*\otimes\mu_*$ and nonatomicity. The equality
$Q(A-B)=Q(A-D)$ forces $A$ on that same line. Since the apex
marginal gives positive mass to every positive-$\beta$ set,
this puts $\mu_*$ on the line, a contradiction. This proves
uniform total boundedness in mean square.

To obtain the stated uniform norm, any two arrays on the same
sites whose mean square difference tends to zero must have
maximum difference tending to zero. Otherwise take a subsequence
where all but $o(n)$ common sites agree up to $o(1)$ uniformly,
and where one exceptional pin has different limits $p,p'$.
All labels occurring between good sites have complex values
differing by $o(1)$ between the arrays. Every missing class has
at most three times the number of exceptional sites in edges,
so the staircase gives only $o(n)$ missing classes. At the
exceptional pin this excludes just $o(n)$ incident edges.
Consequently the common limiting spatial law is supported on
$Q(X-p)=Q(X-p')$. This is an affine complex line since
$p\ne p'$, impossible by the nonconstant marginals and
the nonisotropic line restriction. This sequential implication
and the mean square bound applied to a maximal separated family
give the claimed covering in the maximum norm.
\end{proof}

\section{Uniform holomorphic parametrizations of the complex realizations}
\label{sec:analyticfamily}

For an embedding consider its normalized array $X=U_\sigma$ from
Theorem~\ref{thm:complexcompact}. Use maximum norms on arrays and
parameter vectors. Define the quadratic map $\mathcal F$ by taking
as coordinates
\[
 Q(X_i-X_j)-Q(X_k-X_l)
\]
for all comparisons of equally long edges in the original configuration.
Let $\mathcal A_X$ be the complex derivative of $\mathcal F$ at $X$.
In particular $\mathcal F(X)=0$.

\begin{lemma}\label{lem:complexrank}
There are absolute $M,C$ such that at each such $X$ of a sufficiently
large crescent one can select at most $M$ scalar array entries, with
coordinate projection $P_X$, so that
\[
              \|V\|_\infty\le C\max\{\|\mathcal A_X V\|_\infty,
                                             \|P_X V\|_\infty\}
\]
for every complex array $V$.
\end{lemma}

\begin{proof}
First there are absolute $\delta>0$ and $M$ such that
\[
   \{V:\|V\|_\infty\le1,\quad \|\mathcal A_X V\|_\infty\le\delta\}
\]
contains at most $M$ arrays pairwise separated by at least $1/2$
in maximum norm. Indeed suppose otherwise with $\delta\to0$ and
$n\to\infty$. At a finite stage assign to each length label the
list of values
\begin{equation}\label{eq:seclabel}
              L_{X(i)-X(k)}(V(i)-V(k))
\end{equation}
over the separated arrays $V$ at one representative edge $ik$.
These values are bounded, and changing representatives changes
each entry by at most $\delta$.

First, if two such arrays \(V,V'\) differ by \(o(1)\) in mean
square, then they do so in maximum norm. Otherwise pass to a
subsequence on which they agree up to \(o(1)\) uniformly outside
\(o(n)\) sites and one exceptional pin \(i\) satisfies
\(V(i)-V'(i)\to e\ne0\), \(X(i)\to p\). Every label seen on a
pair of good sites has values in \eqref{eq:seclabel} differing
by \(o(1)\). Every remaining label has multiplicity \(o(n)\)
uniformly by the degree cap on the exceptional sites. Thus only
\(o(n)\) labels remain by the staircase. These account for
\(o(n)\) incident edges at \(i\), so the limiting site law for
\(X\) is supported on \(L_{p-u}(e)=0\) in the variable \(u\).
This is a complex affine line, impossible by
Theorem~\ref{thm:complexcompact}, including the nonconstancy of
each coordinate.

Hence the packing would give unboundedly many \(V_j\)
pairwise separated by a fixed positive amount in mean square,
passing to a subsequence if necessary. As in the proof of
Theorem~\ref{thm:complexcompact}, take the limiting law \(\beta\)
of the lists \(x=(u,v_1,v_2,\ldots)\) with \(u=X(i)\),
\(v_j=V_j(i)\), and take a limiting measure \(\lambda\) of the
label lists of \eqref{eq:seclabel}, with mass \(1/n\) per label.
The limit preserves pairwise mean square separation. For
independent lists \(x=(u,v_1,\ldots)\), \(y=(u',v'_1,\ldots)\)
the label list has coordinates
\[
                     R_j=L_{u-u'}(v_j-v'_j)
\]
since $\delta\to0$. The law of \((x,R)\) is dominated by
\(3\beta\otimes\lambda\).

Take a subsequence of list indices \(j\to\infty\) with conditional
limits \(\alpha_x\) of \(v_j\) against all \(L^1(\beta)\) tests,
and let \(m(x)=\int v\,d\alpha_x(v)\).
As in \eqref{eq:complexyoung}, the integral
\[
  \int F(x,y)\big(f(v_j)-\alpha_x(f)\big)R_j\,
                  d\beta(x)d\beta(y)
\]
tends to zero for bounded \(F\) and continuous \(f\).
Indeed project the measure weighted by \(F\) to \((x,R)\)
and approximate its bounded density by sums of products.
The two-list conditional limit gives
\[
         L_{u-u'}(v-m(x))=0
 \quad\text{for \(\alpha_x\)-almost every \(v\), for almost every \(x,y\)}.
\]
This follows by testing the covariance against a countable dense
family of \(f\). For almost every \(x,v\), the displayed relation
therefore holds for almost every \(y\). If \(v-m(x)\ne0\), the law
of \(u'\) lies on a complex affine line, again impossible.
Thus \(\alpha_x=\delta_{m(x)}\) almost surely. The conditional
convergence gives \(\int\|v_j-m(x)\|^2\,d\beta(x)\to0\),
contradicting separation.

Finally select a unit vector $V^1$ with derivative norm at most
$\delta$, if one exists, and an entry attaining its maximum.
Repeat inside the common kernel of previously selected entry
functionals. The chosen vectors have pairwise distances at least
one, so this stops within $M$ steps. On the remaining kernel,
the derivative bounds the norm from below by $\delta$ times
the norm. For an arbitrary vector zero the selected entries
and use $\|\mathcal A_X\|\le 8$, obtained by expanding the two
bilinear forms at coordinate diameter one. This proves the lemma.
\end{proof}

\begin{theorem}\label{thm:analyticfamily}
There are absolute integers $M,N$ such that for any sufficiently
large planar crescent all the $U_\sigma$ are contained in the
union of $N$ images of the closed unit polydisc in $\mathbb C^M$
by holomorphic maps into $(\mathbb C^2)^n$. These maps extend
holomorphically to the polydisc of radius three with norm bounded
by two there. No claim is made that every point of the image
solves the distance equations.
\end{theorem}
\begin{proof}
For one array $X$, Lemma~\ref{lem:complexrank} gives a bounded
inverse of the map $V\mapsto(\mathcal A_XV,P_XV)$ on its range.
Apply complex Hahn--Banach separately to each scalar output
coordinate of the inverse. Since the range norm for these outputs
is the maximum norm, this gives a linear extension $(B,E)$ with
the same bound $C\ge1$ and
\[
             V=B\mathcal A_X V+EP_XV .
\]
If $X+V$ is another solution, the quadratic equations imply
\[
                V=E t-B\mathcal F(V),\qquad t=P_XV .
\]
For $\|V\|,\|V'\|\le r$, expansion gives
$\|\mathcal F(V)\|\le 8r^2$ and
$\|\mathcal F(V)-\mathcal F(V')\|\le16r\|V-V'\|$.
Use $r=1/(64C)$ and $a=r/(8C)$. For $\|t\|<3a$ the right
side is a contraction of the closed radius-$r$ ball into itself.
Iteration from zero converges uniformly to a holomorphic solution
$V(t)$ there, unique in that ball. In particular every solution
within $a$ of $X$ has this representation. Take $N$ centers among
the arrays to cover all embeddings to accuracy $a$, by
Theorem~\ref{thm:complexcompact} at accuracy $a/2$. Use the maps
$u\mapsto X+V(au)$ and pad the input dimension by ignored
variables as necessary.
\end{proof}

\begin{corollary}\label{cor:analyticcells}
For every real $R\ge1$ and all sufficiently large $n$ one may
partition the sites into at most $\exp(C_1 R^{M+1})$ cells, with
$C_1$ absolute, such that two sites in the same cell are at
distance at most $e^{-R}$ in each of the normalized arrays
simultaneously. In particular,
\[
                           H\gg (\log n)^{1/(M+1)} .
\]
\end{corollary}
\begin{proof}
Expand each scalar function of each map around zero. Its Taylor
coefficients of multi-index $\nu$ are bounded by $2\cdot2^{-|\nu|}$
by Cauchy's inequalities on the polydisc of radius two. Up to
uniform error $e^{-R}/4$ on the unit polydisc one may truncate
at total degree $C_M R$ by geometric summation. There are
$O_M(R^M)$ terms per function. Rounding each coefficient to a
mesh $c_M e^{-R} R^{-M}$ costs at most another $e^{-R}/4$
for small enough $c_M$. Group sites by all their rounded
coefficients for both coordinates and all $N$ charts. There are
at most $\exp(O(R))$ choices per coefficient, giving the bound.

For any two distinct sites $i,j$,
\[
       \sum_v w_v\log\frac{\operatorname{diam}_v(Z)}
                                      {|z_i-z_j|_v}=H .
\]
All summands are nonnegative. Two distinct sites in a common
cell therefore force $H\ge R$ by considering only archimedean
places. Choose $R$ with $C_1R^{M+1}=\tfrac12\log n$.
\end{proof}

\begin{lemma}\label{lem:archturn}
For every \(\epsilon>0\) there is an \(R<\infty\) such that in every
sufficiently large crescent and for every complex embedding \(\sigma\)
I have
\[
 R^{-1}\le |\sigma\lambda_I|,\ |1-\sigma\lambda_I|\le R
\]
except on at most \(\epsilon n^2\) ordered isosceles triangles.
\end{lemma}
\begin{proof}
Use the coordinate arrays of Theorem~\ref{thm:complexcompact},
denoted here by \((Z_i,W_i)\). If the first modulus is unbounded
on a population of positive lower density in the sense of a
sequence of thresholds tending to infinity, then on these triangles
\[
        Z_j-Z_a=o(1),\qquad W_i-W_a=o(1)
\]
uniformly, by the two ratio expressions in the introduction. Take a weak limit of the site
probabilities and of the measures on the selected triples with
weight \(n^{-2}\). Every pair marginal of the latter is dominated
by twice the square of the limiting site law. Thus both coordinate
marginals of the site law have atoms, since two independent copies
of each coordinate coincide with positive probability. This is
impossible by Theorem~\ref{thm:complexcompact}. Interchanging the
leaves gives the lower bound for the same modulus. The upper bound
for the other follows by the triangle inequality. If
\(|1-\sigma\lambda_I|\to0\) uniformly on some positive population,
the two leaves coincide in both coordinates in the limit. This
contradicts nonatomicity and the same pair bound.
\end{proof}

\begin{theorem}\label{thm:analyticangle}
Put $G(n)=F(n)^{1/(M+1)}$, where $F(n)=(\log n)^{1/8}$.
Fix integers $a,d$, not both zero. There is $c_{a,d}>0$ such
that uniformly over nonzero algebraic $s$ the number of ordered
isosceles triangles with
\[
                  h\big(s\lambda_I^a(1-\lambda_I)^d\big)
                            \le c_{a,d} G(n)
\]
is $o(n^2)$. In particular the rotation itself and the quotient
of squared base and leg lengths obey this quantitative bound.
\end{theorem}
\begin{proof}
Suppose the count is at least $b n^2$ along a sequence for some
$b>0$. By Lemma~\ref{lem:archturn} and the joint nonatomicity in
Theorem~\ref{thm:complexcompact}, there are constants $D<\infty$
and $u>0$ such that for at least half of the selected triangles
$I=(p,i,j)$ at least $9/10$ of the embeddings have
\[
 D^{-1}\le |\sigma\lambda_I|,|1-\sigma\lambda_I|\le D,
 \qquad
 \max(|Z_i-Z_p|,|W_i-W_p|)\ge u,
\]
where $(Z,W)$ are the normalized entries. Indeed make the average
exceptional fraction less than $1/20$, using the pair domination
and Markov's inequality. Use a number field also containing
$s$. The constants $u,D$ may depend on $b$.

Choose $R=c_0G(n)$ with $c_0>0$ so small that the cube of the
cell count in Corollary~\ref{cor:analyticcells} is at most
$L(n)^{1/2}$. Take a largest triple of cells on the retained
triangles. For any prescribed $\lambda\ne0,1$ at most
$2n^2/L(n)$ ordered triangles have that ratio, by applying
Lemma~\ref{lem:strong} to the rotations about the possible apices,
counting at most $n/L(n)$ matches per remaining apex. The nonconstant function
$t\mapsto s t^a(1-t)^d$ has bounded fibers, so two triangles in
this triple have distinct values $Y,Y'$.

At each embedding good for both triangles their rotations differ
by $O_{u,D}(e^{-R})$, using the larger of the two denominators
by the two representations of the rotation. Consequently
\[
              |1-\sigma(Y/Y')|\ll_{u,D,a,d}e^{-R}.
\]
The scalar has canceled. The common good embeddings have proportion
at least $4/5$. By the product formula and the height triangle
inequality,
\[
      \tfrac45 R-O_{u,D,a,d}(1)
      \le h(1-Y/Y')\le h(Y)+h(Y')+\log 2.
\]
Taking $c_{a,d}=c_0/4$ gives a contradiction. The squared length
quotient is $-(1-\lambda_I)^2/\lambda_I$.
\end{proof}

\section{A lower bound for the heights of isosceles rotations}
\label{sec:heightdesign}

Here $H$ denotes the simultaneous height of
Section~\ref{sec:heighttrdeg}. For an ordered isosceles triangle
$I=(a,i,j)$ with apex $a$ and distinct vertices put
$\lambda_I=(z_i-z_a)/(z_j-z_a)$. All logarithms in this section
are natural.

\begin{theorem}\label{thm:heightdesign}
For every $0<\delta\le1$ there are constants $c_\delta>0$ and
$N_\delta$ such that, in any chosen realization of size
$n\ge N_\delta$, fewer than $\delta n^2$ ordered isosceles
triangles satisfy
\[
              h(\lambda_I)+1<c_\delta H/(\log n)^2 .
\]
\end{theorem}

I first give the finite construction, keeping track of the cost
of elimination. A wedge will mean an apex with an unordered pair
of leaves. Its rotation height is independent of the order of the
leaves, since inversion preserves height. Every unordered pair
of sites lies in at most six wedges. With the pair as leaves there
are at most two apices by noncollinearity, and with either member
as apex there are at most two other leaves by nonconcyclicity.
For an algebraic vector $c$ write $h_0(c)=h([1:c])$ for the
logarithmic projective height with a coordinate $1$ adjoined.

\subsection{Short representations from walks among the leaves}

The key point is that different sets of apices give different
formal expressions for the last site of a walk, provided no
apex is used twice. I allow a logarithmic number of apices.

\begin{lemma}\label{lem:walkanchors}
Fix $0<d\le 1/16$. Suppose an algebraic set of $n$ planar sites
in general position has at least $4dn^2$ wedges of rotation height
at most $T$. Designate any such family of at least $4dn^2$ wedges.
For all sufficiently large $n$ there is a list of $m\ll_d\log n$
sites, with column of coordinates $Z_*$, and a set of sites with
rows $c_i$ such that
\[
 z_i=c_i Z_*,\qquad h_0(c_i)\ll_d (1+T)\log n .
\]
At least $c_dn^2$ designated wedges have all three sites in this set,
where $c_d>0$ depends only on $d$.
\end{lemma}

\begin{proof}
Repeatedly delete any site in fewer than $dn$ remaining designated
wedges and the wedges containing it. At least $3dn^2$ wedges
remain. Let $A$ be the set of apices of at least $dn$ remaining
wedges apiece. A site is the apex of at most $n$ wedges, since
$\binom r2\le r$ for $r\le3$ at each length. Hence $|A|\ge 2dn$.

Put $M=\lceil C_d\log n\rceil$, $l=\lfloor dM/16\rfloor$, taking
$C_d$ large enough that $2^l>n$ for large $n$. Set
$D_0=10M(1+T)$. Choose $B\subseteq A$, maximal subject to
$|B|\le M$ and to there being no nonzero homogeneous relation
among its coordinates with algebraic coefficient row of height
$h_0$ at most $D_0$. I claim that $\gg_d n$ of the surviving
sites are expressible on $B$ by rows of height $h_0$ at most
$D_0$. If $|B|<M$, maximality gives this for every member of
$A\setminus B$. In fact the relation obtained on adjoining
such a site has nonzero coefficient there, and division by it
preserves the stated bound by projective invariance. Members
of $B$ itself use the coordinate rows.

Suppose $|B|=M$. Form a multigraph on the surviving sites by
joining the two leaves of each remaining wedge with apex in $B$,
labeling this edge by its apex. There are at least $dnM$ edges.
At a vertex each apex labels at most two incident edges, so
the maximum degree is at most $2M$. Deleting vertices of current
degree less than $dM/2$ leaves at least $dnM/2$ edges and thus
at least $dn/2$ vertices. From each of these starting vertices
$x$ take walks of $l$ steps in the remaining multigraph, with
no repeated label. There are at least $dM/2-2l\ge dM/4$ choices
at each step. For any prescribed set of $l$ labels there are at
most $2^l l!$ walks from $x$, by ordering the labels and choosing
between at most two edges at each step. The number of different
sets of labels is therefore at least
\[
          \frac{(dM/4)^l}{2^l l!}\ \ge\ 2^l>n .
\]

Represent the successive sites by formal rows on the starting
coordinate $z_x$ and the coordinates of $B$, using separate slots
even if $x\in B$. Start with $(1,0,\ldots,0)$. At a step of
label $j$ the row changes by
\[
                   c\longmapsto\lambda c+(1-\lambda)e_j
\]
with one of the two rotations of that wedge. Each used label
has a nonzero coefficient in the final row, since it occurs once
and all subsequent multipliers are nonzero. All unused labels
have zero coefficient. Thus distinct label sets give distinct
rows. Each has $h_0(c)\le l(T+\log 3)$, since at each place
the maximum norm including one increases by at most
$\max(1,|\lambda|_v)$ times a factor three at infinite places
and one elsewhere.

There are more such rows than sites. Two distinct rows give the
same final site, and their difference has height $h_0$ at most
$2l(T+\log 3)+\log 2<D_0$. Its starting coefficient is nonzero,
since otherwise I have a forbidden nonzero relation on $B$.
Division by the starting coefficient expresses $z_x$ on $B$
within the desired bound. This proves the claim in both cases.

To finish, take all surviving wedges touching the expressed sites.
There are $\gg_d n^2$ of them by the initial deletion. Order them
with an expressed site first, ordering the other two positions
arbitrarily. For a site $y$ appearing in position two, list the
possible partners in position three, and conversely for position
three. There are at most six wedges for each ordered pair of
partners. Deleting the wedges where the corresponding list at
either position has size less than $\epsilon n$ costs at most
$12\epsilon n^2$, so $\gg_d n^2$ remain for small fixed
$\epsilon=\epsilon(d)>0$. Keep the original lists. Choose two
independent uniform additional anchors, one for each of these
positions. Each remaining wedge has probability at least
$\epsilon^2$ that both anchors belong to the respective lists.
Fix a choice retaining $\gg_d n^2$ wedges with these two hits.
Each hit gives an expression of the corresponding site from
an already expressed site and its additional anchor by one
wedge equation. Its solution row has the form $(A c+B' e_j)/C$
with $A,B',C$ from $1,\lambda,1-\lambda$ up to signs. In homogeneous
coordinates use $[C:A c+B'e_j]$. Its local maximum is bounded by
$\max(1,|\lambda|_v)\max(1,\|c\|_v)$ times a factor four at infinite
places and one elsewhere. Thus this step adds $O(1+T)$ to the
row height. Choosing one row per site proves the lemma.
\end{proof}

\subsection{Eliminating the auxiliary sites}
\begin{lemma}\label{lem:heightcompression}
Fix $0<d\le1/16$ and $0<\tau\le1$. Suppose an algebraic set of
$n$ planar sites in general position has at least $4dn^2$ wedges on
which $h(\lambda)\le T$ and $|1-\lambda|\ge\tau$.
For all sufficiently large $n$ there is a subset $S$ of $\gg_d n$
sites and $b\ll_{d,\tau}1$ distinguished sites $s_1,\ldots,s_b$
in $S$ such that every $i\in S$ has a representation
\[
 z_i=\sum_{j=1}^b a_{ij}z_{s_j},\qquad
 h_0((a_{ij})_{j=1}^b)
       \ll_{d,\tau}(1+T)(\log n)^2 .
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:walkanchors} designating the indicated wedges.
On the set with rows assigned, retain all such wedges and repeatedly
remove vertices of remaining wedge degree less than $\gamma n$,
where $\gamma=c_d/2$. At least $\gamma n^2$ wedges survive.
Call the set of remaining sites $S$. It has size $\gg_d n$ by
the pair bound.
\medskip
\noindent\textbf{Eliminating the residuals.}
For every surviving wedge form the row
$r=c_i-\lambda c_j-(1-\lambda)c_a$. It annihilates $Z_*$,
and $h_0(r)\ll_d (1+T)\log n$ by the local triangle inequality
and the bound on the three rows. Choose a basis of these residual
rows from the list itself. Write $R$ for the matrix of the $r_0$
basis rows, and $J$ for a set of $r_0$ columns giving a nonsingular
minor. Subtract from each row $c$ the unique combination of rows
of $R$ which makes its entries in $J$ zero. Denote the resulting
row by $\pi c$. The map is linear, preserves $cZ_*$, and kills
all residuals. For $r_0=0$ take the identity map.

Each remaining entry of $\pi c$ is, up to sign, a minor of
the matrix obtained by appending $c$ to $R$, using all rows and the pivot columns with one
extra column, divided by the common pivot determinant. Bounding
the homogeneous vector of all these numerators and the denominator
by expansion at each place gives
\begin{align*}
 h_0(\pi c_i)
 &\le h_0(c_i)+\sum_{r\text{ row of }R} h_0(r)+\log((r_0+1)!)\\
 &\ll_d (1+T)(\log n)^2 .
\end{align*}
Here $r_0\le m\ll_d \log n$ and $m\le n$. This step uses
only the number of anchors, even when almost all sites have
received rows.

\medskip
\noindent\textbf{Rank of the exact wedge equations.}
Let $A$ have one row per surviving wedge and columns indexed by
$S$, with entries $1,-\lambda,-(1-\lambda)$ in the three
indicated positions and zero elsewhere. All columns of the
matrix with rows $\pi c_i$ belong to $\ker A$. The diagonal
entries of $A^* A$ are at least $\gamma n\tau^2$, and its off-diagonal
entries have modulus at most $24$ by the pair bound. Dividing
each row of $A^*A$ by its diagonal entry yields the identity plus
a matrix of squared Frobenius norm at most $24^2 \gamma^{-2}\tau^{-4}$.
This bounds the nullity, as the error matrix acts as minus the
identity on the kernel. Thus the rows $\pi c_i$ have rank
$b\le24^2 \gamma^{-2}\tau^{-4}$. It is positive since the sites are
distinct and $z_i=(\pi c_i) Z_*$.

Choose basis rows $\pi c_{s_j}$ and solve for each $\pi c_i$
in this basis using a common nonsingular minor. The same determinant
height estimate gives the coefficient vector height at most
$(b+1)\max_{i\in S} h_0(\pi c_i)+\log(b!)$. As $b\le n$, this
is bounded as claimed. Multiplication by $Z_*$ proves the asserted
representation of each $z_i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:heightdesign}]
Otherwise for some fixed $\delta$ there is a sequence with
$n\to\infty$ and at least $\delta n^2$ ordered isosceles triangles
of rotation height at most $T$, where
$(1+T)(\log n)^2=o(H)$. Thus at least $\delta n^2/2$ wedges
satisfy the height bound. Normalize to diameter one in a fixed
compact disk and take a subsequential weak limit of the site laws.
The limit is nonatomic by Theorem~\ref{thm:complexcompact} applied to the original embedding. Hence some
fixed $0<\tau\le1$ makes the number of unordered pairs at
distance at most $\tau$ less than $\delta n^2/8$ for all
sufficiently large indices. At most two wedges have any given
base. Since the base length is $|1-\lambda|$ times the leg
length, at least $\delta n^2/4$ wedges satisfy both bounds in
Lemma~\ref{lem:heightcompression}.

Use the normalization with two sites at zero and one, which
preserves $H$, the rotations and their heights. Apply that lemma
with $d=\delta/16$ to get
a positive proportion of sites expressed on boundedly many sites
with coefficients of heights $o(H)$. This contradicts
Lemma~\ref{lem:minimum}.
\end{proof}

\section{A determinant estimate for angular heights}\label{sec:jointdeficit}

Use the notation of Section~\ref{sec:heighttrdeg}. At a place $v$ put
\[
 Z_v=\operatorname{diam}_v(Z),\quad W_v=\operatorname{diam}_v(W),
\]
\[
 \delta_v(i,j)=\max\left\{\frac{|z_i-z_j|_v}{Z_v},
                   \frac{|w_i-w_j|_v}{W_v}\right\},
 \qquad l_v(i,j)=-\log\delta_v(i,j),
\]
where $l_v(i,i)=+\infty$. For $t>0$ let $B_v(i,t)$ be the set of sites $j$ with $l_v(i,j)\ge t$. At nonarchimedean places these are classes of an equivalence relation. At archimedean places I use the balls as given. The two coordinate diameters are taken separately.

\begin{theorem}\label{thm:jointdeficit}
For algebraic crescents put
\[
 R(\eta)=\frac{1}{n(n-1)}\sum_{i\ne j}\sum_v w_v
 \int_0^{l_v(i,j)}
 {\bf1}_{\{|B_v(i,t)|\le\eta n,\ |B_v(j,t)|\le\eta n\}}\,dt.
\]
Uniformly for all sufficiently large $n$ and all
$(\log n)^{-6}\le\eta\le 1/100$ one has
\[
                R(\eta)\ll H\sqrt\eta+\eta\log(1/\eta).
\]
\end{theorem}

\begin{proof}
Fix $m=\lfloor(8\eta)^{-1/2}\rfloor$ and $M=m^2$. Sample an ordered list $S$ of $M$ distinct sites uniformly. Let $\mathcal D$ be the determinant of the $M\times M$ matrix with these rows and columns $z^a w^b$ for $0\le a,b<m$. The probability that $\mathcal D=0$ tends to zero, uniformly even after specifying any two distinct sites in the first two rows. Those two rows are independent. If the first $k<M$ rows are independent, a nonzero polynomial in the indicated span vanishes on them. Any dependent next row must lie in its zero set. The change from $(z,w)$ to real Cartesian coordinates is invertible over $\mathbb C$, so a nonzero real or imaginary part is a nonzero real polynomial. For use also with growing $m$, the number of sites on this zero set is $O(m^{14}n^{3/4})$, with an absolute constant. Indeed remove all line and circle factors at a cost of at most $6m$ sites. For a remaining curve of degree $d\le 2m$ carrying $k$ sites use \cite[Theorem 1.1 and the remark following its proof]{PdZ}. The bound $\gg d^{-20/3} k^{4/3}$ for its distinct distances gives $k\ll d^5 n^{3/4}$, more than sufficient here. A union bound gives a probability
$O(Mm^{14}n^{3/4}/(n-M))=o(1)$ uniformly in the stated range.

At any place translate by one site and divide the two coordinates by actual differences attaining $Z_v,W_v$, respectively. Every entry in the normalized matrix has modulus at most one. Translation acts triangularly on the columns with diagonal one, so the absolute value of its determinant is
\[
       |\mathcal D|_v (Z_v W_v)^{-M(m-1)/2}.
\]
Put $e_v=1$ at archimedean places and $e_v=0$ otherwise. For any forest $F$ on $S$ root its components and subtract the row of each parent from that of each child in decreasing order of depth. Each difference row has entries bounded by $(2m)^{e_v}\delta_v(i,j)$ for its parent edge $ij$, by telescoping the products. When $\mathcal D\ne0$, expansion gives
\[
 \sum_{ij\in F}l_v(i,j)
 \le \tfrac12 M(m-1)\log(Z_v W_v)-\log|\mathcal D|_v
                  +e_v\log\big(M!(2m)^M\big).
\]
Choose the forest by adding edges in decreasing order of $l_v$, skipping edges that would make a cycle. At every $t>0$ the retained edges of weight at least $t$ span each component of the graph of weights at least $t$. Their number dominates the number of isolated edges in that graph, meaning components consisting of precisely two vertices. Integrate in $t$ and sum over $v$. By the product formula for $\mathcal D$, on the event of nonvanishing the total integrated number of isolated edges with these weights is at most
\[
                 M(m-1)H+\log\big(M!(2m)^M\big).
\]
The sums reduce to finitely many places at each finite stage.

Conversely, condition on two rows being $i,j$ as in the integrand of $R(\eta)$ with $t\le l_v(i,j)$. Each other row hits their two balls with probability at most $2\eta n/(n-2)$. Since $M\eta\le1/8$, the probability that $ij$ is isolated and $\mathcal D\ne0$ is at least $1/2$ for sufficiently large $n$, uniformly in $i,j,v,t,\eta$. Taking expectations, with the isolated edge count set to zero on the event of vanishing, gives
\[
       \tfrac12\binom M2 R(\eta)\le
                 M(m-1)H+\log\big(M!(2m)^M\big).
\]
Divide by the coefficient on the left. Since $M=m^2$ and
$m\asymp\eta^{-1/2}$, the two resulting terms are
$O(H/m)$ and $O(\log M/M)$, respectively.
\end{proof}

\begin{proposition}\label{prop:angleheight}
For an isosceles triangle with apex $a$ and ordered leaves $i,j$
put $\lambda=(z_i-z_a)/(z_j-z_a)$. At every place,
\[
 l_v(i,j)-\min\{l_v(i,a),l_v(j,a)\}
       =\log\max(1,|\lambda|_v)-\log|1-\lambda|_v .
\]
Consequently
\begin{equation}\label{eq:heightiso}
 h(\lambda)=\sum_v w_v
 \left(l_v(i,j)-\min\{l_v(i,a),l_v(j,a)\}\right).
\end{equation}
\end{proposition}
\begin{proof}
The two identities
\[
 z_i-z_a=\lambda(z_j-z_a),\qquad w_j-w_a=\lambda(w_i-w_a)
\]
hold in the field because the squared lengths of the legs agree.
Set
\[
 m_v=\max\left(\frac{|z_j-z_a|_v}{Z_v},
                    \frac{|w_i-w_a|_v}{W_v}\right).
\]
Then $\delta_v(i,j)=|1-\lambda|_v m_v$ and
$\max(\delta_v(i,a),\delta_v(j,a))=\max(1,|\lambda|_v)m_v$.
Take the logarithm of their ratio and use the product formula
for the nonzero number $1-\lambda$.
\end{proof}

\begin{corollary}\label{cor:heavyiso}
Write $\mathcal I$ for the ordered isosceles triples with distinct vertices, with apex first, and $\lambda_I$ for the preceding ratio. Put
\[
 T_I(\eta)=\sum_v w_v\int_0^{l_v(i,j)}
 {\bf1}_{\{\max(|B_v(i,t)|,|B_v(j,t)|)>\eta n\}}
 {\bf1}_{\{a\notin B_v(i,t)\ \text{or}\ a\notin B_v(j,t)\}}\,dt
 \qquad(I=(a,i,j)).
\]
Uniformly for all sufficiently large $n$ and all
$(\log n)^{-6}\le\eta\le 1/100$ one has
\[
 \frac{1}{|\mathcal I|}
       \sum_{I\in\mathcal I}|h(\lambda_I)-T_I(\eta)|
          \ll 1+H\sqrt\eta+\eta\log(1/\eta).
\]
\end{corollary}
\begin{proof}
Without the first indicator the integral gives the positive part of the local difference in \eqref{eq:heightiso}. Its negative part has size at most $e_v\log 2$ by the triangle inequality. Deleting the levels with small balls costs at most $2n(n-1) R(\eta)$ in the sum over $\mathcal I$, since a fixed pair of leaves has at most two apices. Now use $|\mathcal I|\gg n^2$ and Theorem~\ref{thm:jointdeficit}.
\end{proof}

\subsection{A weighted comparison with rotation heights}
\label{sec:logweight}

For \(0<\delta<1\) let \(T_v(\delta)\) be the supremum of the
positive depths \(t\) for which some \(B_v(i,t)\) of
Section~\ref{sec:jointdeficit} has at least \(\delta n\) sites,
taking zero for an empty set. It is finite and attained when
positive for \(n>1/\delta\). Put
\[
                     A_\delta=\sum_v w_v T_v(\delta).
\]
These sums can be taken in any number field of definition.

I will compare these sums to the mean rotation height $B=\mathbb E_I h(\lambda_I)$.
For any different algebraic numbers $\lambda,\lambda'$ the projective chord
\[
   d_v(\lambda,\lambda')=
      \frac{|\lambda-\lambda'|_v}
        {\max(1,|\lambda|_v)\max(1,|\lambda'|_v)}
\]
satisfies
\[
         \sum_v w_v(-\log d_v(\lambda,\lambda'))=h(\lambda)+h(\lambda')
\]
by the product formula. Terms before weighting are nonnegative
at the finite places and at least $-\log 2$ at infinity.
Thus any subcollection of the terms costs at most the two
heights plus $\log 2$ after weighting.

\section{Isosceles triangles across arithmetic classes}
\label{sec:graphrotations}

The following counting statement permits arbitrary sets of symbols.
It needs only one test on the distance labels.

\begin{theorem}\label{thm:crossiso}
For each \(\eta>0\) there is \(c_\eta>0\) with the following property
in every sufficiently large planar crescent. Give each site \(x\)
two symbols \(a_x,b_x\), such that each value of each individual symbol
occurs at most \((1-\eta)n\) times. Suppose the truth value of
\[
               a_x\ne a_y \quad\text{and}\quad b_x\ne b_y
\]
depends only on the distance \(|x-y|\). Then at least \(c_\eta n^2\)
isosceles triangles with a distinguished apex have more than one
joint symbol among their three vertices.
\end{theorem}

\begin{proof}
Call edges whose two symbols both differ active. An edge is crossing
if its endpoints have different joint symbols. I first record a
count for the active edges on any subset. Let \(r_{ij}\) be the
relative frequencies of joint symbols, with row and column sums
\(p_i,q_j\), and put \(P_*=\max_i p_i\). For the positive rows
write \(\rho_{ij}=r_{ij}/p_i\). Convexity gives
\[
 \sum_i p_i^2-\sum_{i,j}r_{ij}^2
    =\sum_i p_i^2\left(1-\sum_j\rho_{ij}^2\right)
    \le P_*\left(1-\sum_j q_j^2\right).
\]
Thus the probability that two independent uniform sites in the
subset form an active edge is
\begin{equation}\label{eq:graphactive}
 A=1-\sum_i p_i^2-\sum_j q_j^2+\sum_{i,j}r_{ij}^2
      \ge (1-P_*)\left(1-\sum_j q_j^2\right).
\end{equation}
In particular the total number \(E\) of unordered active edges is
at least \(\eta^2n^2/2\).

Suppose along a countersequence the number of indicated triangles
is \(o(n^2)\). Count incidences \((x,d)\) of a pin and a positive
distance at which some crossing edge of length \(d\) meets a second
edge of that same length. Every such incidence gives one of the
indicated triangles. Since a pin has degree at most three at each
distance, I may delete \(o(n^2)\) edges so that at each remaining
crossing edge neither endpoint has any other edge of its length.
Keep track of the original multiplicities of the labels.

Let \(m\) be the maximum matching size in the original graph of
active edges. Then \(m\gg_\eta n\) since the endpoints of a maximal
matching meet all active edges. Each active label, after deletion,
has at most \(m\) edges. For fixed \(\epsilon>0\), only \(o(n)\)
active labels can have had multiplicity greater than
\(m+\epsilon n\). The staircase and then \(\epsilon\downarrow0\)
give
\[
                    E\le m^2/2+o(n^2).
\]
On the \(2m\) endpoints of a maximum matching each individual
symbol has frequency at most \(1/2\). By \eqref{eq:graphactive} the
active edge count there is at least \((2m)^2/8=m^2/2\). Consequently
the probability \(A\) on the endpoints tends to \(1/4\), and there
are \(o(n^2)\) active edges meeting their complement.

The equality case is rigid even when the number of symbols grows.
Indeed \eqref{eq:graphactive} and its transpose give
\(\sum_i p_i^2,\sum_jq_j^2\to1/2\) on the matching endpoints.
Since each frequency is at most \(1/2\), both marginals are
concentrated on two symbols of masses \(1/2+o(1)\). This follows
by summing \(p_i(1/2-p_i)\) and the corresponding column terms.
The identity in \eqref{eq:graphactive} gives
\(\sum_{ij}r_{ij}^2\to1/4\), so each of the four corresponding
joint symbols has mass \(1/4+o(1)\) by Cauchy--Schwarz.
Every site outside the matching has active edges to at least one of
these four classes. It follows that \(2m=n-o(n)\), and the same
four frequencies hold on the full population.

I now have \(E=n^2/8+o(n^2)\) and at least \(n/2-o(n)\) active
labels. For the latter conclusion, if at most \((1/2-\gamma)n\)
labels were active for fixed \(\gamma>0\), their total multiplicity
would be bounded by the sum of that many largest distinct integers
below \((1/2+\epsilon)n\), up to \(o(n^2)\). Its upper limit after
division by \(n^2\) and \(\epsilon\downarrow0\) would be at most
\(1/8-\gamma^2/2\).

There are \(n^2/4+o(n^2)\) crossing edges which are inactive,
since two independent symbols in the uniform two-by-two array
differ in exactly one coordinate with probability \(1/2\).
Even after deletion these edges use \(n^2/2+o(n^2)\) distinct
incidences of pins and inactive labels. At most \(n/2+o(n)\)
labels are inactive, so only \(o(n^2)\) such incidences are left
for edges within the joint classes. Those edges are all inactive
and have bounded degree at every incidence, yet there are
\(n^2/8+o(n^2)\) of them. This is the desired contradiction.
\end{proof}

\section{A quantitative covering at all places}
\label{sec:logquant}

Here I give a version of the covering assertion with an absolute
depth fraction, also valid at the complex places. The conclusion
concerns covers and does not require any lower bound on residue characteristic.

\begin{theorem}\label{thm:logquant}
There are absolute constants \(C_0,C_1\) with the following property
for all sufficiently large algebraic planar crescents. Let \(v\) be
any place and use separate diameter-one normalizations of \(z,w\).
Suppose a joint ball of radius \(r=e^{-T}\) in the maximum norm
contains at least \(\delta n\) sites, where
\[
           T>0,\qquad L(n)^{-1/8}\le\delta\le1
\]
and \(L(n)\) is from Lemma~\ref{lem:strong}. At an archimedean
place assume also \(T\ge C_0\). Then all sites can
be covered by at most \(C_1\delta^{-17}\) joint balls of radius
\(e^{-T/10000}\).
\end{theorem}
\begin{proof}
Write \(|\cdot|\) for the local absolute value in this proof.
Translate a site of the given ball to the origin. Both coordinates
have absolute value at most one. There is an absolute
\(0<\kappa<1\) such that each of the two conditions
\(|z|\ge\kappa\), \(|w|\ge\kappa\) holds on at least \(\kappa n\)
sites. At finite places this follows from the marginal gap in
Theorem~\ref{thm:place}. At the complex
places, failure along a sequence with thresholds tending to zero
would give a constant marginal in a subsequential limit, contrary
to Theorem~\ref{thm:complexcompact}. Implied constants below can
depend on \(\kappa\). I take \(C_0\) sufficiently large for all
fixed numerical comparisons used below at the complex places.
At a finite place all estimates of local absolute values below
hold with constant one, using the threshold one instead of
\(\kappa\) for the large coordinates. Indeed the coordinates
at such a threshold are units, all triangle inequalities are
ultrametric, the integer coefficients have absolute value at most
one, and the ball coverings need no enlargement. Keep
\(\kappa\) unchanged for the lower bounds on population sizes.
In particular all comparisons of distinct powers of \(r\)
require only \(r<1\) at the finite places.

I use a covering consequence of the pinned degree bound. If \(b\)
is a center with both coordinates bounded by one and at least
\(\rho n\ge 4\) sites within radius \(s\le1\), the values \(Q(y-b)\)
over all sites \(y\) are covered by \(O(1/\rho)\) balls of radius
\(O(s)\). In fact each such value is within \(O(s)\) of the
products for at least \((\rho n-1)/3\) distinct true labels seen
from \(y\). A maximal separated family with a sufficiently large
constant times \(s\) as separation has disjoint lists of labels.
In particular \(Q(y)\) is covered by \(O(1/\delta)\) balls of
radius \(O(r)\).

I first find another site \(b\) with at least one coordinate of
absolute value at least \(\kappa\) and at least
\(\beta n\) sites within radius \(s=r^{1/100}\), where
\(\beta\gg\delta^8\). I recall a quantitative counting estimate.
For either sign, if two matches have marks in a common bin out
of a partition into bins of maximum size \(\theta n^2\), their
ordered comparisons of multiplicity at most \(K\) have count
\begin{equation}\label{eq:logquantbins}
           O_K\big((\sqrt\theta+L(n)^{-1})n^3\big).
\end{equation}
Multiplicity here counts all matches of the chosen motion in the
prescribed families. Indeed perform the global deletions from
Proposition~\ref{prop:restricted}, costing \(O(n^3/L(n))\) in
total. Use the two line representations for this sign as in
Lemma~\ref{lem:local}. Each bin of size \(N\) gives at most
\(O(N^{3/2}+Nn/L(n))\) two-rich points, each accounting for at
most \(K^2\) of the specified comparisons. Summing proves the
estimate. It also holds when each bin is compatible with boundedly
many others and conversely, by taking unions of neighboring bins.
At a complex place I use square grids of the stated width and
boundedly many neighboring squares, and at a finite place balls
of the stated radius are disjoint or equal.

\paragraph{Points away from the two axes.}
Suppose first that at least \(\kappa n/2\) sites satisfy
\(|z|\ge\kappa\) and \(|w|\ge r^{1/10}\), allowing the
coordinates to be exchanged. Take a set \(U\) of at least
\(c_\kappa\delta n\) such sites with \(|zw-d|\ll r\)
for a fixed product \(d\) of one of them. Put
\[
             u=z,\quad v'=w/d,\qquad
      \kappa\le |u|\le1,\quad |v'-1/u|\ll r^{9/10}.
\]
Let \(\theta n\) be the maximum number of these sites with
\(u\) in any ball of radius \(s^2\). Such a ball gives a joint
ball of radius \(s\) about any one of its members by the displayed
bounds.

Count comparisons of edges within \(U\) with mass \(n^{-3}\)
per ordered comparison. The total mass is at least
\(c_\kappa'\delta^4\) by Cauchy--Schwarz over true labels. If the
ratios of first coordinates of the two directed edges are \(h,h'\),
then
\[
 |(h-h')(hh'-1)|\ll r^{9/10},
\]
by the product formula \(2-h-1/h\) for the exact hyperbola
and boundedness above and below of the ratios. Thus on the two
matches either the target-to-source ratios agree within
\(O(r^{9/20})\) or the products of target and source first
coordinates do so. Bin these two possibilities separately at
width \(r^{9/20}\). Every bin has \(O(\theta n^2)\) matches,
by fixing the source, since \(r^{9/20}\ll s^2\). Apply
\eqref{eq:logquantbins} to eliminate comparisons for which either
realizing motion has at most six matches within \(U\), at cost
\(O(\sqrt\theta+L(n)^{-1})\) in mass.

I may further require for both motions three matched sources
with first coordinates pairwise separated by more than \(s^2\).
Otherwise the first coordinates of all \(k>6\) matched sources
are covered by two balls of radius \(s^2\), so \(\gg k^2\)
ordered pairs of distinct matched sources are within \(2s^2\)
of one another (within \(s^2\) at a finite place). The number of such pairs of sites is
\(O(\theta n^2)\), using a bounded disk covering at a complex
place. Each has at most \(3n\) choices of matched targets,
each pair of matches determining the motion of the specified sign.
Thus the cost of this restriction is \(O(\theta)\) in mass.

For either remaining motion the source coordinates in the two
positions, denoted by \(x,y\), are \(u,v'\) in one order or the
other. The target has coordinates
\[
                 U_1=a x+b,\qquad V_1=a^{-1}y+c .
\]
For the three separated sources, both their \(x\)-coordinates
and their \(y\)-coordinates are mutually separated by
\(\gg s^2\), by the near-hyperbola bounds. Since targets are
bounded, \(|a|,|a^{-1}|\ll s^{-2}\). Expanding
\(U_1V_1-xy\) gives
\[
                 |ac x+a^{-1}b y+bc|\ll r^{9/10}.
\]
The determinant of the three rows \((x,y,1)\) has absolute
value \(\gg s^6\). Indeed for \((u,1/u,1)\) its absolute
value is the product of the three first-coordinate gaps divided
by the product of the three moduli, up to sign before taking
absolute value. Perturbation by \(O(r^{9/10})\) does not affect
the bound. Cramer's rule gives \(|b|,|c|\ll r^{9/10}s^{-8}\).

On the two matches of the comparison the two motions must agree
in first coordinate. Thus for the two source parameters \(u_i\)
one has
\[
              |a_+u_i^2-a_-|\ll r^{9/10}s^{-8},
\]
where \(a_+,a_-\) are the direct and reversing multipliers in
the same target chart. The two squares differ by at most
\(O(r^{9/10}s^{-10})\). Factoring their difference shows that
the two parameters agree up to sign within \(s^2\).
This restricts the remaining comparison mass to \(O(\theta)\)
by the pair bound. Comparing the lower and upper bounds gives
\(\theta\gg\delta^8\), since \(L(n)^{-1}=o(\delta^4)\).
This proves the assertion about \(b\) in this case.

\paragraph{Two arms near the axes.}
In the remaining case there are two populations \(A,B\) of at
least \(\kappa n/2\) sites apiece on which
\[
 A:\quad |z|\ge\kappa,\quad |w|< r^{1/10},\qquad
 B:\quad |w|\ge\kappa,\quad |z|< r^{1/10}.
\]
Let \(\theta n\) now denote the largest number of members in
a ball of radius \(s^2\) for the first coordinate on \(A\) or
for the second coordinate on \(B\). Compare edges between the
populations, using reversing motions with one match in \(A\)
and one in \(B\). Their comparison mass is \(\gg_\kappa 1\).
The product on such an edge is \(-z_A w_B+O(r^{1/10})\).
Consequently the ratio of first coordinates in the \(A\) match
and the reciprocal ratio of second coordinates in the \(B\)
match agree within \(O(r^{1/10})\). Bins at this width have
\(O(\theta n^2)\) matches.

Write \(k_A,k_B\) for the two counts of a reversing motion.
The comparisons with both counts at most \(K\) have mass
\(O_K(\sqrt\theta+L(n)^{-1})\) by \eqref{eq:logquantbins}.
Those with smaller count one and larger count above \(K\)
contribute \(O(1/K)\) by the sum of squares bound for the
larger count. For a motion with both counts at least two,
the multiplier and its inverse are \(O_\kappa(1)\), by taking
differences across the two populations in both coordinates.
Thus any two matched sources within \(A\) have first coordinates
differing by \(O_\kappa(r^{1/10})\), as their targets have
second coordinates that close. Likewise within \(B\) for the
other coordinate. The coincident-source estimate above gives
a bound \(O_\kappa(\theta n^3)\) on the sum of squares of both
counts for these motions. Taking \(K\) sufficiently large
in terms of \(\kappa\), I conclude \(\theta\gg_\kappa1\).
This gives the required second ball in the two-arm case as well.

\paragraph{Covering the full population.}
Write the center of the second ball as \(b=(b_1,b_2)\), with
\(|b_1|\ge\kappa\) after a possible exchange. For any two
centers with coordinates of modulus at most one, suppose the
two coordinates of their difference have absolute value
at least \(\rho\), and the corresponding product lists have
covers by \(m_1,m_2\) balls of radius \(O(u)\).
For each pair of list entries there are at most two joint balls
of radius \(O(\rho^{-1}((u/\rho)^{1/2}+u))\) covering all
compatible sites. Indeed translate one center to zero and write
the other as \((a,b')\). Subtract the two product approximations
to get \(b'z+aw=\ell+O(u)\). Together with \(zw=d+O(u)\)
this gives
\[
                  |b'z^2-\ell z+ad|\ll u .
\]
Factor the quadratic over the algebraic closure with the
extended absolute value. The first coordinate is within
\(O((u/\rho)^{1/2})\) of one of two roots. The second coordinate
is then controlled by the linear relation. Each occupied ball
can be recentered at a site at cost at most a factor two.

If \(|b_2|\ge s^{1/10}\), apply this argument to \(0,b\) with
\(u=s\), \(\rho=s^{1/10}\), using the pinned product covers of
sizes \(O(1/\delta),O(1/\beta)\). The resulting radii are
\(O(s^{7/20})\). Otherwise on \(|w|\ge\kappa\) the relation
\[
        b_1 w=zw-Q((z,w)-b)+b_1b_2-b_2z
\]
first gives \(O(1/(\delta\beta))\) possible balls for \(w\)
of radius \(O_\kappa(s^{1/10})\), one per pair of product
entries. On each such piece, the first product entry and the
lower bound on \(|w|\) control \(z\) to the same precision.
One joint ball thus contains \(\gg_\kappa\delta\beta n\) sites.
Take a site in this piece as third center, chosen with
\(|w|\ge\kappa\). Its two coordinate differences from at least
one of \(0,b\) have absolute value at least \(\kappa/2\).
Its pinned product cover has \(O(1/(\delta\beta))\) entries
at radius \(O_\kappa(s^{1/10})\). Apply the two-center
argument to that pair with \(\rho=\kappa/2\) at a complex
place. At a finite place one uses \(\rho=1\), since the second
coordinate of the third center is a unit while that of \(b\)
has modulus below one, and one of its first-coordinate differences
from \(0,b\) must also be a unit. This gives
\(O_\kappa(1/(\delta\beta^2))\) joint balls of radius
\(O_\kappa(s^{1/20})\), taking \(\beta\) to be a sufficiently
small constant times \(\delta^8\). All the radii obtained are
at most \(r^{1/10000}\) by increasing \(C_0\), proving the
claim.
\end{proof}

\section{Finite alphabets at a fixed mass threshold}
\label{sec:residuetests}

For fixed $M$ and $\eta>0$ consider maps from the sites into
a set of at most $M$ pairs in a field of characteristic zero.
The fields may vary. Require the following properties.
\begin{enumerate}
\item The product $Q$ on symbol differences depends only
on the true distance. Each value of either coordinate occurs
on at most $(1-\eta)n$ sites.
\item For every real motion with matches whose source symbols
exhibit variation of both coordinate projections, all its symbol
matches lie on the graph of a map of the corresponding sign
\begin{equation}\label{eq:res-maps}
 (z',w')\longmapsto (u z'+b,u^{-1}w'+d)
 \quad\text{or}\quad
 (z',w')\longmapsto (u w'+b,u^{-1}z'+d),\qquad u\ne0,
\end{equation}
respectively for direct and reversing motions.
The two variations may be witnessed by different pairs.
\end{enumerate}
Call these maps admissible markings.

\begin{lemma}\label{thm:logresidue}
Fix $\delta>0$ and use the separate diameter normalizations
at finite places. There are constants $c>0$,
$M\ge2$ depending only on $\delta$ such that, for sufficiently
large $n$, if $T=T_v(\delta)>0$ and
\begin{equation}\label{eq:smallrational}
      \nu_v(p)\le T/M\qquad\text{for every rational prime }p\le M,
\end{equation}
then at some $t\in[cT,T]$ the joint classes are the symbol
classes of an admissible marking with at most $M$ symbols and
the marginal gap $\eta$ of Theorem~\ref{thm:place}.
\end{lemma}
\begin{proof}
Suppose otherwise, taking $M\to\infty$ and $c=1/M$.
Translate one site to zero and divide each coordinate by
a difference attaining its diameter. All entries are now
integral, with the prescribed joint agreement depths.
In the field ultraproduct, with varying order $\nu=\nu_v$, consider
\[
 \begin{split}
 R&=\{a:\nu(a)\ge-\epsilon T\text{ along the ultrafilter for every }\epsilon>0\},\\
 \mathfrak m&=\{a:\nu(a)\ge\epsilon T\text{ along the ultrafilter for some }\epsilon>0\}.
 \end{split}
\]
The ultrametric inequality makes $R$ a ring and $\mathfrak m$
an ideal. Each element of $R\setminus\mathfrak m$ has inverse
in $R$, so $R/\mathfrak m$ is a field. Each fixed positive
integer has order $o(T)$ by factorization, so the field has
characteristic zero. Every normalized site gives a point in
$R^2$. By Theorem~\ref{thm:logquant} the number of reduced
symbols is bounded by $C_1\delta^{-17}$, since at depth
$T/10000$ a bounded number of balls already cover all sites.

Choose one representative site per reduced symbol. At the
finite stages take a worst covered site, minimizing the
maximum depth of joint agreement with any representative.
Its sequence still reduces to one of the fixed symbols.
Thus for some $c_0>0$ all sites agree with one of the
representatives to depth $c_0T$ along the ultrafilter.
Different representatives have joint agreement of depth
$o(T)$, and I may decrease $c_0$ to at most one and require
also agreement to depth $c_0T$ for each separate coordinate
of representatives with the same reduced coordinate. There
are only finitely many such pairs. The resulting joint
classes at $c_0T$ give the required marking into the common
field, with the marginal gap since each coordinate class
is contained in one ordinary residue class. Every choice of
a site from such a joint class along the ultrafilter gives
its assigned reduction. If a true product equality failed
to be respected at the finite stages along the ultrafilter,
choose violating quadruples and reduce to get a contradiction.

Likewise for a violating motion choose the sign and the set
of matched symbol pairs fixed along the ultrafilter. In the
normalized coordinates the original motion has the corresponding
form \eqref{eq:res-maps}, since its coefficients are recovered
from two matches. Variation of both source projections makes
both the multiplier and its inverse belong to $R$, by taking
coordinate differences with nonzero reduction. One match then
puts both translations in $R$. Reduction gives the required
graph, a contradiction. This proves the lemma.
\end{proof}

\begin{theorem}\label{thm:rescompact}
Fix $M,\eta$ and $\epsilon>0$. For every sufficiently large
planar crescent, among the joint symbol classes of all
admissible markings with these bounds, at most a bounded
number can be pairwise at symmetric difference distance
at least $\epsilon n$ in cardinality. The bound depends only
on $M,\eta,\epsilon$.
\end{theorem}
\begin{proof}
Suppose there are lists of such classes of length tending to
infinity in crescents with $n\to\infty$. By pigeonholing
I may take unbounded sublists where the alphabet names,
the selected symbol, the two coordinate equality tables,
the equality table of products on all symbol pairs, and
the subsets of symbol pairs lying on graphs of each form
in \eqref{eq:res-maps} are identical. There are only finitely
many such tables. Fix one characteristic-zero representation
of this common table for the entire sequence, with alphabet
$S$, and write $D(a,b)=Q(a-b)$ for the table values.
Admissibility is preserved by this replacement.

\paragraph{Two facts about lists of marks.}
I describe the limiting argument used several times. Suppose
each site is marked by a list of elements of a fixed finite alphabet,
and each true distance by another such list. Pad lists as necessary,
then pass to joint subsequential weak limits \(\beta\) of the site
laws and \(\lambda\) of the distance lists with mass \(1/n\) per
positive distance. Also pass to a joint limit of
\((x,y,R)\), where \(x,y\) are the lists of two independent uniform
sites and \(R\) is their distance list. The diagonal, of probability
\(1/n\), can be marked arbitrarily. Both \((x,R)\) and \((y,R)\)
have laws dominated by \(3\beta\otimes\lambda\) by the pinned
degree cap. Along a subsequence of indices \(j\to\infty\), write
\(p_x\) for the weak conditional limit of the site mark, so that
\[
 \int F(x)f(x_j)\,d\beta(x)\longrightarrow
 \int F(x)p_x(f)\,d\beta(x)\qquad(F\in L^1(\beta)).
\]
This follows by taking a weak limit of \((x,x_j)\) and conditioning
on its first coordinate. For two independent sites the conditional
limit is \(p_x\otimes p_y\), by approximation with sums of products.
For bounded \(F(x,y)\), any function \(f\) on the site alphabet,
and any uniformly bounded \(g_j(R)\),
\begin{equation}\label{eq:res-pin}
 \mathbb E\big[F(x,y)(f(x_j)-p_x(f))g_j(R)\big]\longrightarrow0.
\end{equation}
In fact the projection of the law weighted by \(F\) onto \((x,R)\)
has a bounded density relative to \(\beta\otimes\lambda\).
Approximate that density in \(L^1\) by sums of products of functions
of \(x\) and functions of \(R\), then use the preceding convergence.

I also use finite measures on lists of several sites, every pair
marginal dominated by a fixed multiple of \(\beta\otimes\beta\).
Take a further weak limit including the fresh marks at index \(j\).
Conditionally on \emph{all} the original lists, the fresh marks of
any two sites have product law \(p_x\otimes p_y\). Indeed the
projection onto these two original lists after weighting by any
bounded test of all lists has bounded density relative to
\(\beta\otimes\beta\). The two-site convergence applies with this
density as test.

Apply these facts to the symbol lists and the distance marks
given by $D$ on the endpoints. If $a$ is the selected symbol
and $p(x)=p_x(\{a\})$, then
$2\int p(x)(1-p(x))\,d\beta(x)\ge\epsilon$ by sending one index
to infinity and then the other in the symmetric difference
inequality. Thus there is genuine conditional
variation. I have $R_j=D(x_j,y_j)$ almost surely for all
$j$.
Use \eqref{eq:res-pin} with indicators of the possible product
values and the two-site convergence. It follows that for almost
every \((x,y)\), if \(X,Y\) are independent with laws \(p_x,p_y\),
then
\begin{equation}\label{eq:res-row}
 D(X,Y)\text{ is independent of }X\text{ and is independent of }Y.
\end{equation}
The assertion also holds for any two laws in the support of the
distribution of \(p_x\), including two copies of the same law,
since each independence condition is a closed system of polynomial
equations in the probabilities. The selected symbol still has
positive integrated conditional variance by separation.

\paragraph{Counting rules for a fixed support.}
For every set \(U\subseteq S\) let \(E_U\) be the measurable
set of lists for which the support of \(p_x\) is exactly \(U\).
Only sets of positive \(\beta\)-measure will be used.
I spell out how to count on these sets. They may be included as
additional finite marks on the actual sites by approximating them
by cylinder sets in measure, then diagonalizing. Their joint limit
with the original lists is the indicated measurable marking.
For a fixed \(m\) I may choose \(m\) fresh indices so that on
each \(E_U\) where the conditional law is uniform the vector of
fresh symbols has law arbitrarily close to uniform on \(U^m\).
This follows by successively applying weak conditional convergence
against the finitely many events defined by the previous indices.
In all counts below take \(m\) fixed first and choose that accuracy
arbitrarily high, then take \(n\) large. Equivalently, take the
iterated limits in which the last fresh index tends to infinity
first. I may discard the \(o(n)\) exceptions where a required
coordinate is missing or falls outside the specified support.

Count ordered comparisons
\[
 (p,p',q,q')\qquad |p-p'|=|q-q'|>0
\]
with mass \(n^{-3}\). Every pair marginal is bounded by three
times independent site probability, since any three sites have at
most three completions. A rectangle of edges of two prescribed
positive masses supplies positive limiting comparison mass by
Cauchy--Schwarz over at most \(n-1\) true lengths. The two matches
are \(p\to q\) and \(p'\to q'\). For a specified determinant, use
the unique realizing motion and write \(k_g\) for the number of
its matches in the family being considered.
Two estimates will be used.
\begin{enumerate}
\item If the matches are divided into finitely many bins of
limiting masses at most \(b\) relative to \(n^2\), the limiting
mass of comparisons with both matches in the same bin and
\(k_g\le K\) is \(O_K(\sqrt b)\). Indeed use the two
representations and deletions of Lemma~\ref{lem:local}.
For a bin of \(N\) matches there are \(O(N^{3/2}+o(n)N)\)
two-rich points after deletion, each contributing at most \(K^2\)
comparisons. Sum over the bins.
\item For the family of matches from \(E_U\) to itself with the
uniform law just described, give each motion of count \(k_g\ge K\),
\(K\ge2\), weight \(k_g^2/n^3\). Write \(r_g(C)\) for its
source frequency in a word cell \(C\subset E_U\) of the \(m\)
fresh symbols. Then, in the stated limits, with \(q=|U|\),
\[
 \sum_g\frac{k_g^2}{n^3}\sum_C r_g(C)^2\le
 3q^{-m}+6/K .
\]
For distinct sampled matches fix the two sources and a first
target, and use the three-completion bound. For repetitions use
\(\sum_{k_g\ge2}k_g^2\le6n^3\). The estimate also holds for
targets. If at least \(\tau m\) coordinates fail to exhibit all
\(q\) symbols on the source side, the number of possible words is
at most \(q^m(1-1/q)^{\tau m}\). Cauchy--Schwarz shows that
the weight of such motions, after \(K\to\infty\), is at most
\(3(1-1/q)^{\tau m}\). The same holds on the target side.
\end{enumerate}
When using the second rule, first prove separately that motions
of each fixed bounded count have zero limiting comparison mass.
The rule can then be applied with any \(m\) and subsequently
\(K\to\infty\) to the same limiting family of comparisons.
To make this convention explicit, one may first extract limits
of the counts on the marked sets \(E_U\) for every integer
threshold and each determinant. Restricting to clean sites for
fixed fresh coordinates costs a vanishing comparison mass by pair
domination. Use for the second rule only clean matches,
whose two endpoints have the prescribed supports at all
chosen indices. If a count drops from above $2K$ to at most
$K$ on making this restriction, its remaining comparisons
are bounded by those lost. Thus bounded-count exclusion
persists in the iterated limit. The same holds for mixed
families by using the sum of their two counts.

\paragraph{A support on a coordinate line.}
Suppose a support \(U\) of size \(q\ge2\) lies on \(z'=r\).
There is a positive-measure support \(V\) containing a point off
that line by the marginal gap. For each \(y=(z_y,w_y)\in V\) the
function on the second coordinates of \(U\) is
\[
 f_y(t)=(r-z_y)(t-w_y).
\]
By \eqref{eq:res-row}, the images of a fixed full-support law on
\(U\) under these functions have a common distribution. One is
injective, hence all are, and \(V\) is disjoint from the line.
Fix \(y_0\in V\). The maps \(f_{y_0}^{-1}f_y\) are distinct affine
permutations preserving that law. They act transitively in the sense
that the images of any fixed site range over the whole support, by
the other independence in \eqref{eq:res-row}. The law on \(U\) is
therefore uniform. The finite group generated by the permutations
has a common fixed center \(t_0\), the mean of the support in the
field. It is outside the support by transitivity and \(q\ge2\).
These maps are scalings around \(t_0\), so the image of a single
point determines the map. It follows that \(|V|=q\), that every
law on \(V\) under consideration is uniform, and that
\[
 f_y(t)=d+(r-z_y)(t-t_0)
\]
for a common \(d\), with the \(z_y\) all distinct. This reasoning
applies to all conditional laws on the two supports.

Consider comparisons of edges from \(E_U\) to \(E_V\), with
matches within the respective sets. Use reversing motions. In each
fresh coordinate assign to the first match its ratio
\((t_p-t_0)/(t_q-t_0)\), and to the second match the ratio
\((r-z_{q'})/(r-z_{p'})\). These ratios agree on a comparison.
For \(m\) fresh coordinates every word bin has limiting mass
at most \(2q^{-m}\), since one endpoint word determines the other
in each family. The first counting rule, followed by \(m\to\infty\),
eliminates any fixed bound on the sum of the two match counts.
It also eliminates any fixed bound \(K\) on just one count.
Indeed when the other count exceeds \(M\ge2\) the product is at
most \(K/M\) times its square, at total cost at most \(6K/M\),
which tends to zero as \(M\to\infty\).

Apply the second rule to both match families. The cost in products
of counts on the exceptional motions tends to zero as \(m\to\infty\)
by Cauchy--Schwarz and the second-moment bound for the other family.
Choose \(\tau<1/4\). At some common fresh coordinate a remaining
motion exhibits both full supports on both sides of the respective
families. Its source projections both vary, by variation of
the second coordinate on $U$ and of the first on $V$.
Thus the graph condition holds. The reversed graph in \eqref{eq:res-maps} cannot take two distinct
points of \(U\) into \(U\). This contradicts the positive comparison
mass. Exchanging coordinates excludes the other coordinate lines.

\paragraph{Classification of the other supports.}
Fix a remaining nonsingleton support \(U\). With two copies of the
same law, condition \eqref{eq:res-row} expresses equality of the
row probabilities of each product value, a linear system with
integer coefficients. A strictly positive real probability solution
gives a strictly positive rational one by Gaussian elimination and
approximation in its affine solution space. With these rational
weights take the first moment of the product in the characteristic
zero field. If the weighted center is \((Z,W)\), the row identity
gives
\[
             (z'-Z)(w'-W)=d\qquad\text{on }U
\]
for some \(d\). I treat both possibilities for \(d\).

If \(d=0\), both coordinate lines through the center must be
occupied away from the center. The center is absent, since its
entire row is zero, and each line has probability \(1/2\) for every
original law by the common zero probability. Write \(A,B\) for
the sets of nonzero centered coordinates on the two axes. The
nonzero product values are \(-ab\) across the axes. The laws of
\(-aB\) for all \(a\in A\) agree, with \(B\) here equipped with
its conditional law, and the analogous statement holds for \(-bA\). In particular
\(|A|=|B|\) by comparing supports of the nonzero row laws.
For each fixed \(b\in B\), the points \((a/a_0)b\) with
\(a\in A\) exhaust \(B\), and these scalings preserve its law.
Both axes thus have uniform conditional laws. Each has size at
least two, since the original rational weighted center is zero
in centered coordinates. The conditional law on \(U\) is uniform.

Compare edges within \(E_U\). In each fresh coordinate, equality
of products forces the two matches to have the same change of axis
modulo two, by the zero versus nonzero test. Binning by \(m\)
axis-change bits has maximum limiting mass at most \(2^{-m}\).
The first rule eliminates bounded counts for either determinant.
The second rule then supplies simultaneous full source and target
supports at some coordinate for both realizing motions of all but
a vanishing comparison mass. Both graph conditions hold, since
both coordinate projections of the sources vary. Hence the
motions act on \(U\) by the two forms in \eqref{eq:res-maps}.
The first preserves both axes and the second swaps them. Indeed
each axis is the unique line parallel to itself containing more
than one symbol. The motions cannot agree even on one match, a
contradiction.

If \(d\ne0\), parametrize \(U\) by \((t,d/t)\) after translation.
The row probability of zero is the probability of the row symbol,
so the original law is uniform. Let \(q=|U|\ge3\) for now.
Equality of products says that the two ratios of segment endpoints
agree or are reciprocal, by the formula \(d(2-t/s-s/t)\).
For each of \(m\) fresh coordinates independently choose with
probability \(1/2\) to bin a match \(p\to q_1\) by
\(t_{q_1}/t_p\) or by \(t_{q_1}t_p\). At least one choice makes
the bins of the two matches agree, and both do when the first edge
has identical endpoint symbols. The largest limiting word-bin
mass is at most \(q^{-m}\). For any fixed \(\zeta>0\), all but
a vanishing comparison mass as \(m\to\infty\) have identical
endpoint symbols on the first edge in at least \((1/q-\zeta)m\)
coordinates, by pair domination and the independent uniform
word law. Every such comparison is retained in expectation with
probability at least \(2^{-(1-1/q+\zeta)m}\). The first counting
rule bounds the mass for either determinant with bounded count by
\[
 O_K\big((2^{1-1/q+\zeta}/\sqrt q)^m\big)+o_{m\to\infty}(1).
\]
The base is less than one for sufficiently small \(\zeta\), since
\(2^{2/3}<\sqrt3\) and \(2^{1-1/q}<2\) for \(q\ge4\).
Thus both counts escape every fixed bound.

Apply the second counting rule simultaneously to the two motions,
with \(\tau>0\) so small that \(1-4\tau>2/q\). At all but at
most \(4\tau m\) coordinates, apart from a vanishing comparison
mass, both have full source and target supports. The graph conditions hold as above. Both forms in \eqref{eq:res-maps} preserving
this support must preserve its center. Indeed any three points of
a nonzero product level are noncollinear, and subtraction of two
product equations with distinct centers gives a line. Consequently
the two motions act on the parameters by \(t\mapsto u t\) and
\(t\mapsto v/t\) with nonzero scalars. Since they agree on both
matches, the two source parameters have equal squares. For two
independent uniform symbols this has probability at most \(2/q\).
Pair domination and independence across the chosen word coordinates
exclude a frequency of at least \(1-4\tau\) as \(m\to\infty\).
Again the positive comparison mass gives a contradiction.

\paragraph{The binary case and the full multiplicity pattern.}
Only singleton and two-point supports remain. The latter have
uniform weights and displacement of nonzero product. Call their
lists active, and let their total probability be \(a>0\), which
is positive by the conditional variance already proved. On each
active support write the two symbols as \(c\pm u\), with
\(Q(u)\ne0\). On singleton supports take \(u=0\). Use the form
\[
             L(u,v)=u_1v_2+u_2v_1 .
\]
By \eqref{eq:res-row}, the table for two supports with independent
signs \(s,t\) has the form
\[
             C-st L(u,v).
\]
Indeed the two linear terms in the signs must vanish by equality
of row and column means in the field. Call an edge visible when
\(L(u,v)\ne0\). In particular both endpoints are active.
The ordered probability of a visible edge is at least \(a^2/2\).
Among the nonisotropic displacement directions each direction has
one orthogonal direction, different from itself. Group orthogonal
directions in pairs of masses \(b,c\), allowing zero mass for
a missing partner. Their contribution \(2bc\) to invisible active
pairs is at most \((b+c)^2/2\), and sum over the groups.

Take the limiting measures of ordered isosceles triples of distinct
sites with mass \(n^{-2}\) and of ordered comparisons with mass
\(n^{-3}\), including the support marks. For the first measure
every pair marginal is dominated by twice independent probability
by the pinned degree and the perpendicular-bisector bounds. For
the second use the pair bound above. Take a further weak limit of
the fresh symbols as \(j\to\infty\) in each measure. Conditionally
on all original lists, any pair has the independent symbol law
by the list argument. The two compared edge products agree almost
surely, by their equality at each fixed coordinate.
Consequently in a comparison either both edges are visible or
neither is, since exactly the visible conditional product laws have
two values. In an isosceles triple neither leg can be visible.
Otherwise both two-element sets of values coincide, and equality
of products forces the signs on the two leaves to have a fixed
product, contradicting their conditional pair independence.

At the finite stages classify edges by their support marks and
let \(e_d,f_d\) be the numbers of unordered visible and invisible
edges of each true distance \(d\). The preceding conclusions give
\[
 \sum_d e_d f_d=o(n^3),\qquad
 \sum_d (2e_d-an)_+=o(n^2).
\]
For the second bound count the excess over degree one on active
vertices by isosceles triples with visible legs, using that the
active count is \(an+o(n)\). Fix \(\xi>0\). Distances with
\(e_d<\xi n\) contribute at most \(\xi n^2\) visible edges.
Among the others there are only \(o(n)\) distances with
\(f_d>\xi n\) or \(2e_d>(a+\xi)n\). Every remaining distance has
total multiplicity at most \((a/2+2\xi)n\). Since the total
multiplicities are distinct positive integers, I obtain
\[
 \frac{a^2}4\le \liminf\frac{\sum_d e_d}{n^2}
 \le \limsup\frac{\sum_d e_d}{n^2}
 \le \xi+\frac12(a/2+2\xi)^2 .
\]
Letting \(\xi\downarrow0\) contradicts \(a>0\).
\end{proof}

\section{Two scalar estimates}

\begin{lemma}\label{lem:seprank}
Let \(n\) be sufficiently large, \(L(n)^{-1/8}\le\beta<1\),
and let \(A,B\) be disjoint sets in a planar crescent with
\(|A|,|B|\ge\beta n\). Give their sites marks \(U_i\) in any
abelian group. Suppose \(U_i-U_j\) depends only on the true label
for \(i\in A,\ j\in B\). Then the marks on \(A\cup B\)
take at most \(C\beta^{-10}(\log n)^2\) distinct values for an
absolute \(C\). \end{lemma}

\begin{proof}
Write \(E_A,E_B\) for the two sets of distinct marks, with sizes
\(m_A,m_B\) and frequency functions \(p(x),q(y)\), using uniform
probabilities on the respective populations. For a difference
\(z\in E_A-E_B\), let \(\pi(z)\) be the number of true labels
on cross edges giving this difference, divided by \(n\).
Thus \(\sum_z\pi(z)\le1\). For every \(x\in E_A,\ y\in E_B\)
I have
\[
            \pi(x-y)\ge (\beta/3)\max\{p(x),q(y)\}
\]
by pinning a site of each mark in turn and using the degree bound
of three. Summing over the opposite marks yields
\[
        \max_x p(x)\le \frac{3}{\beta m_B},\qquad
        \max_y q(y)\le \frac{3}{\beta m_A}.
\]
In particular \(m=\max(m_A,m_B)\le(3/\beta)\min(m_A,m_B)\).

On each of the two disjoint families of matches
\(A\times A\), \(B\times B\), bin a match \(i\mapsto i'\)
by \(U_{i'}-U_i\), using the same bins for both families.
Each bin has \(O(n^2/(\beta^2m))\) matches, by fixing the source.
Any comparison of two edges from \(A\) to \(B\) uses two matches
in one bin by the hypothesis. There are at least \(\beta^4 n^3\)
such comparisons by Cauchy--Schwarz over the true labels.
By \eqref{eq:residuebin},
\[
       \beta^4\ll (\beta\sqrt m)^{-1}\log n+L(n)^{-1}.
\]
Since \(\beta^4\ge L(n)^{-1/2}\), this proves the bound on \(m\).

\end{proof}

For scalar agreement I require that for each mark the
difference on a pair is determined up to sign by its true length,
namely
\begin{equation}\label{eq:scalaralign}
 |x-y|=|x'-y'|>0
 \quad\Longrightarrow\quad
 f_j(x)-f_j(y)=\pm(f_j(x')-f_j(y'))
 \qquad(x,y,x',y'\in S).
\end{equation}
\subsection{Weighted agreement with no bound on the number of symbols}

Here a cover at each fixed precision is possible without a bound on
the separate alphabets. The target groups in the next theorem
are arbitrary abelian groups, including groups of small exponent.

\begin{theorem}\label{thm:scalarweighted}
Fix \(C\ge1\) and \(0<\epsilon<1/2\).
Let \(P\) have \(n\to\infty\) sites in general position and
\(D(P)\le Cn\), and let \(S\subseteq P\) satisfy
\[
       l=\log(n/|S|)+\log\log n=o(F(n)).
\]
Let \(f_j\) be any finite family of maps on \(S\) into abelian
groups satisfying \eqref{eq:scalaralign}.
Give the tests arbitrary nonnegative weights \(p_j\) of sum one.
Outside at most \(\epsilon |S|\) sites, the vectors of symbols
\((f_j)_j\) are covered by
\[
                  \exp(O_{C,\epsilon}(l))
                     =(n\log n/|S|)^{O_{C,\epsilon}(1)}
\]
balls of radius \(\epsilon\) for the weighted Hamming distance
\[
            d(x,y)=\sum_j p_j{\bf1}_{\{f_j(x)\ne f_j(y)\}} .
\]
The centers may be taken at sites. The bound is independent of
the number of tests and their alphabet sizes.
\end{theorem}

\begin{proof}
It suffices to find one ball containing at least
\(n\exp(-O_{C,\epsilon}(l))\) sites. Apply this repeatedly on
the remainder while it contains at least \(\epsilon |S|\) sites,
since \(l\) then changes by at most \(\log(1/\epsilon)\). All
estimates below are uniform for the indicated range, so this
gives the asserted cover.

\medskip
\noindent\textbf{Entropy of short lists.}
For a uniform site \(X\) in \(S\) and any list of \(m=O(l)\)
coordinates, with repetitions allowed, write \(W\) for its
word of original symbols \(f_j(X)\). I claim
\begin{equation}\label{eq:shortlist}
                H(W)\le C_0(m+l)
\end{equation}
for an absolute \(C_0\) and sufficiently large \(n\).
The size threshold may depend on \(C\) and the constant in
\(m=O(l)\). Here \(H(W)\) denotes Shannon entropy in nats.

Indeed, on any subset \(R\subseteq S\) of size \(\rho n\ge2\)
let \(bn\) be its largest word fiber. For each position of
the list choose an independent uniform sign \(s_j\), and bin
matches \(x\mapsto x'\) within \(R\) by the list of values
\(f_j(x)-s_j f_j(x')\). The largest bin has size at most
\(\rho b n^2\). Every comparison within \(R\) has probability
at least \(2^{-m}\) of putting its two matches in the same bin.
Applying \eqref{eq:residuebin} in its summed form with the actual family size, and averaging over signs, gives by Cauchy--Schwarz over the true labels
\[
        2^{-m}\rho^4\ll_C
               \rho^{5/2}\sqrt b\log n+1/L(n).
\]
Take \(R\) to consist of the word fibers of size at most
\(n\exp(-100(m+l))\). The displayed bound implies
\(\rho\le e^{-4l}\) for sufficiently large \(n\), since
\(m+l=o(F(n))\). This also holds if \(|R|<2\).
Its mass in \(S\) is at most \(e^{-3l}\), and there are
at most \(\exp(100(m+l))\) other words. The entropy bound follows
by first recording membership in \(R\), since \(e^{-3l}\log n=o(1)\).

\medskip
\noindent\textbf{A strict entropy inequality away from balanced binary laws.}
Write \(G(q)=1-\sum_iq_i^2\) and
\(H_T(q)=\sum_{q_i>0}q_i\min\{T,\log(1/q_i)\}\) for a discrete law
\(q\). Denote binary entropy in nats by
\(h_2(t)=-t\log t-(1-t)\log(1-t)\).
Fix a small absolute \(0<\delta<1/100\) with \(h_2(4\delta)<1/10\).
Call a law binary for this proof when it has two atoms of masses
at least \(2/5\) each carrying together at least \(1-\delta\).
There are absolute constants \(T\ge5\) and \(c>0\) such that
\begin{equation}\label{eq:strictentropy}
\begin{cases}
 H_T(q)\ge 1/2,&q\text{ binary},\\
 H_T(q)\ge(2\log 2+c)G(q),&q\text{ otherwise}.
\end{cases}
\end{equation}
The first bound follows since the largest mass is at most \(3/5\).
For the second, first use the full entropy \(H(q)\). Splitting
an atom of mass \(a\) in proportions \(t,1-t\) increases entropy by
\(a h_2(t)\) and increases \(G\) by \(2a^2t(1-t)\).
One has \(h_2(t)\ge4(\log2)t(1-t)\), strictly for
\(0<t<1\) except at \(1/2\). For example, in the expansion
\[
 h_2((1+x)/2)=\log2-\sum_{k\ge1}\frac{x^{2k}}{2k(2k-1)}
\]
the coefficients of the sum add up to \(\log 2\).
This proves \(H(q)\ge 2(\log2)G(q)\), with equality only for
a point mass or a uniform two-point law. For countable support,
split off the atoms in succession and take a limit, retaining
any strict excess from a finite step.

If the largest mass is \(1-t\ge9/10\), then already
\(H_T(q)\ge (9/10+\log10)t\) and \(G(q)\le2t\).
For largest mass at most \(9/10\), failure of the uniform strict
bound would yield nonbinary laws with \(T\to\infty\), bounded
truncated entropy and ratio \(H_T/G\) tending to a value at most
\(2\log2\). In decreasing order of masses these laws are tight,
since after the first \(k\) terms the mass is at most
\(H_T/\min(T,\log(k+1))\). Take a subsequential limit.
Then \(G\) converges and entropy of the limit is at most the
lower limit of the truncated entropies by finite partial sums.
This forces the uniform binary law, which would make the original
laws binary in the stated sense eventually. This proves
\eqref{eq:strictentropy}.

\medskip
\noindent\textbf{Selecting a history.}
Put \(c_*=\min(c/2,1/10)\).
Choose \(0<\eta<1/100\) so small that
\[
         (1+\log2)\eta+h_2(4\eta)<c_*\epsilon/8.
\]
The constants below may depend on these choices. Let
\(R_0\) be a large positive integer and \(\xi>0\) a small constant,
to be specified. Draw test indices independently with probabilities
\(p_j\). For a prefix of length \(k\) write \(W_k\) for the
word of \(X\) on this prefix, and put
\[
              a_k=\mathbb E H(f_j(X)\mid W_k)
\]
using an independent fresh index \(j\). Entropies are calculated
for fixed indices before averaging. The \(a_k\) are nonincreasing,
and \(\sum_{i<k}a_i=\mathbb E H(W_k)\). In particular
\(a_{\lceil l\rceil}\le 2C_0\) by \eqref{eq:shortlist}. There are
integers \(k=O_{R_0,\xi}(l)\), \(m=R_0 k\), with \(k\ge l\), such that
\[
                          a_k-a_{k+m}\le \xi .
\]
Indeed, take the consecutive intervals with endpoints
\(\lceil l\rceil(1+R_0)^j\), for \(0\le j\le\lceil 2C_0/\xi\rceil+1\).

Condition on a history value, namely a word of \(X\) in the first
\(k\) tests, and take \(m\) more independent tests. Write \(S_0\)
for the class of sites with that initial word, \(P_0\) for the
law on the next \(m\) symbols of a uniform site in \(S_0\),
\(q_i\) for its marginals, and \(\Pi=\prod_{i=1}^m q_i\).
The mean relative entropy, over the tests and the initial word,
satisfies
\[
         \mathbb E D_{\rm KL}(P_0\Vert \Pi)
        =m a_k-\sum_{i=k}^{k+m-1}a_i\le \xi m .
\]
Moreover \(\mathbb E\log(n/|S_0|)\le (2C_0+1)k\) by
\eqref{eq:shortlist}.

Put \(C_2=10(2C_0+1)\). Suppose no ball of radius \(\epsilon\)
has at least \(n\exp(-2C_2 k)\) sites of \(S\), since finding
one such ball suffices. With probability at least
\(9/10\) the initial word gives \(\rho=|S_0|/n\ge e^{-C_2 k}\).
For such a word, two independent sites of \(S_0\) have mean
distance \(d\) at least \(\epsilon(1-e^{-C_2 k})\).
Consequently the independent new tests give
\(\sum_i G(q_i)\ge m\epsilon/2\) with probability tending to one
by the variance bound for bounded independent variables.
I may therefore fix indices and a word such that
\begin{equation}\label{eq:plateau}
   \rho\ge e^{-C_2 k},\qquad
   \sum_iG(q_i)\ge m\epsilon/2,\qquad
   D_{\rm KL}(P_0\Vert\Pi)\le 10\xi m.
\end{equation}

\medskip
\noindent\textbf{Typical words.}
Split the positions into the binary positions \(\mathcal B\)
of \eqref{eq:strictentropy} and the remaining positions \(\mathcal J\).
Write
\[
 b=|\mathcal B|,\qquad
 G_*=\sum_{i\in\mathcal J}G(q_i),\qquad
 H_*=\sum_i H_T(\widetilde q_i).
\]
Here for each binary position give the two indicated symbols codes
\(0,1\) and all other symbols, called exceptions, code zero.
Replace the symbols there by these codes and keep the remaining
positions unchanged. The notation \(\widetilde q_i,\widetilde P_0,
\widetilde\Pi\) denotes the resulting marginals and word laws.
On the binary positions \(H_T(\widetilde q_i)\ge1/2\), as both
codes have mass at least \(2/5\).
I may restrict \(S_0\) to a set \(R\)
of size at least \(0.95|S_0|\) on which the following hold.
\begin{enumerate}
\item Every coded word \(w\) used on \(R\) has
\(\widetilde P_0(w)\le\exp(-H_*+2\eta m)\).
\item Each word has at most \(\delta b+\eta m\) binary exceptions.
\item At least \(0.8|S_0|^2\) ordered pairs within \(R\)
have at most \(G_*+\eta m\) disagreements on \(\mathcal J\).
\end{enumerate}

To verify this, under \(\widetilde\Pi\) the sum of the truncated quantities
\(\min(T,-\log \widetilde q_i(w_i))\) has mean \(H_*\). The chance of falling
below this by \(\eta m\) is at most \(\exp(-2\eta^2m/T^2)\)
by Hoeffding's inequality. The event
\(\widetilde P_0(w)>\exp(\eta m)\widetilde\Pi(w)\) has \(\widetilde\Pi\)-probability at most
\(\exp(-\eta m)\). Avoiding both events gives the first bound.
The exceptional events for the second and third conditions have
probabilities at most \(\exp(-2\eta^2m)\) under \(\Pi\) and
\(\Pi\otimes\Pi\), respectively, by the same concentration inequality.
For any two laws \(P,Q\) an event of \(Q\)-probability at most
\(e^{-am}\) has \(P\)-probability at most
\((D_{\rm KL}(P\Vert Q)+\log 2)/(am)\), by the two-set entropy bound.
Apply this with \(P=\widetilde P_0,P_0\) or \(P_0\otimes P_0\)
and the corresponding product laws, using \eqref{eq:plateau},
data processing and additivity for products.
For \(\xi\) sufficiently small in terms of \(\eta,T\), all four
events have respective probabilities below \(1/100\) for large \(n\).
Deleting sites in the first three exceptional events gives the
assertions.

\medskip
\noindent\textbf{Counting comparisons.}
Take comparisons of two ordered pairs of distinct sites as in
the third condition. Their number is \(\gg_C\rho^4 n^3\) by
Cauchy--Schwarz. On the positions of \(\mathcal J\) choose
independent random signs \(s_i\) and bin matches by the values
\(f_i(x)-s_i f_i(x')\), indexing these assignments by their
positions in the list. On \(\mathcal B\) include in the bin index the sums modulo two of the two codes
at each such position.
Each comparison has probability at least \(2^{-G_*-\eta m}\)
of agreement of its two match bins on \(\mathcal J\).
In fact a sign costs a factor two only if the original difference
is nonzero. On \(\mathcal B\) the bins agree apart from at most
\(4\delta b+4\eta m\) positions, since equality of the original
symbols on an edge is determined by the distance.

Writing \(E_*=b h_2(4\delta)+m h_2(4\eta)\), the number of possible
partner bins for each bin is at most \(\exp(E_*)\).
Indeed, if \(b>0\) and \(4\delta+4\eta m/b\le1/2\), the logarithm of the
number is at most \(b h_2(4\delta+4\eta m/b)\le E_*\), since
\(h_2(s+t)\le h_2(s)+h_2(t)\) for \(s,t\ge0\), \(s+t\le1\),
and \(h_2(u)/u\) is decreasing. If that condition fails, replace
\(4\eta m\) by the smallest nonnegative real number making it an
equality and use the trivial bound \(2^b\). The case \(b=0\)
is immediate.

For a fixed first site, the bin determines the coded word of the
other site. Thus the largest bin size is at most
\(\rho^2 n^2\exp(-H_*+2\eta m)\).
After one global deletion as in Proposition~\ref{prop:restricted},
sum its estimate over unions of two partner bins. The sum of
their sizes is \(O(\rho^2n^2\exp(E_*))\). Averaging over the
random signs gives
\[
      2^{-G_*-\eta m}\rho^4
        \ll_C \exp(E_*)\left(\rho^3\exp(-H_*/2+\eta m)\log n
                                +1/L(n)\right).
\]
As \(k,m=o(F(n))\), the term involving \(1/L(n)\) is negligible
relative to the left side. Taking logarithms gives
\[
 \tfrac12 H_*-(\log2)G_*-b h_2(4\delta)
 \le \log(1/\rho)+\log\log n+O_C(1)
                 +\big((1+\log2)\eta+h_2(4\eta)\big)m.
\]
The left side is at least \(c_*(G_*+b)\ge c_*\epsilon m/2\)
by \eqref{eq:strictentropy}, the binary entropy lower bound on
the coded positions and \eqref{eq:plateau}. On the right the
last term is at most \(c_*\epsilon m/8\) and the other terms
are at most \((C_2+1)k+O_C(1)\). This is impossible for
\(m=R_0k\) with \(R_0\) a sufficiently large constant depending
only on \(\epsilon\). All choices of constants are independent
of \(n\), as required.
\end{proof}

\section{Increasing the depth at many places}

\begin{lemma}\label{lem:pairrefine}
Fix $\xi\in(0,1/10)$. Suppose $A,B$ are disjoint populations
of sizes at least $\beta n$, where
$\ell=\log(1/\beta)+\log\log n=o(F(n))$. Use finitely many
nonarchimedean systems $v$ with the two normalized integral coordinates,
with a probability distribution on the list. Suppose in each
system $A,B$ have diameters at most $r_v=e^{-t_v}<1$ and
every cross difference is a unit in each coordinate. Suppose
also that
\[
      \nu_v(j)<t_v/8\qquad(1\le j\le J_\xi)
\]
for a sufficiently large constant $J_\xi$. Then in each of
$A,B$ there is a subset of size at least $n\exp(-C_\xi\ell)$
such that for every two of its sites their joint distance
is at most $r_v^{3/2}$ outside a set of systems of probability
at most $\xi$.
\end{lemma}
\begin{proof}
At each $v$ translate by one site of $A$ and divide the entries
by the two gaps from that site to one site of $B$. The gaps are
units, so all the radii and distances are unchanged and the
product still depends only on the original length. Write $Z_i,W_i$
for the new entries at this place and
\[
               X_i=Z_i+W_i,\qquad Y_i=Z_i-W_i .
\]
On $i\in A,j\in B$ the product is
$X_j-X_i-1$ modulo elements of absolute value at most $r_v^2$,
by expansion about the gap $(1,1)$. Hence the list of $X_i$ in
the product of the additive quotients at these radii has its
difference fixed by the true label on the cross rectangle.
By Lemma~\ref{lem:seprank} there are at most
$C\beta^{-10}(\log n)^2$ such lists.

Take a largest fiber $S$ on either side, so
$\log(n/|S|)+\log\log n=O(\ell)$. Inside $S$ I have
\[
      4 Q(Z_i-Z_j,W_i-W_j)
       =(X_i-X_j)^2-(Y_i-Y_j)^2
       \equiv -(Y_i-Y_j)^2 \pmod {|\cdot|_v\le r_v^4}.
\]
Consequently differences of the $Y$ entries are determined up
to sign modulo $|\cdot|_v\le r_v^2$, by factoring a difference
of squares. Apply Theorem~\ref{thm:scalarweighted} to the $Y$ entries
modulo $|\cdot|_v\le r_v^{7/4}$ with tolerance $\xi/2$.
One ball contains at least $n\exp(-C_\xi\ell)$ sites.
Each pair in it agrees after coarsening except with probability
at most $\xi$. On agreement, recover $Z,W$ by dividing
$X\pm Y$ by two. Because $\nu_v(2)<t_v/8$ this proves the claim.
\end{proof}

\begin{lemma}\label{lem:pairrefineapprox}
For every $0<\epsilon<1/10$ there are
$0<\rho<\epsilon$, $C_\epsilon,J_\epsilon$ such that the following
holds with the population sizes and systems of Lemma~\ref{lem:pairrefine}
and the small-integer condition through $J_\epsilon$. Replace
the exact diameter and separation hypotheses on $A,B$ by the
following probabilistic containment assumptions.
In every system there are two prescribed
balls of radii $r_v$ separated by a unit in each coordinate.
Each member of $A$ belongs to the first ball except with probability
at most $\rho$ over the systems, and likewise for $B$ and the second
ball. Then there exist subpopulations $A',B'$ of sizes at least
$n\exp(-C_\epsilon\ell)$ and new prescribed balls in the two old
balls of radii $r_v^{3/2}$ giving the same assertion with error
$\epsilon$ in place of $\rho$.
\end{lemma}
\begin{proof}
Draw $k=\lceil D\ell\rceil$ independent systems according to the
given distribution, with $D$ a sufficiently large constant depending
only on $\epsilon$. Keep those sites $A_*,B_*$ belonging to the
correct ball in every draw. I have
\[
   \mathbb E\frac{|A_*||B_*|}{n^2}
      \ge\beta^2(1-2\rho)^k\ge e^{-3\ell}
\]
by choosing $\rho$ sufficiently small in terms of $D$. Thus with
probability at least $e^{-4\ell}$ both sizes are at least
$n e^{-4\ell}$ for all sufficiently large $n$.

Call a pair far if its distance exceeds $r_v^{3/2}$ on more
than $\epsilon/2$ of the original distribution. The expected number
of far pairs for which the sample fraction of such events is at
most $\epsilon/4$ is at most $n^2\exp(-c\epsilon^2 k)$ by the
binomial tail bound. By Lemma~\ref{lem:pairrefine} applied to
the sampled list on the preceding size event at tolerance
$\epsilon/4$, one may find a subset on each side with at least
$n\exp(-C_*\ell)$ members and all sampled pair fractions at most
$\epsilon/4$. Here $C_*$ depends only on $\epsilon$, independently
of $D$. Increase $D$ so that with failure probability less than
$e^{-4\ell}$ the number of exceptional far pairs above is less
than $n^2\exp(-2C_*\ell)/10$, using Markov's inequality. The
choices are consistent by taking $\rho$ after $D$.

Fix a sample meeting both requirements. Within each selected
subset a representative has at least half that subset as nonfar
partners. Use these partners as the new subpopulation. In every
system where the representative is in its old ball use it as
the new center, and otherwise take any center in that old ball.
The exceptional probability per retained site is at most
$\rho+\epsilon/2\le\epsilon$ after decreasing $\rho$.
The ultrametric inequality gives the required nesting.
\end{proof}

\section{Comparison of simultaneous depth with the rotation heights}
\label{sec:deepcriterion}

Write $B=\mathbb E_{I\in\mathcal I}h(\lambda_I)$ for the mean
over ordered isosceles triangles. Thus $B\to\infty$ by
Theorem~\ref{thm:analyticangle}. I give a sufficient condition
for the weighted depth of a list of places to be negligible
even on this scale. The places, depths and site partitions
may vary with the configuration.

\begin{theorem}\label{thm:deepcriterion}
Along a sequence of growing planar crescents take a finite
set of nonarchimedean places of a number field of definition.
Use separate diameter-one normalizations of $Z,W$ at every
place, and suppose that each individual coordinate residue
has mass at most $1-\eta$ for some fixed $\eta>0$.
Take arbitrary depths $t_v>0$ and define
\[
 S=\sum_v w_v t_v,\qquad
 d(x,y)=\frac1S\sum_v w_v t_v\,
    {\bf1}_{\{l_v(x,y)<t_v\}},
\]
omitting empty lists. Suppose for every fixed $\epsilon>0$
that, outside at most $\epsilon n$ sites, the sites can be
partitioned into $\exp(o(F(n)))$ cells of $d$-diameter at
most $\epsilon$. Then
\[
                              S=o(B).
\]
The same conclusion holds with $B$ replaced by any $B_0$
such that $h(\lambda_I)>B_0$ on at most $c_\eta n^2$
ordered triangles, for a sufficiently small fixed $c_\eta>0$.
\end{theorem}

\begin{proof}
It suffices to prove the last statement. Indeed
$|\mathcal I|\le 2n^2$ by the bound of two apices per base,
so a constant multiple of $B$ works by Markov's inequality.
Also $B_0\to\infty$ by Theorem~\ref{thm:analyticangle}
and the lower bound $|\mathcal I|\gg n^2$.
Suppose on a subsequence that $S\gg B_0$.
For any fixed $J\ge2$, places violating
$\nu_v(j)<t_v/8$ for some $1\le j\le J$ have total weight
$w_vt_v$ at most $8\sum_{j\le J}\log j$, by the product
formula. I may remove them and keep the notation $S,d$,
since the loss is $o(S)$ and distances $d$ can increase by a
factor of at most $1+o(1)$. I will choose $J$ sufficiently
large in terms of a fixed number of refinement steps.

\medskip
\noindent\textbf{Selecting two populations.}
Give each remaining place probability $w_vt_v/S$.
By \eqref{eq:graphactive} the mean probability over independent
uniform sites $x,y$ that the two coordinate differences are
both units is at least $\eta^2$. Choose a partition as in the
hypothesis for $\epsilon$ sufficiently small. If it has $M$
cells discard also those of size below $\epsilon n/M$.
For a retained site replace it by one representative in its
cell. This changes its two residues with probability at most
$\epsilon$. The total mass discarded is at most $2\epsilon$,
so there are two retained cells whose representatives differ
by units in both coordinates on a set of places $\mathcal V$
of probability at least $\eta^2/2$. These cells are distinct.
Condition on $\mathcal V$ and put $S'=\sum_{v\in\mathcal V}w_vt_v$.

Given an arbitrary fixed integer $k\ge1$, put $D=(3/2)^k$.
For any sufficiently small fixed $\rho>0$ I may obtain
two populations $A_1,A_2$ of sizes $\ge\beta n$,
$\log(1/\beta)=o(F(n))$, and two prescribed balls at every
$v\in\mathcal V$, separated by units in both coordinates,
of depth $D t_v$. Each member of $A_i$ belongs to the $i$-th
ball except with conditional probability at most $\rho$.
Indeed initially, with depth $t_v$ and the representatives
as centers, the error is at most $2\epsilon/\eta^2$.
Apply Lemma~\ref{lem:pairrefineapprox} successively $k$ times,
choosing the required tolerances backwards from $\rho$,
then taking $J$ large enough and $\epsilon$ small enough.
The initial cell sizes are at least $\epsilon n/M$, and
the logarithmic losses remain $o(F(n))$ after any fixed
number of applications.

\medskip
\noindent\textbf{Sampling and pinning the entire configuration.}
Fix a small constant $\alpha>0$ depending only on $\eta$,
whose choice is specified below. Write
$\ell=\log(1/\beta)+\log\log n$.
Draw $m=\lceil R\ell\rceil$ independent places under the
conditional law, with $R$ a large constant depending only
on $\alpha$. In each $A_i$ keep the sites in the prescribed
ball on every draw, giving $A_i^*$. With probability at least
$e^{-4\ell}$ both retained sizes are at least $n e^{-4\ell}$.
Indeed the expected product of their sizes divided by $n^2$
is at least $\beta^2(1-2\rho)^m\ge e^{-3\ell}$ for $\rho$
sufficiently small in terms of $R$.

On this size event normalize both coordinates separately at
each sampled place using a site of $A_1^*$ for the origin
and a site of $A_2^*$ for $(1,1)$. Both divisors are units.
At each draw use the additive quotient by elements of order
at least $D t_v$. For every site $x$ of the entire
configuration record the list of classes of $Q(Z_x,W_x)$
on all the draws. This list is realized by every true
length from $x$ to $A_1^*$, using the list of the corresponding
normalized products. This follows from integrality and
membership of $A_1^*$ in the same ball as the origin.
There are at least $(|A_1^*|-1)/3$ such positive lengths,
and different lists give disjoint families of lengths.
Thus there are at most $4e^{4\ell}$ different lists.
The same argument using $A_2^*$ bounds the number of
lists of $Q(Z_x-1,W_x-1)$. Subtraction now partitions
all sites into at most $16e^{8\ell}$ classes in which
the list of $X_x=Z_x+W_x$ is constant in the quotients.

Inside each such class put $Y_x=Z_x-W_x$. For two edges
of the same true length, the identity
\[
      4 Q(Z_x-Z_y,W_x-W_y)
        =(X_x-X_y)^2-(Y_x-Y_y)^2
\]
shows that the two squared $Y$-differences agree modulo
order $2D t_v$. Factoring gives agreement up to sign
of the $Y$-differences modulo order $D t_v$.
Discard classes of size less than $n e^{-10\ell}$, losing
$o(n)$ sites. Apply Theorem~\ref{thm:scalarweighted}
in every remaining class to the $Y$-lists with the
empirical distribution of the $m$ draws and tolerance
$\alpha/2$. After omitting at most $\alpha n$ sites in
all, for large $n$, this gives a partition into at most
$e^{C_\alpha\ell}$ cells, with $C_\alpha$ independent of
$R,k,\rho$. Within each cell any two sites agree in their
$Y$-lists except on a fraction at most $\alpha$ of draws.
Since $\nu_v(2)<t_v/8$, recovery from $X,Y$ shows that
they satisfy $l_v(x,y)\ge D t_v/2$ on the remaining draws.

Call an ordered site pair far if $l_v(x,y)<D t_v/2$
has conditional probability greater than $2\alpha$ on
$\mathcal V$. The expected number of far pairs for which
this event occurs in at most an $\alpha$ fraction of draws
is at most $n^2 e^{-2\alpha^2 m}$ by Hoeffding's inequality.
Take $C_\alpha\ge1$. Choosing $R$ sufficiently large, then
$\rho$ sufficiently small, the size event above holds for
some draw on which at most $n^2 e^{-5 C_\alpha\ell}$ such
pairs occur, by Markov's inequality. Fix the resulting
partition. Thus far pairs inside cells are rare, with the
stated bound. The constants in these choices do not require
knowing $\beta$, since all estimates use $\ell$ as a common
scale and $\ell\to\infty$.

\medskip
\noindent\textbf{Two triangles with distinct rotations.}
At each place of $\mathcal V$, apply Theorem~\ref{thm:crossiso}
to the ordinary residues. Whether both coordinates differ
is determined by the product being a unit.
For some $b=b(\eta)>0$ at least $bn^2$ ordered isosceles
triangles have nonidentical joint residues among their vertices.
Averaging over the conditional law, at least $bn^2/2$
ordered triangles have this property on a set of probability
at least $b/4$, since $|\mathcal I|\le 2n^2$.
Take $c_\eta\le b/8$ and $\alpha<b/100$.
After removing those of height greater than $B_0$ and
those meeting the omitted sites, at least $bn^2/4$ triangles
remain. Here a site is in at most $6n$ ordered triangles.

Record the partition cells at the three positions of each
remaining triangle. By Cauchy--Schwarz at least
$(b/4)^2 n^4 e^{-3C_\alpha\ell}$ ordered pairs of triangles
have identical records. Among these, pairs with a far pair
of corresponding sites number at most
$3(6n)^2 n^2 e^{-5C_\alpha\ell}$.
Pairs with identical rotations number $O(n^4/L(n))$.
Indeed for a given rotation value, the rotations about
the different apices are distinct motions, so by
Lemma~\ref{lem:strong} at most $n/L(n)$ of them have at
least $n/L(n)$ matches. Thus a given value occurs on at
most $2n^2/L(n)$ triangles. As $\ell=o(F(n))$ I can
choose two triangles with the same record, distinct
rotations $\lambda,\lambda'$ and no far corresponding pair.

On a set of conditional probability at least $b/4-6\alpha
\ge b/8$ the first triangle has nonidentical residues,
and all corresponding sites agree to depth $D t_v/2$.
Use a coordinate with differing residues to represent the
rotation projectively by the two leg differences, as in the introduction. Both representing vectors have
maximum norm one at this place, and their determinant has
order at least $D t_v/2$. Thus
\[
   \frac{|\lambda-\lambda'|_v}
        {\max(1,|\lambda|_v)\max(1,|\lambda'|_v)}
             \le e^{-D t_v/2}.
\]
This ratio is unchanged under inversion, which handles
use of the second coordinate. Summing negative logarithms
and using the product formula, with loss at most $\log2$
at the archimedean places, yields
\[
       \frac{b D}{16}S'\le h(\lambda)+h(\lambda')+\log 2
                                    \le 2B_0+\log2 .
\]
Since $S'\ge\eta^2 S/2$ after discarding only $O_J(1)$
from the original $S$, letting $k$ tend to infinity after
taking the upper limit in $n$ contradicts $S\gg B_0$.
\end{proof}

\begin{corollary}\label{cor:fixedvanish}
For every fixed $\delta>0$ one has $A_\delta=o(B)$,
with the same strengthening to $B_0$ as in
Theorem~\ref{thm:deepcriterion}.
\end{corollary}
\begin{proof}
The archimedean contribution is $O_\delta(1)$ by
Theorem~\ref{thm:complexcompact}. Indeed a countersequence
of shrinking balls carrying positive mass would give a
limiting atom by considering each fixed neighborhood of a
limiting center. For $M$ as in Lemma~\ref{thm:logresidue}
the finite places failing \eqref{eq:smallrational} cost at
most $M\sum_{p\le M}\log p$, summing over primes by the
product formula. At the other finite places of positive
depth take the partitions of Lemma~\ref{thm:logresidue}
at depths $t_v\ge cT_v(\delta)$. Fix $\epsilon>0$.
By Theorem~\ref{thm:rescompact} a maximal subcollection of
the classes separated by $\epsilon^2 n/(4M)$ in symmetric
difference has bounded size. For each class pick a nearest
member of this subcollection. Partition the sites by their
membership vectors in all the members. At each place a
site's predicted memberships in its classes are correct
except on at most $\epsilon^2/4$ of the uniform site law,
by summing the symmetric differences. Under place probabilities
proportional to $w_vt_v$, outside at most $\epsilon n$ sites
each site has prediction errors on at most $\epsilon/2$ of
the place law by Markov's inequality. Two such sites in one
cell therefore have $d$-distance at most $\epsilon$.
Theorem~\ref{thm:deepcriterion} gives the claim.
\end{proof}

\subsection{Conditioning the chord comparison on site records}
\label{sec:historychord}

A second comparison allows residual uncertainty in the symbol
at a new place after a list of earlier tests. The loss depends
on its conditional entropy.

\begin{lemma}\label{lem:historychord}
Let $\eta>0$ be fixed. There exist constants $c,C>0$ depending
only on $\eta$ with the following property for sufficiently
large planar crescents. Use any finite list of distinct
nonarchimedean places of the common number field of
definition, with separate diameter-one normalizations and
ordinary coordinate residue masses at most $1-\eta$,
and any depths $t_v>0$. Write $M_v(x)$ for the joint class
at depth $t_v$ of the site $x$. Let $U(x)$ be any site mark
taking at most $\exp(c F(n))$ distinct values. With $X$ a
uniform site, put
\[
                       h_v=H(M_v(X)\mid U(X)).
\]
For every $B_0\ge1$ with at most $c n^2$ ordered isosceles
triangles having $h(\lambda_I)>B_0$, one has
\[
          \sum_{v:\ h_v\le c F(n)} w_v t_v e^{-C h_v}
                                      \le C B_0 .
\]
In particular a fixed multiple of $1+B$ suffices in place of
$B_0$. One may compute the $h_v$ under any other common site
law assigning each site probability at least $1/(Kn)$,
on allowing constants to depend on $K$ as well.
\end{lemma}

\begin{proof}
Let $I$ be uniform in $\mathcal I$, and record the three
$U$-values at its sites in order, calling the record $R$.
Conditionally on $R$ draw a second triangle $I'$ independently
with that record. At any specified $v$ call a triangle good
if its height is at most $B_0$ and its three joint ordinary
residues are not all identical. By Theorem~\ref{thm:crossiso}
at least $b n^2$ ordered triangles are good, with
$b=b(\eta)>0$ on taking $c$ small enough. Let $p$ be the
probability that $I$ is good, so $p\ge b/2$. Use $M$ for the
ordered triple of $M_v$-values. The entropy of $M$ conditional
on $R$ in the law restricted to good triangles is at most
$6h_v/b$. Indeed, in each position the conditional site law
gives probability at most $2/(bn)$ per site, by the pair
bound. Predict that site's mark from its own $U$-value using
the conditional probabilities under the uniform site law.
The expected negative log probability in the restricted law
is at most $2h_v/b$, and bounds the conditional entropy by
nonnegativity of relative entropy. Sum over the three positions.

Write $a_r=\Pr(R=r)$ and $q_{rm}$ for the conditional
probability of $(R,M)=(r,m)$ given goodness. The probability
that both triangles are good and agree in $M$ is
\[
 p^2\sum_{r,m}\frac{q_{rm}^2}{a_r}
  \ \ge\ p^2\exp\left(\sum_{r,m} q_{rm}
                     \log\frac{q_{rm}}{a_r}\right)
  \ \ge\ p^2 e^{-6h_v/b},
\]
with sums on the support of $q$. The first bound is Jensen's
inequality and the last uses the nonnegative relative entropy
of the restricted record law with respect to $(a_r)_r$.

The probability of identical rotations in the experiment
is $O_\eta(e^{3c F(n)}/L(n))$, since there are at most
$e^{3c F(n)}$ records and any rotation occurs at most
$2n^2/L(n)$ times by Lemma~\ref{lem:strong} as above.
Indeed for each fixed record bound the conditional coincidence
probability by the largest rotation count divided by the
record size, and average over the records. Since
$\log L(n)\gg F(n)$, for $h_v\le c F(n)$ this error is at
most $p^2 e^{-6h_v/b}/2$ by taking $c$ sufficiently small.

On the remaining event, correspondence of the three sites to
depth $t_v$ and ordinary residue disagreement in at least one
coordinate give projective chord at most $e^{-t_v}$ as in
Theorem~\ref{thm:deepcriterion}. For each realized pair of
triangles, summing $w_v t_v$ over places where this event
occurs costs at most $2B_0+\log 2$ by the product formula.
Taking expectations proves the bound. Under a change of site
law as in the statement, the same prediction argument gives
$6K h_v/b$ for the conditional entropy, proving the variant.
\end{proof}

\section{Rich transformations at finite ultrametric precision}
\label{sec:valuedinverse}

Let $\nu$ be a nonarchimedean real-valued order on a field $k$,
extended by $\nu(0)=+\infty$. Use the minimum of the coordinate
orders on vectors. Write $x\equiv_t y$ for $\nu(x-y)\ge t$
and $|B|_t$ for the number of classes of $B$ at this precision.
Use $Q(z,w)=zw$. Put $D_a=(a,a^{-1})$ acting by componentwise multiplication.
I give a finite estimate so there is no need to transfer a
cardinality estimate to an external quotient field.

\begin{theorem}\label{thm:valuedinverse}
Let $s>0$, $T\ge10^8s$, $K\ge2$, $m\ge K^C$ for a sufficiently
large absolute $C$. Suppose $U,V$ each consist of at most $m$
integral vectors of $k^2$, with $\nu(x-y)\le s$ for different
vectors in the same set. Suppose that at least $m^2/K$ pairs
$(x,y)\in U\times V$ satisfy, for some $d$ in a common set $D$,
\[
         \nu(Q(x-y))\le s,\qquad Q(x-y)\equiv_T d,
          \qquad |D|\le K\sqrt m .
\]
There are sets $Y\subset U$ and $A\subset k^\times$ satisfying
\[
  |Y|\ge m/K^C,\qquad |A|\ge\sqrt m/K^C,\qquad A=A^{-1},
\]
\[
     |\nu(a)|\le2s,\qquad
     \nu(a-a')<20s\quad(a,a'\in A,\ a\ne a'),
\]
and
\[
      |Y-Y|_{T/30}\le K^C m,\qquad
      |Y+D_aY|_{T/30}\le K^C m\quad(a\in A).
\]
Each coordinate of $Y$ takes any one value modulo $5s$
at most $K^C\sqrt m$ times. For each pin $c\in k^2$ the
level $Q(y-c)\equiv_{10s} r$ likewise contains at most
$K^C\sqrt m$ members $y$ of $Y$, uniformly in $r$.
\end{theorem}
\begin{proof}
Set $q=\sqrt m$, allowing factors $K^{O(1)}$ in the symbols
$\ll,\gg,\asymp$ throughout this proof. There are only boundedly many uses of these estimates, so each required fixed positive power of $m$ can be taken larger than the losses by increasing $C$.
Call the specified pairs edges. Keep in
$U_0$ the points having at least $m/(2K)$ neighbors in $V$,
in $V_0$ the points having at least $m/(4K)$ neighbors in
$U_0$, and in $U_1\subset U_0$ the points having at least
$m/(8K)$ neighbors in $V_0$. Each population has size $\gg m$.

\paragraph{Line and level bounds.}
Each of $U_0,V_0$ has $\ll q$ points in any tube
\[
           \nu(Az+Bw-C')\ge 5s,\qquad\min(\nu(A),\nu(B))=0.
\]
In fact, at each opposite pin $y$ and for each incident
value $d\in D$ there are at most two points satisfying
the tube test and $Q(x-y)\equiv_T d$. Solve for the
coordinate with unit coefficient in the tube condition, obtaining
it modulo $5s$ as an affine function of the other coordinate
$t$, with integral coefficients if the tube meets an integral
point. Three such points would give three parameters whose
pairwise differences have order at most $s$. Substitution
in the quadratic equation gives a polynomial of degree at
most two with each of these values of order at least $5s$.
Lagrange interpolation makes all coefficients have order at
least $3s$. Evaluating at the pin's free coordinate gives
$-d$, of order at most $s$, a contradiction. Counting edges
and using the lower degree bounds proves the tube estimate.
It applies also to every subset of $U_0,V_0$.

These populations likewise have $\ll q$ points in each set
\[
                  Q(x-c)\equiv_{10s} r
\]
with $c\in k^2,r\in k$ arbitrary. At each opposite pin $y$
except possibly one, $\nu(y-c)\le s$ by separation.
Subtracting the two quadratic conditions gives a linear
condition which, after normalization, has precision at least
$9s$. Thus again at most two points per incident $d$ are
possible. The exceptional pin contributes at most $m$ edges,
which is absorbed by the same count.

\paragraph{Reflections.}
Fix any $Y\subset U_1$ with $|Y|\gg m$. For each $u\in V_0$ group its neighbors in $Y$ according to
the product class. The total number of incident edges is
$\gg m^2$, and there are $\ll m q$ groups. Cauchy--Schwarz
gives $\gg m^4/(m q)$ pairs, of which at most $m^2$ are
diagonal. Thus there are $\gg q^5$ triples
$x,y\in Y$, $u\in V_0$, $x\ne y$, with both pairs to $u$
edges and both products in one class modulo $T$. For each
such pair $x,y$ the two coordinate gaps have orders at most
$2s$ and their orders differ by at most $s$. This follows
from
\[
 (x_Z-y_Z)(x_W-u_W)+(y_Z-u_Z)(x_W-y_W)\equiv_T 0,
\]
since the smaller gap order is at most $s$ and the two
pin factors have orders between $0$ and $s$.
Use the exact bisector $L=(\alpha,b)$ with equation
$z-\alpha w=b$ and reflection $s_L$, defined by
\[
 \alpha=-\frac{x_Z-y_Z}{x_W-y_W},\qquad
 b=\frac{Q(x)-Q(y)}{x_W-y_W},\qquad
 s_L(z,w)=(\alpha w+b,\alpha^{-1}(z-b)).
\]
This involution swaps $x,y$ and fixes $L$ pointwise. Then
$|\nu(\alpha)|\le s$, $\nu(b)\ge-s$ and
\[
                 u_Z-\alpha u_W-b\equiv_{T-2s}0.
\]
The tube estimate gives $\ll q$ eligible pins per pair.
Thus there are $\gg m^2$ ordered pairs having $\gg q$
eligible pins each.

Group the latter pairs by their line parameters modulo $T/2$.
For each class choose one representative line and keep its own
$\gg q$ pins. Two different representatives share at most one
pin. Indeed two common pins differ in the $W$-coordinate to
order at most $2s$ by separation and the line equations, so
subtraction gives equal slopes modulo $T-4s$ and then equal
intercepts to that precision. Consequently there are $\ll m$
classes. The representative reflection of a class sends each
of its assigned sources to the assigned target modulo $T/3$,
by the explicit formula for $s_L$ and the bounds on the
coefficients. Thus there are at most $m$ pairs per class by
target separation. Retain only classes having $\gg m$ assigned
pairs, keeping $\gg m$ classes.

Group these representatives once more by line parameters
modulo $20s$. In one new class all assigned pairs together
still number at most $m$. In fact the reflections agree on
integral inputs modulo $15s$ by their formulas, and no pair
was assigned twice. Hence one representative per new class
gives a family $S$ of $\asymp m$ lines separated modulo $20s$,
each with $\gg q$ pins at precision $T-2s$ and $\gg m$
matched sources in $Y$ for its reflection at precision $T/3$.

\paragraph{Products.}
For $\gg m^2$ ordered pairs $L,M$ in $S$, the two matched
source sets overlap in $\gg m$ points. I may discard pairs
with slopes equal modulo $20s$ at a cost of $\ll m q$.
Indeed lines of one such slope class cannot share even
one of their pins, since their intercepts would then also
agree modulo $20s$. For a remaining pair,
$g=s_Ls_M$ takes $\gg m$ points of $Y$ to points of $Y$
modulo $T/4$, using the two involutions and losing at most
$2s$ in precision in the composition. The matched targets
of the first application are distinct by source separation
and the bounds on the slopes. Write
\[
                  g(z,w)=(az+b',a^{-1}w+c').
\]
The formulas give $|\nu(a)|\le2s$,
$\min(\nu(b'),\nu(c'))\ge-4s$,
$\nu(1-a),\nu(1-a^{-1})\le21s$. Hence the unique fixed
point has order at least $-25s$. It is the intersection
of $L$ and $M$.

There are $\ll q$ representations of a product class modulo
$500s$ in parameters $(a,b',c')$. In fact the fixed points
in this class agree modulo $440s$, by division in
$(b'/(1-a),c'/(1-a^{-1}))$. Fix one such point $c$.
Every possible first line has $c_Z-\alpha c_W-b$
of order at least $430s$. Two distinct first lines cannot
share a pin $u$ with $\nu(u-c)\le s$. Otherwise the gap
$u_W-c_W$ has order at most $2s$ as before, and subtraction
of the equations at $u,c$ makes the two slopes and the
two intercepts equal modulo $20s$. There is at most one
pin with $\nu(u-c)>s$. Thus the number of first lines is
$\ll q$. For each first line, the relation $s_M=s_Lg$
determines the second line's parameters modulo $20s$, by
the formulas and slope bounds. Taking one product per class,
I obtain a family $G$ of $\gg q^3$ direct maps separated
modulo $500s$, each with $\gg m$ matches at precision $T/4$.

\paragraph{Upper bounds for maps.}
There are $\ll m$ members of $G$ with multiplier in any
one class modulo $8s$. Indeed prescribe one match $x\mapsto y$
in $Y$ modulo $T/4$. Among maps of the indicated class with
this match all images of any given integral source agree
modulo $4s$, by using differences from $x$. Thus any further
common matched source has the same matched target for both
maps. But agreement on two matches determines all parameters
modulo $500s$. To see this, subtract the matches using the
coordinate with gap order at most $s$ to solve for the
multiplier or its inverse, obtaining precision at least
$T/4-s$. Inverting loses at most $4s$, and the shifts
are obtained from one match. Distinct maps with the given
match and multiplier class consequently have disjoint remaining
matched source sets. There are $\ll1$ of them. Counting all
matches now proves the bound.

For fixed $u,v$ of order at least $-100s$,
\[
            \#\{g\in G:g(u)\equiv_{10^4s} v\}\ll q .
\]
Discard the at most one source $x$ with $\nu(x-u)>s$.
Each remaining source has $\ll q$ possible targets $y$ by
the level bound, since
$Q(y-v)\equiv_{10s}Q(x-u)$ by the order bounds and exact
preservation of $Q$ on differences. For fixed $x,y$ all
the multipliers lie in one class modulo $8s$ by subtracting
the equations at $x,u$, as in the preceding argument.
Thus $\ll1$ maps can use the prescribed match here as well.
Counting proves the assertion.

\paragraph{Conjugation and additive energy.}
Use the sets $B_g$ of matched sources at precision $T/4$ and
the injective assignment of their matched targets, writing
$g^*:B_g\to Y$ for this assignment. Two applications
of Cauchy--Schwarz show
that the mean size of
\[
       g_1^*(B_g\cap B_{g_1})\cap g_2^*(B_g\cap B_{g_2})
\]
over $g,g_1,g_2\in G$ is $\gg m$. Indeed the mean of $|B_g\cap B_{g_1}|$ is $\gg m$ by counting memberships in $Y$. For fixed $g$ the mean intersection of the two displayed images is at least the square of their mean size divided by $m$. Average in $g$. Pairs $g_1,g_2$ with
multipliers equal modulo $8s$ have probability $\ll 1/q$
by the first map bound. Fix a pair with multiplier gap order
less than $8s$ giving intersection size $\gg m$ for
$\gg q^3$ members $g$.

Put $h=g_1^{-1}g_2$. Its multiplier $a_*$ has
$|\nu(a_*)|\le4s$, and $1-a_*,1-a_*^{-1}$ both have
order at most $10s$. Its shifts have orders at least $-6s$,
so its fixed point $u$ has order at least $-16s$.
The conjugates $g h g^{-1}$ for the selected $g$ have
$\gg m$ matches at precision $T/10$. Indeed each common
target in the intersection corresponds to a point in
$B_g\cap B_{g_2}$ taken into $B_g\cap B_{g_1}$ modulo
$T/4-2s$ by $h$. Using $g^*$ on both sides loses at most
another $10s$ by the multiplier bounds. These conjugates
all have the same multiplier $a_*$. If their shifts agree
modulo $10^5s$, their fixed points $g(u)$ agree modulo
$10^4s$ and have order at least $-100s$. By the second
map bound there are therefore $\gg m$ different classes of
conjugates at precision $10^5s$. Choose one from each class.
There are $\ll m$ by counting one match, since the multiplier
is fixed.

As before, $\gg m^2$ pairs of these representatives have
$\gg m$ matched sources in common. Their quotients are
translations having $\gg m$ matches modulo $T/20$, with
each translation class arising from $\ll m$ pairs. Indeed
its shift is the difference of the two shifts, and specifying
one representative and the shift modulo $T/20$ determines
the other representative. I have proved that the additive
energy of the reduction of $Y$ modulo $T/20$ is $\gg m^3$.

Use this conclusion first with $Y=U_1$. Reduction is injective
on the sites by separation. By the polynomial
Balog--Szemer\'edi--Gowers theorem and the Pl\"unnecke--Ruzsa
inequalities \cite{TV} in the additive quotient, there exists
$Y\subset U_1$ with $|Y|\gg m$ and $|Y-Y|_{T/20}\ll m$.
Repeat the construction through the two map bounds for this
$Y$. I obtain $\gg q$ multipliers of members of $G$ in
different classes modulo $8s$. Their inverses are separated
modulo $12s$. At most two of the multipliers satisfy
$\nu(a-a^{-1})\ge20s$, since then
$\nu((a-1)(a+1))\ge18s$. Discard these, and choose a
subfamily of at least one third of the rest in which no
multiplier equals the inverse of another modulo $20s$.
This is possible by the degree bound two on the conflict
graph. Include the inverses to obtain $A$ as in the statement.

For $a\in A$, a translate of $D_aY$ meets $Y$ at $\gg m$
points modulo $T/30$, by the matches of a map or of its
inverse. Both $Y$ and $D_aY$ have difference sets of size
$\ll m$ in that quotient, since multiplication by $D_a$
loses at most $2s$ in precision from $T/20$. Ruzsa's triangle
inequality with the common set, and the Pl\"unnecke--Ruzsa
inequalities, give $|Y+D_aY|_{T/30}\ll m$. This proves the
theorem.
\end{proof}

\subsection{A ring argument at positive precision}
\label{sec:valuedring}

\begin{corollary}\label{cor:valuedring}
Suppose the hypotheses of Theorem~\ref{thm:valuedinverse}
hold along a sequence of normalized places over rational primes
with
\[
   \log m\to\infty,\qquad \log K=o(\log m),\qquad T/s\to\infty .
\]
Then
\[
             s=O(\log m),\qquad p\le m^{1/2+o(1)} .
\]
Here normalization means $\nu(p)=\log p$ above $p$.
\end{corollary}
\begin{proof}
Use $Y,A$ from Theorem~\ref{thm:valuedinverse}, and put $q=\sqrt m$.
The polynomial-factor convention still applies.
Let $\mathcal M_0$ consist of $D_a$ for $a\in A$, zero and
the identity. Use
\[
       C_j=4\cdot2^j,\qquad t_0=T/30,\qquad
       t_{j+1}=t_j-(C_j+2)s\qquad (0\le j<12).
\]
Thus $t_{12}\ge T/31$ eventually. To form $\mathcal M_{j+1}$ retain
all elements of $\mathcal M_j$ and adjoin sums, differences,
products, and also reciprocals of those elements having both
coordinate orders at most $(C_j+1)s$. These families are
invariant under swapping coordinates. For $M\in\mathcal M_j$,
\[
             \nu(M)\ge-C_js,\qquad |Y+MY|_{t_j}\ll m .
\]
The first inequality follows by induction. For the second,
use Ruzsa covering and the Pl\"unnecke--Ruzsa inequalities
in the additive quotient
at precision $t_j$. In more detail, at this precision $MY$
is covered by $\ll1$ translates of $Y-Y$. For a product
$MN$, multiply such a covering for $NY$ by $M$ and substitute
the covering for $MY$, using the fact that errors initially of
order at least $t_j$ then have order at least $t_{j+1}$.
Sums and differences use just the two coverings. For a reciprocal,
multiply the whole set $Y+MY$ by the inverse, again losing
at most $(C_j+1)s$ in precision. The base case uses
$|Y-Y|_{T/30}\ll m$ also for the identity operator.

I have $|\mathcal M_{12}|_{T/100}\ll m$.
For each operator the number of quadruples in $Y^4$ with
\[
                y_1+M y_2\equiv_{t_{12}}y_3+M y_4
\]
is $\gg m^3$ by Cauchy--Schwarz. Those with at least one
coordinate of $y_2-y_4$ of order at least $5s$ number
$\ll m^2q$ by the axis bound, since the other three sites
determine $y_3$ by separation. For every remaining quadruple
the operator is determined modulo $T/100$ by division.
Count over one representative per class to obtain the bound.

The key point is a gap between the orders of different
entries and the working precision. If $M\in\mathcal M_j$
satisfies $\nu(M)>s$, the translates $y+MY$, $y\in Y$,
are disjoint modulo $t_j$ by separation. Hence $|MY|_{t_j}\ll1$.
If any entry has order less than $t_j-5s$, its image on $Y$
alone has $\gg q$ classes modulo $t_j$, by the axis bound.
Thus both entries have order at least $t_j-5s$.
For $j\le11$ it follows that each individual coordinate
of $M$ has order either at most $(C_j+1)s$ or at least
$T/40$. Indeed if one has order above $(C_j+1)s$ and the
other has order at most $s$, multiply $M$ by its coordinate
swap. The resulting scalar operator has order greater than
$s$ and so at least $t_{j+1}-5s$. This proves the gap.

For expressions of depth at most ten, record each entry by
its class modulo $T/100$. Equality of classes implies agreement
to order at least $T/40$, by the gap for differences. Thus
the operations used below respect the recorded classes.
Products lose at most $C_{10}s$ in precision from agreement
of representatives, and inversions at most $2(C_{10}+1)s$.
A reciprocal is allowed whenever both entries are nonzero
in the recorded classes. Products of nonzero entries stay
nonzero at these depths, since their orders are bounded above
by $2(C_{10}+1)s$. All algebraic identities used on bounded
expressions follow by using the actual representatives before
recording the results.

I now work in these classes. Distinct members of $A$ remain distinct.
For $B=\{D_a+D_b:a,b\in A\}$ I have
$|B|\asymp m$ in classes. When the first coordinate of the
sum is nonzero so is the second, since it equals $(a+b)/(ab)$.
The two entries then determine the classes of $a+b$ and $ab$
by division. If another $a',b'$ gives the same sum and product
classes, then $(a'-a)(a'-b)$ is zero in classes. Thus $a'$
equals one of $a,b$ there, giving the same unordered pair.
At most $|A|$ ordered pairs have first sum zero. The lower
bound follows, and the upper bound is the operator count.

If $B-B$ contains a class $(u,0)$ with $u\ne0$, after a
possible swap, each first projection of the families of depth
at most six has $\ll q$ recorded values. Indeed multiply by
$(u,0)$ and add an independently chosen swapped result,
forming expressions of depth at most eight. Their cardinality
is the square of the first projection size, by the nonvanishing
of products of nonzero entries. The recorded ratios
$E=(A-A)/(A-A)$ lift by using the same operations on $D_a$,
since nonzero differences here are nonzero in both coordinates.
Omit zero denominators throughout. For $t\in E+1$ I have
$|A+tA|\ll q$ by the projection bound. Thus $t\in E$,
since otherwise the map $(a,b)\mapsto a+tb$ on $A^2$ is
injective in classes and $|A|^2\gg m$. I obtain $E+1\subset E$,
$0\in E$ and $|E|\ll q$.

If all nonzero classes in $B-B$ have both coordinates nonzero,
take $R=(B-B)/(B-B)$ in classes. For $M\in R+(1,1)$
the classes $B+MB$ number $\ll m$ by the operator count.
Thus $M\in R$, since otherwise the map from $B^2$ would
be injective, contrary to $|B|^2\gg m^2$. These expressions
have depth at most seven. Letting $E$ be the first projection
of $R$, I again obtain $E+1\subset E$, $0\in E$ and now
$|E|\ll m$.

In either case $E$ contains the recorded classes of all
nonnegative integers. This iteration uses only translation
in the additive quotient, with a fresh bounded-depth
representative at each step. The first $\lfloor e^s\rfloor$
of these classes are distinct, since a nonzero integer $a$
with $|a|\le e^s$ has $\nu(a)\le\log|a|\le s$.
Hence $s=O(\log m)$ in view of $|E|\ll m$.
The integers $0,\ldots,p-1$ always have distinct classes,
so in the case with a singular difference I get $p\ll q$.

In the remaining case the argument for $R+(1,1)$ applies
also to $R+D_a$ for each $a\in A$, with no increase in
the expression depth. Hence $R+D_a\subset R$. Choose $a$
with $a-a^{-1}$ nonzero in the recorded classes, possible
since at most two members of $A$ can be congruent to their
inverses. Indeed $(a-1)(a+1)$ would then be zero in classes.
By translation, $R$ contains all $i(1,1)+jD_a$ for
$0\le i,j<p$. These $p^2$ classes are distinct, as seen by
subtracting their coordinates and using the fact that every
nonzero difference of two of the indices is a unit. Thus
$p^2\le |R|\ll m$. In both cases the polynomial losses in
$K$ are $m^{o(1)}$, proving the corollary.
\end{proof}

\section{Balancing coordinates at positive valuation depth}
\label{sec:axisdeep}

\begin{theorem}\label{thm:axisdeep}
Fix $0<\eta\le1/4$. Along a sequence of planar crescents of sizes
$n\to\infty$ consider any finite lists of tests, each given
by integral coordinates $(Z,W)$ in a nonarchimedean valued
field and a depth $s>0$. The fields, orders $\nu$, coordinates
and depths may depend on the test and on $n$. Assume
$Q(X_i-X_j)=(Z_i-Z_j)(W_i-W_j)$ is determined by the true
length for each test. At depth $t$ identify coordinate values
whose difference has order at least $t$. An axis at depth $t$
means the preimage of one coordinate class, and a joint class
is the intersection of the two coordinate classes at that depth.

Suppose uniformly in the tests that at depth $s/10$ the largest
joint mass under uniform site probability is $o(1)$ and each
axis has mass at most $1-\eta$. Suppose also, for each
$C=Z,W$ and independent uniform sites $i,j$, that
\[
         \Pr\{s/10\le\nu(C_i-C_j)<s\}=o(1)
\]
uniformly in the tests. Then for all sufficiently large $n$
the tests can be divided into at most $C_\eta$ families.
For each family there is a single site law $\mu$ satisfying
\[
       (C_\eta n)^{-1}\le\mu(i)\le C_\eta/n
                      \qquad\text{at every site }i
\]
under which every axis at depth $s/10$ in that family
has mass at most $1/2-\gamma_\eta$, with $\gamma_\eta>0$.
The constants depend only on $\eta$.
\end{theorem}

\begin{proof}
Call the two depths coarse and fine, respectively. Write $\pi$
for uniform site probability. A coarse axis of mass $a>0$
splits into fine axes of masses $a_i$ with
\[
           a(a-\max_i a_i)\le a^2-\sum_i a_i^2=o(1).
\]
In particular every coarse axis of mass bounded below contains
a single fine axis carrying all but $o(1)$ of its mass.

I first prove a uniform gap $1-\kappa$ for the mass of the
union of any two coarse axes, with $0<\kappa<\eta/10$ depending
only on $\eta$. Otherwise along a subsequence one test admits
two distinct coarse axes whose union has mass $1-o(1)$.
Both have mass at least $\eta-o(1)$. Remove their intersection,
of mass $o(1)$, and in each keep only its most massive fine
axis. The resulting disjoint populations $A,B$ have masses
$a\ge b\ge\eta-o(1)$, after interchanging them, with
$a+b=1-o(1)$. Within either population the product of the
coordinate differences has order at least $s$ by integrality.
Across $A,B$ all but $o(n^2)$ edges have product order below $s$.
In fact for a pin in $B$, the coordinate fixed on the coarse
axis of $A$ has gap of order below $s/10$ to every member of
$A$. The other coordinate also has gap order below $s/10$
except on at most one coarse joint class of $A$, of size $o(n)$.

Suppose now that two edges from a pin $y\in B$ to distinct
sites $x,x'\in A$ have equal true length. Take the fixed
coordinate on $A$ to be $Z$, interchanging coordinates if
necessary. Then
\[
 (Z_x-Z_y)(W_x-W_{x'})
                  =(Z_{x'}-Z_x)(W_{x'}-W_y).
\]
The right side has order at least $s$, and
$\nu(Z_x-Z_y)<s/10$. Therefore $\nu(W_x-W_{x'})>9s/10$,
so $x,x'$ have identical coarse joint symbol. The number of
such leaf pairs is $o(n^2)$ and each has at most two apices
by noncollinearity. Thus repeated incidences at pins of $B$
cost only $o(n^2)$ edges in total.

Call a true label low if its product has order below $s$.
Its edges inside $A\cup B$ can only be cross edges. As only
$o(n^2)$ edges meet the complement, the original multiplicities
$m_d$ satisfy
\[
                  \sum_{d\ {\rm low}}(m_d-bn)_+=o(n^2).
\]
For any fixed $\epsilon>0$ only $o(n)$ such labels have
$m_d>(b+\epsilon)n$. The staircase of multiplicities therefore
gives
\[
                 ab\le (b+\epsilon)^2/2+o(1),
\]
which is impossible for $\epsilon=\eta/10$. This proves the
gap uniformly. Failure of a uniform positive gap as the maximum
joint mass and the pair errors tend to zero and $n$ tends to
infinity would give the same forbidden sequence by diagonal
selection.

For each test the bit
\[
         Z_*={\bf1}_{\{\nu(Q(X_i-X_j))\ge s\}}
\]
is a function of the true length, including zero. It differs
from the indicator of sharing a coarse axis with probability
$o(1)$, uniformly. Indeed without a common coarse axis the
product order is below $s/5$, and with a common fine axis it
is at least $s$. All discrepancies are covered by the two
assumed pair errors.

I next choose a bounded list of subsets of sites. Put $u=1/2-\kappa/10$. In each
test having a coarse axis of mass at least $u$, let $A_j$
be that axis, unique by the two-axis gap. Write
$B_j={\bf1}_{A_j}(i)$ and $Z_j$ for the corresponding $Z_*$.
The conditional probability of sharing a coarse axis with the
first site $i$ is at least $u$ on $A_j$, and at most $u-\kappa/2$
off $A_j$ except on $o(1)$ of the sites. For the latter
assertion each axis through an outside site has mass at most
$1-\kappa-u+o(1)$ by the gap and the joint mass bound, and
the intersections of two axes each of mass at least $\kappa/10$
have total mass $o(1)$ by counting the possible axes.
By Markov's inequality and the pair error, outside an event
$E_j$ of probability $o(1)$ the conditional mean of $Z_j$
differs from the sharing probability by at most $\kappa/8$.
Include the preceding exceptional intersections in $E_j$.

For the vector $U$ of any previously selected bits $B_l$, write
$p=\Pr(B_j=1\mid U)$, $e=\Pr(E_j\mid U)$, and $q_1,q_0$ for
the means of $Z_j$ conditional on $U$ and the respective bit
values. For $0<p<1$ I have
\[
              q_1-q_0\ge \kappa/4-e/(p(1-p)).
\]
Consequently, for the true length $D$, Pinsker's inequality
for the two Bernoulli laws gives
\[
 I(B_j;D\mid U)\ge I(B_j;Z_j\mid U)
      \ge (\kappa^2/8)\mathbb E[p(1-p)]-\kappa\Pr(E_j).
\]
Here one uses $(a-b)_+^2\ge a^2-2ab$, with the zero-variance
cases contributing zero to the first term. If $A_j$ is farther
than $\epsilon_0=\eta\kappa/1000$ in symmetric difference
probability from every union of atoms of $U$, the expectation
is at least $\epsilon_0/2$. Thus the information gain is bounded
below by a positive constant for large $n$, uniformly through
the selection. Since $I(i;D)\le\log3$, only boundedly many bits
can be selected. Here $I(i;D)\le\log3$ follows from the
$n$ possible distances including zero, with probability at most
$3/n$ at each pin. At termination each $A_j$ is within
$\epsilon_0$ of one of a bounded number of subsets.
\medskip\noindent\textbf{Changing the law.} In this paragraph write $s_0=u=1/2-\kappa/10$ and $\delta$ for the largest joint mass, so $\delta=o(1)$.
Group the tests by these approximating sets, and place those
with all axis masses below $s_0$ in a single additional family
with the original law. For a nonempty remaining family let
$A$ be one of the $A_j$ in it. Give mass $s_0$ uniformly
to $A$ and mass $1-s_0$ uniformly to its complement.
This law $\mu$ has density between $s_0$ and $1/\eta$
with respect to $\pi$, and $\mu(A_j)\le s_0+2\epsilon_0/\eta$.
If I used the same prescription with $A_j$ in place of $A$,
its total variation distance from $\mu$ would be at most
$2\epsilon_0/\eta$. Indeed the total variation distance of
uniform laws on two subsets is one minus their intersection
size divided by the larger size, and both sets and their
complements have mass at least $\eta$.
Under the prescription with $A_j$, any other axis line has
mass at most
\[
       \delta+(1-s_0)\frac{1-\pi(A_j)-\kappa}{1-\pi(A_j)}
                    \le\delta+(1-s_0)(1-\kappa),
\]
since its intersection with the chosen line has mass at most
$\delta$. Taking $n$ sufficiently large, all the
bounds under $\mu$ are at most $1/2-\kappa/20$.
This proves the assertion.
\end{proof}

\subsection{An information bound for words of test outcomes}
\label{sec:wordgk}

\begin{lemma}\label{lem:wordgk}
Use natural logarithms. Let $R=kb$ where
$\log\log n=o(R)$ and $R=o(F(n))$, with
$F(n)=(\log n)^{1/8}$.
On the sites of a planar crescent of size $n$ let $W$ be a
word of $k$ test outcomes taking at most $\exp(O(R))$ values.
Let $X,Y$ be independent sites, possibly with different laws,
each assigning probability at most $\exp(o(R))/n$ to a site.
Suppose the self-information of the word under each of the
two laws is at most $a+o(R)$ throughout its support, for the
same $0\le a=O(R)$. If $Q_*$ is a function of
$(W(X),W(Y))$ and is also determined by the true distance
$D=|X-Y|$ on the support of the experiment, then
\[
                         H(Q_*)\le a/2+o(R).
\]
It suffices to require the distance condition on distinct sites.
\end{lemma}

\begin{proof}
Use the two supports separately. A word of probability $p$
has integer cost $j=\lceil-\log p\rceil$ on its side.
There are at most $e^j$ words of cost $j$. Subdivide every
such word class into arbitrary pieces of at most
$\lceil ne^{-j}\rceil$ sites, using at most $2e^j$ refined
classes of this cost in total. This subdivision uses cardinality
even if site probabilities are unequal. Let $U,V$ be the
refined labels of $X,Y$, with costs $J,L$ respectively.

For given costs $j,l$, first suppose $j\ge l$. The families
of matches staying in a single refined class of the indicated
cost on their respective sides have sizes $O(n^2e^{-j})$ and
$O(n^2e^{-l})$. Partition the second into $O(e^{j-l})$ parts
of size $O(n^2e^{-j})$. By Proposition~\ref{prop:restricted}
on each union of a part with the first family, ordered pairs
of site pairs having the same $U,V,D$ at those costs number
at most
\[
 O\left(n^3 e^{-l-j/2}\log n+n^3e^{j-l}/L(n)+n^2\right)
                    \le n^3 e^{-l-j/2+o(R)} .
\]
Here $L(n)$ is the function of Lemma~\ref{lem:strong},
with $\log L(n)\gg F(n)$, and the $n^2$ accounts for pairs
of zero length. Overlapping match families require no change
to the union bound.

Put $q_{jl}=\Pr(J=j,L=l)>0$. Conditionally on these costs
each ordered site pair has probability at most
$e^{o(R)}/(q_{jl}n^2)$ by independence. Thus the sum of the
squares of the conditional probabilities of $(U,V,D)$ is at
most $n^{-1}q_{jl}^{-2} e^{-l-j/2+o(R)}$. Jensen's inequality
gives
\[
 H(U,V,D\mid J=j,L=l)
    \ge \log n+l+j/2+2\log q_{jl}-o(R).
\]
On this event the entropy of the refined label pair is at most
$j+l+O(1)$ and the distance entropy is at most $\log n$.
Interchanging sides when needed, I obtain
\[
 I((U,V);D\mid J=j,L=l)
       \le \tfrac12\max(j,l)-2\log q_{jl}+o(R).
\]
The error is uniform in all positive-probability cost pairs.
The chain rule therefore gives
\[
 I((U,V);D)\le
    \tfrac12\mathbb E\max(J,L)+3H(J,L)+o(R)
      \le a/2+o(R),
\]
since $H(J,L)=O(\log(2+R))$. Finally $Q_*$ is a function of
the refined labels, and $H(Q_*\mid D)=o(R)$ even if the distance
condition is imposed only at positive distances. Indeed the
exceptional probability is at most $e^{o(R)}/n$ and the logarithm
of the output alphabet size is $O(R)$. Data processing proves the claim.
\end{proof}

\section{Entropy of simultaneous observations}
\label{sec:testentropy}

I call the following data an observation of the sites of
a planar crescent. At a finite place over $p$ use integral
coordinates $Z,W$ with $\nu(p)=\log p$. Let $b\to\infty$ be
a parameter and use depths $s,t$ with $t/s\to\infty$. Write
$u=s/10$. Let $L,M$ be the joint classes at depths $u,t$
respectively, and $D_*(x,y)$ the class at $t$ of the product
of the two coordinate differences. Assume the product itself
depends only on the true distance, as holds for the separate
affine normalizations above. The variable $D_*$ is a function
of both fine symbols together, by integrality. An axis is the preimage of a
fixed value of one coordinate of $L$.

The following requirements apply uniformly along sequences
of observations. The maximum mass of a joint $L$-class under
the uniform site law $\pi$ tends to zero. Each $M$ takes
$\exp(O(b))$ or fewer values, and
\begin{equation}\label{eq:testplateau}
  H_\pi(M\mid L)=o(b),\qquad
  \Pr_\pi\{u\le\nu(C_x-C_y)<s\}=o(1)
                       \qquad (C=Z,W)
\end{equation}
for independent uniform sites $x,y$. Here $H$ with a random
variable as its argument denotes Shannon entropy. In addition
at least one of the following two conditions is required.
\begin{enumerate}
\item $s/b\to\infty$.
\item For some integral point $a$, and a fixed $c>0$,
\begin{equation}\label{eq:testsparsepin}
           |\{Q((Z_x,W_x)-a):x\in P\}|_{10s}
                         \le p e^{-c b}.
\end{equation}
\end{enumerate}
When both alternatives occur on a list, the first asymptotic
condition is only imposed uniformly on the first part.

\subsection{A single observation after arbitrary histories}

Let $X,Y$ be independent sites, with arbitrary laws, and
let $U,V$ be arbitrary histories of these sites respectively.
I require that $(X,U)$ and $(Y,V)$ be independent, as they are for histories which are functions of their respective sites.
Write $D_*=D_*(X,Y)$. I will use the following three facts.

\begin{lemma}\label{lem:threefacts}
Suppose the largest $L$-symbol probabilities of both laws
tend to zero. Suppose also that
\eqref{eq:testplateau} holds for each law separately.
\begin{enumerate}
\item If $X$ assigns mass $o(1)$ uniformly to the axes, then
\[
     H(D_*\mid U,V)\ge \tfrac12 H(M(X)\mid U)-o(b).
\]
When $(Y,V)$ is a copy of $(X,U)$, equality up to $o(b)$
forces $H(M(X)\mid U)=o(b)$.
\item If $X$ is supported on an axis $A$ and the fixed coordinate is also constant modulo depth $s$,
then
\[
 H(D_*\mid U,V)\ge \Pr(Y\notin A)\, H(M(X)\mid U)-o(b).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
In the second assertion condition further on the entire pin $Y$.
For an outside pin the varying coordinate is
determined to depth at least $s-u$, by subtraction and division,
since the fixed coordinate gap has order below $u$. This
recovers $L(X)$. Thus the claim follows from the chain rule,
independence and $H(M\mid L)=o(b)$.

For the first assertion take an independent copy $(Y',V')$
of the pin and its history. With probability $1-o(1)$ the two
pins have distinct $L$-symbols, and $X$ shares no axis with
either. With pins fixed, two distance observations leave at
most two possible $L$-symbols for $X$ under these restrictions.
Indeed translate the first pin to zero,
write the second as $(a_1,a_2)$ with $\nu(a_1)<u$ after a
possible swap, and write the unknown as $(z,w)$. Then
\[
       zw\equiv_t d,\qquad a_2z+a_1w\equiv_t e,\qquad
       a_2z^2-ez+a_1d\equiv_t0,
\]
with $\nu(d)<2u$. Three different $L$-symbols would give
three values of $z$ with pairwise difference orders below
$2u$, by the linear relation. Lagrange interpolation then
makes all three polynomial coefficients have order at least
$t-4u$, impossible for $a_1d$. This proves the bound even
when one of the coordinate gaps of the pins vanishes.

Write $\sigma_X=-\log\Pr(L(X)\mid U)$ and
$\tau_{XY}=-\log\Pr(D_*(X,Y)\mid U,V)$ at the sampled outcomes.
All these variables have probability at most $e^{-r}$ of
exceeding $C b+r$ for a fixed $C$ and any $r>0$ by their
alphabet bounds. With the histories and pins fixed, sum
the conditional probabilities of $X$ on the preceding good
event where also $\sigma_X>\tau_{XY}+\tau_{XY'}+r$.
For each output pair there are at most two coarse symbols,
each of conditional probability at most $e^{-r}$ times
the product of the two output probabilities. Summing yields
at most $2e^{-r}$. The complement of the good event costs
$o(b)$ in expectation by the tail bounds. Hence
\[
           \mathbb E(\sigma_X-\tau_{XY}-\tau_{XY'})_+=o(b).
\]
Since $H(M(X)\mid U)=\mathbb E\sigma_X+o(b)$, this proves the
lower bound.

For equality in the copy case suppose along a subsequence that
$h=\mathbb E\sigma_X\gg b$. The last positive part may be
replaced by absolute value, by the equality of expectations
up to $o(b)$. Using three independent pins and adding two
of the resulting relations and subtracting the third gives
$\mathbb E|\sigma_X-2\tau_{XY}|=o(b)$. By symmetry this holds
for $\sigma_Y$ as well. Independence and Jensen then give
\[
            \mathbb E|\sigma_X-h|+\mathbb E|\tau_{XY}-h/2|=o(b).
\]
By symmetry and the union bound choose $r\to\infty$, $r=o(b)$
so that $|\sigma_X-h|,|\sigma_Y-h|,|\tau_{XY}-h/2|$ are all at
most $r$ with probability $1-o(1)$. I may also require the two
sites to share no axis. Fix a pair of histories giving conditional
probability at least $1/2$ to these requirements.

On each side there are at most $e^{h+r}$ eligible coarse symbols,
each with conditional probability at most $e^{-h+r}$. The
eligible output values form a set of size at most $e^{h/2+r}$.
For each eligible symbol on each side pick one site, independently
using its conditional law within that symbol and history.
There is a choice yielding at least $e^{2h-2r}/2$ good pairs
of representatives. Indeed the expected number weighted by
the products of the two symbol probabilities is at least $1/2$.
The good products have order below $2u$ and the
representatives within either set are separated at depth $u$.
Apply Theorem~\ref{thm:valuedinverse} with
$m=\lceil e^{h+r}\rceil$, $K=10e^{4r}$, and depths $s,t$
in place of $s,T$. Corollary~\ref{cor:valuedring} gives
$s=O(b)$, so the first alternative is excluded. I also have
$p\le \sqrt m\,e^{o(b)}$. Under \eqref{eq:testsparsepin},
the set $Y$ in Theorem~\ref{thm:valuedinverse} has size
at most $p e^{-cb} K^C\sqrt m$ by the level bound there.
This contradicts $|Y|\ge m/K^C$.
\end{proof}

\subsection{Two choices of the pin law}

\begin{lemma}\label{lem:twopinslaws}
Use any one observation as above. Let $\rho,\omega$ be two
site laws satisfying the negligible joint atom and, as applicable,
the two conditions \eqref{eq:testplateau}. Suppose every axis
has $\omega$-mass at most $1/2-\gamma$ for a fixed $\gamma>0$.
For arbitrary site histories let $h=H_\rho(M\mid U)$, and let
$g_{\rho\sigma}$ denote the entropy of the distance observation
conditional on the two histories for independent sites of laws
$\rho,\sigma$, with $\sigma=\omega$ or $\rho$. Use the same
history function on both sides in the latter case. Then
\[
                   g_{\rho\omega}\ge h/2-o(b).
\]
If $g_{\rho\omega}=h/2+o(b)$ then
$g_{\rho\rho}\ge h/2-o(b)$. If also
$g_{\rho\rho}=h/2+o(b)$ then $h=o(b)$.
\end{lemma}
\begin{proof}
I may pass to subsequences on which all normalized entropies
in the statement converge. Order the axes by decreasing
$\rho$-mass and take limits $p_i$ of these masses, padding
with zeros. Since intersections have uniformly vanishing
mass, $\sum_{i\ge1}p_i\le1$. Retain a list of length tending
to infinity sufficiently slowly that its log is $o(b)$, the
total mass on it tends to $\sum_{i\ge1}p_i$ and the total
pairwise intersection mass tends to zero. Assign a site to
its first retained axis, with type zero if none. Write
$p_0=1-\sum_{i\ge1}p_i$. The zero type, when of positive
limiting mass, has vanishing maximum axis probability.
Each fixed type $i\ge1$ of positive limiting mass has all but $o(1)$ of its mass in a single coordinate
class at depth $s$, by the pair condition of
\eqref{eq:testplateau}. I may restrict further to that class
in lower bounds, with entropy cost $o(b)$.

Let $h_i$ be the limit of $H_\rho(M\mid U,\text{type}=i)/b$
for each positive limiting mass, passing further as needed.
Then $h/b\to\sum_i p_i h_i$, since recording the type costs
$o(b)$ and the remaining tails have arbitrarily small mass.
The hypotheses on joint masses and entropy errors pass to
every restriction of probability bounded below. For instance
conditional entropy on such a restriction times its probability
is bounded by the original conditional entropy, by conditioning
on membership. Apply Lemma~\ref{lem:threefacts} to each
positive type with pin law $\omega$. Conditioning on types
can only lower entropy. It follows that
\[
       \liminf (g_{\rho\omega}-h/2)/b
                        \ge\gamma\sum_{i\ge1}p_i h_i .
\]
In case of equality all the terms on the right vanish.
If $h/b$ has positive limit I have $p_0 h_0>0$.
With pin law $\rho$, restrict the first site to type zero
and split the pin law into type zero and its complement.
The first part of Lemma~\ref{lem:threefacts} gives a normalized
lower bound $h_0/2$ against either nonnegligible pin population.
All other terms can be dropped. Thus $g_{\rho\rho}/b$ has
lower limit at least $p_0h_0/2$. Equality forces equality
on the pair of zero types, of mass tending to $p_0^2>0$,
contrary to the copy assertion of that lemma. This proves all
claims by subsequences.
\end{proof}

\subsection{Many observations}

\begin{theorem}\label{thm:wordentropy}
Let $k$ observations of the preceding kind be given, with a
common $b\to\infty$ and uniform hypotheses, such that
\[
             \log\log n=o(kb),\qquad kb=o(F(n)).
\]
Suppose a single site law $\mu$ with density relative to
$\pi$ bounded above and below by positive fixed constants
gives every axis of every observation mass at most $1/2-\gamma$
for some fixed $\gamma>0$. Write $W=(M_1,\ldots,M_k)$.
Then
\[
                             H_\pi(W)=o(kb).
\]
\end{theorem}

\begin{proof}
The proof uses two applications of Lemma~\ref{lem:wordgk}.
It is important that this lemma only involves the larger
of the two word costs.

Put $R=kb$. A failure under $\pi$ gives failure under $\mu$
since $\mu$ is a mixture with a positive fixed weight on
$\pi$. Take a sequence with $H_\mu(W)\gg R$.
Under $\mu$ the variable $J=-R^{-1}\log\Pr_\mu(W)$ has
$\Pr(J>C+r)\le e^{-rR}$ for some fixed $C$ and all $r>0$
by the word alphabet bound. Take a limiting distribution.
It is supported in $[0,C]$ with positive mean. Write $a>0$
for the top of its support.

Restrict $\mu$ to $|J-a|\le\epsilon$ and normalize to obtain
$\rho$, and restrict it to $J\le a+\epsilon$ and normalize
to obtain $\omega$. Choose $\epsilon\downarrow0$ through
continuity thresholds sufficiently slowly. Then the second
restriction has probability tending to one. The first has
probability bounded below at every fixed threshold. Hence by
diagonal choice I can require the negative logarithms of both
probabilities to be $o(R)$ and the negligible joint masses and
the errors in \eqref{eq:testplateau} to remain negligible under
both laws uniformly over the observations. Indeed each pair
error increases by at most the inverse square of the restriction
probability, and a conditional entropy by at most its inverse.
The same statements first pass from $\pi$ to $\mu$ by bounded
density. Every axis has $\omega$-mass at most $1/2-\gamma/2$
eventually.

Both restrictions are by unions of word classes. Thus the
word costs under both laws are at most $(a+o(1))R$ throughout
their supports and
\[
                    H_\rho(W)=(a+o(1))R .
\]
The largest probabilities of individual sites are at most
$e^{o(R)}/n$. With $X$ of law $\rho$ and the pin of law
$\sigma=\omega$ or $\rho$, the list of distance observations
is determined both by the words and by the true length.
Its entropy is at most $aR/2+o(R)$ by Lemma~\ref{lem:wordgk}.

For position $j$ use as histories the two words through $j-1$.
Denote the entropies of Lemma~\ref{lem:twopinslaws} by
$h_j,g_{\rho\sigma,j}$. By the chain rule and the fact that
the two histories determine the earlier distance observations,
\[
  \sum_j h_j=aR+o(R),\qquad
  \sum_j g_{\rho\omega,j}\le aR/2+o(R),\qquad
  \sum_j g_{\rho\rho,j}\le aR/2+o(R).
\]
For a uniform index $j$ take a subsequential limit of the
law of the three entries divided by $b$, which are all bounded.
Every support point $(x,y,z)$ is approached along a choice
of indices on a further subsequence. By Lemma~\ref{lem:twopinslaws}
one has $y\ge x/2$ and, if $y=x/2$, also $z\ge x/2$.
Simultaneous equality forces $x=0$. The three displayed
relations first give $y=x/2$ almost surely and then
$z=x/2$ almost surely. Thus $x=0$ almost surely, in
contradiction to its mean $a>0$.
\end{proof}

\begin{corollary}\label{cor:historyselection}
Let $b\to\infty$, $b\le 8\log\log n$. In any finite family
of observations satisfying the uniform hypotheses above,
assume that each axis has uniform mass at most $1-\eta$ for
some fixed $\eta>0$. There is a single word $U$ on the sites
taking $\exp(o(F(n)))$ values for which
\[
                         \sup_j H_\pi(M_j\mid U)=o(b).
\]
\end{corollary}
\begin{proof}
Decrease $\eta$ to at most $1/4$. Theorem~\ref{thm:axisdeep}
divides the observations into boundedly many families
with a common law as required in Theorem~\ref{thm:wordentropy}
on each. For each nonempty family choose
$k=\lceil(\log\log n)^2\rceil$ positions successively,
at each step choosing one with maximal entropy conditional
on the current word, with repetitions allowed. Theorem~\ref{thm:wordentropy}
gives $o(kb)$ for the resulting entropy. The successive
maxima are nonincreasing and sum to this entropy.
Thus the final maximum is $o(b)$. Concatenate the words,
which have in total $\exp(O(kb))=\exp(o(F(n)))$ possible
values. Further conditioning can only decrease each entropy.
\end{proof}

\section{Incidences at positive precision over the complex numbers}
\label{sec:complexst}

For exact incidences, compare Solymosi and Tao \cite[Corollaries~2.5 and~2.7]{ST} and Sheffer, Szab\'o and Zahl \cite{SSZ}.
I need to count points within a small positive distance of a curve, with that distance depending on the separation of the points and on the parameters of the curves.
On $\mathbb C^2$ all the points and centers are in a fixed ball.
As usual $Q(z,w)=zw$.

\begin{lemma}\label{lem:complexst}
Fix the ball and coefficient bounds, $A\ge1$ and $\epsilon>0$. There is $B=B(A,\epsilon)$ such
that for all sufficiently small $s>0$ the following holds.
Take $m$ sites with mutual separations at least $s$, and $n$
complex curves of one of the following forms.
\begin{enumerate}
\item The curves are $Q(X-c)=d$, with one common complex value
$s^A\le |d|\le O(1)$ and $s$-separated centers $c$.
\item The curves are $w=az+b$ with bounded coefficients, distinct
slopes separated by at least $s$, and intercepts for a fixed slope
separated by at least $s^A$.
\end{enumerate}
The number of incidences at distance at most $s^B$ is
\[
 O_{A,\epsilon}\big(m^{2/3+\epsilon}n^{2/3}+m+n\big).
\]
\end{lemma}

\begin{proof}
The sites and curves number $O(s^{-4})$ and $O(s^{-4A})$ respectively
by packing. With $h=s^{100A}$, two sites are within $h$ of at most
two common curves, and two curves come within $h$ of at most two
common sites. For lines this follows by subtraction, since if
two sites lie within $h$ of one line their first coordinates are
separated by $\gg s$. For the hyperbolas the two assertions are
symmetric. Given two centers, translate the first to zero and
write the other as $(u,v)$ with $|u|\gg s$, interchanging coordinates
if necessary. A common site satisfies
\[
 zw=d+O(h),\qquad w=v-vz/u+O(h/s).
\]
It follows that $|v|\gg s^{A+1}$, and $z$ is within
$O((hs^{-A-2})^{1/2})$ of a root of the quadratic obtained by
using the second expression in the first. Each root restricts
both coordinates to accuracy $o(s)$.

I induct on $m+n$ with a partition degree $D$ depending only on
$\epsilon$, chosen sufficiently large. If $n\ge m^2$ or
$m\ge n^2$, the pair bounds already give $O(m+n)$ incidences by
counting pairs of neighbors. In the remaining range the main term
$m^{2/3+\epsilon}n^{2/3}$ exceeds both $m$ and $n$ by a factor at
least $m^\epsilon$. Bounded $m$ in this range can be handled
directly.

Apply the polynomial partition theorem \cite[Theorem 4.1]{GK} in $\mathbb R^4$ to the
sites with degree $D$, using a nonzero real polynomial $f$ with
maximum coefficient modulus one. Outside its zero set there are
$O(D^4)$ cells, each with $O(m/D^4)$ sites. Each complex curve
meets $O(D^2)$ cells. Indeed, after complex parametrization by
$z$ and substitution in $f$, clearing denominators, this follows
from the planar Milnor--Thom bound (see \cite{BB}) for the number of components of a polynomial
complement of degree $O(D)$, with a possible puncture. Curves
contained in the zero set meet no cells. A site farther than
$s^B$ from the zero set meets only curves crossing its cell. If
$m_i,n_i$ are the site and curve counts for the cells, then
\[
 \sum_i m_i^{2/3+\epsilon}n_i^{2/3}
  \ll D^{-4\epsilon} m^{2/3+\epsilon}n^{2/3}
\]
by H\"older's inequality. Choose $D$ so that the factor, including
the implicit constant, is at most $1/4$.
The linear terms sum to $O_D(m+n)$. It therefore suffices to
bound the contribution from sites within $s^B$ of the zero set by
$O_{A,D}((mn)^{2/3}+m+n)$. These terms can then be absorbed in
the induction, taking the cutoff for bounded $m$ large enough.

\paragraph{A transverse auxiliary equation.}
Put $P=\lceil1000A\rceil$. Choose integer exponents $E_D\ge 100P$ and
$E_j=4E_{j+1}+100P$ for $0\le j<D$, and take $B=2E_0$.
At any remaining site $x$, $|f(x)|=O_D(s^B)$. Some derivative of
$f$ has absolute value $\gg_D 1$ there, by Taylor expansion at
the bounded point $x$ and coefficient normalization. Let $j+1$
be the first order for which some derivative has absolute value
at least $s^{E_{j+1}}$, and write that derivative as a first
derivative of $g$ of order $j$. Thus
\[
 |g(x)|<s^{E_j},\qquad |\nabla g(x)|\ge s^{E_{j+1}}.
\]
Work separately with each of the boundedly many choices of $g$.

For each near incidence pick $y$ on the corresponding complex
curve with $|x-y|\le s^B$. Apart from $O(1)$ curves per site,
the norm of the restriction of $dg_x$ to the real tangent
two-plane at $y$ is at least $s^{10A}|\nabla g(x)|$.
Indeed the complex tangent lines failing this bound are within
$O(s^{10A})$ in projective angle of a single complex line, the
complex orthogonal complement of the real gradient viewed in
$\mathbb C^2$. This follows by testing any unit tangent vector
and its multiple by $\mathrm i$. For lines the claim follows
from slope and intercept separation. For hyperbolas the tangent
direction is represented by $(y_z-c_z,-(y_w-c_w))$.
If two such directions are within $O(s^{10A})$ of one another,
the corresponding vectors $v=y-c$ and $v'=y'-c'$ satisfy
$v'=t v+O(s^{10A})$, choosing $v$ no shorter than $v'$ and
$|t|\le 1$. As $Q(v)=Q(v')=d$, this yields
$t^2=1+O(s^{9A})$. Thus all exceptional centers lie within
$o(s)$ of one of two positions.

Every other incidence gives a point of the curve in $\{g=0\}$
at distance less than $s^{2P}$ of $x$. To check this, use at
$y$ a unit tangent direction on which the indicated derivative
bound holds. For a hyperbola a local real parametrization with
that velocity is obtained by replacing $y_z$ by $y_z+t v_z$
and solving for $w$, where $v$ is the unit tangent direction.
Here $|y_z-c_z|\gg s^A$, so for $|t|\le s^{5A}$ the second
derivative of the parametrization is $O(s^{-3A})$. For a line
use a straight parametrization. The resulting function $g$
has value $O_D(s^{E_j})$ at zero, first derivative of absolute
value at least $s^{E_{j+1}+10A}/2$, and second derivative
$O_D(s^{-3A})$. The intermediate value theorem at
$t=\pm s^{2E_{j+1}+20P}$ proves the assertion.

\paragraph{Projection to a drawing in the plane.}
On each curve retain its intersection with $\{g=0\}$ inside a fixed
closed ball containing all sites in its interior. Omit curves
on which $g$ vanishes identically, since they have no transverse
incidences of the preceding kind. The retained sets are compact
real semialgebraic sets of dimension at most one and bounded
complexity in terms of $D$. Each can be covered by $O_D(1/r)$
balls of radius $r$ for $0<r<1$. For example split it into
boundedly many points and arcs monotone in each coordinate,
using semialgebraic cell decomposition with the coefficients as parameters (see \cite{Marker}), and bound the total
length by the sums of the coordinate variations.
Two such sets intersect in at most two points before projection.

Choose a random linear projection $\pi:\mathbb R^4\to\mathbb R^2$
with coefficients independent and uniform in $[-1,1]$. For a fixed
nonzero vector $v$ the probability that $|\pi v|\le r$ is
$O((r/|v|)^2)$ by conditioning on all but two coefficients.
Put $r=s^P$. With positive probability, the disks of radius $2r$
about the projected sites are disjoint and no such disk meets
a projected retained set at distance greater than $h$ from its
site before projection. In the latter assertion it suffices to
exclude a disk meeting the image of any set whose original
distance from the site exceeds $h$. Indeed the failure probability
for one such site and set is $O_D(r/h^2)$ by the preceding cover
at resolution $r$, and the union bound applies using the packing
bounds on $m,n$. The disk separation uses the same estimate for
individual site pairs.

Almost surely the images of any two different retained sets have
only boundedly many common points. For detail, the image of each
fixed point of one set outside the other avoids the image of the
other almost surely, by the same probability estimate as $r\to0$.
Use a countable dense set of such points on the arcs. A common
arc in the projections would have a preimage containing an arc
in the first set by semialgebraicity, which is impossible.
The bound on the number of isolated intersection points follows
from bounded semialgebraic complexity of the projected sets.

I use a crossing-number argument in the spirit of Sz\'ekely \cite{Szekely}.
All transverse incidences are represented by incidences of
projected sets with these disks. The converse need not hold, but
two disks meet at most two common projected sets by the $h$-bound.
Split each projected set into boundedly many simple arcs and points.
A disk is visited in $O_D(1)$ pieces on each arc, by bounded
complexity. Along each arc connect consecutive visits to different
disks in order,
coalescing a run of visits to the same disk before moving to the
next. The number of edges is at least the number of distinct
disk--set incidences minus $O_D(n)$, and the graph has bounded
edge multiplicities. To draw the edges retain the portions outside
the disks and connect the ends to the centers by straight segments.
One may choose a generic common radius between $r$ and $2r$ and
perturb the finitely many crossings to general position. There
are $O_D(n^2)$ crossings, since each pair of arcs from different
sets meets only boundedly many times and each set may be split
with disjoint open arcs. For completeness, keep one edge per adjacent vertex pair,
losing at most a bounded factor. In a drawing minimizing the
crossing count I may assume edges with a common end have no
crossings with one another, by exchanging the two initial arcs
up to a crossing and uncrossing there. If the resulting simple
graph has $e$ edges and $X$ crossings, retain each vertex
independently with probability $\theta$. Deleting at most one
edge per surviving crossing and using the planar edge bound
gives $\theta^2e\le3\theta m+\theta^4 X$. For $e>6m$ take
$\theta=6m/e$ to get $e^3\ll m^2 X$. As $X=O_D(n^2)$ this
gives the required $O_D((mn)^{2/3}+m+n)$ incidence estimate.
\end{proof}

\section{The same information bound at infinite places}
\label{sec:archtests}

I give the version of the preceding argument for a varying
number of complex embeddings. Every occurrence of a distance
in the probability arguments still refers to the original
real distance.

Use the arrays of Theorem~\ref{thm:complexcompact} and
$u=s/10$, with $s\to\infty$, $t/s\to\infty$. In each
complex coordinate use nested translated dyadic squares
of widths in $[e^{-r},2e^{-r})$ at depths $r=u,s,t$.
Here and throughout, choose the half-open squares to form
a partition. Let $L,M$ be the joint grid symbols at $u,t$
respectively. An axis is the preimage of a coordinate
square at depth $u$. The observation $D_*$ is the square
of the product of the two coordinate differences at depth
$t$ in another such grid on $\mathbb C$. Assume
\begin{align}
 \log |\operatorname{supp} M|&=O(b),&
 H_\pi(M\mid L)&=o(b),\label{eq:archfirst}\\
 \Pr_\pi\{\text{same square at }u\text{ but different at }s\}
                   &=o(1),\label{eq:archsecond}\\
 \Pr_\pi\{|C_x-C_y|\le e^{-2u},\
           \text{different squares at }u\}&=o(1)\label{eq:archthird}
\end{align}
for each coordinate $C=Z,W$ and independent uniform sites.
These conditions are uniform on the family.
The following statement will be used only for $b\to\infty$.

\begin{theorem}\label{thm:archtests}
Under these assumptions with $b\le 8\log\log n$, there is
one site record $U$ taking $\exp(o(F(n)))$ values for which
$\sup H_\pi(M\mid U)=o(b)$ over the family of observations.
\end{theorem}
\begin{proof}
I detail the changes needed for all the estimates behind
Corollary~\ref{cor:historyselection}. The marginal gaps and
the uniform vanishing of the largest joint masses follow from
Theorem~\ref{thm:complexcompact} by subsequences, since $u\to\infty$.

\paragraph{Balancing axes.}
The proof of Theorem~\ref{thm:axisdeep} applies with the
true-label bit $1_{\{|Q|\le e^{-s/2}\}}$. Indeed agreement in
one coordinate at $s$ gives this bit, while off both coarse
axes both gaps exceed $e^{-2u}$ outside probability $o(1)$,
making the bit zero. This uses $4u<s/2$. For the two-axis
argument, retain one fine square at $s$ of each of the two
fixed coordinates, losing vanishing mass by
\eqref{eq:archsecond}. All internal edges have bit one.
Almost all cross edges have bit zero by the same estimates
and vanishing joint masses. For a pin in the second population
I may discard cross edges not separated by more than
$e^{-2u}$ in the coordinate fixed on the first, at a cost
$o(n^2)$ in total. Repeated true lengths at such a pin force
the two leaves to be at joint distance $O(e^{-s+2u})$ by
the subtraction identity in Theorem~\ref{thm:axisdeep}.
There are $o(n^2)$ possible ordered leaf pairs by joint
nonatomicity, each with at most two apices. The contradiction
by multiplicities, and the rest of the information argument,
are therefore unchanged. I have boundedly many subfamilies
with the required uniform gap below $1/2$ under the respective
changed site laws.

\paragraph{The conditional lower bounds.}
In passing to the two restrictions $\rho,\omega$ of
Theorem~\ref{thm:wordentropy} take the diagonal sufficiently
slowly that the maximum joint coarse atom remains $o(1)$
and \eqref{eq:archfirst}--\eqref{eq:archthird} hold under
both laws, using both mixed and individual pair laws
in \eqref{eq:archthird}. This uses only the
density bound and the availability of fixed positive probabilities
before diagonal selection. These estimates persist under
further restrictions to populations of probability bounded
below. In particular the axis decomposition of
Lemma~\ref{lem:twopinslaws} still produces, on each positive
axis, a single square at $s$ carrying all but a vanishing
fraction of that type.

I check Lemma~\ref{lem:threefacts} in these circumstances.
For a site restricted to such a square, an outside pin
recovers the varying coordinate from the product observation
within $O(e^{-s+2u})$, except on probability $o(1)$ by
\eqref{eq:archthird}, using the same subtraction as above.
Thus there are $O(1)$ possible coarse symbols off the exception,
at cost $O(1)+o(b)$ in conditional entropy.

For the diffuse type, take two independent pins. Except on
an event of probability $o(1)$, at least one coordinate gap
of the two pins is larger than $e^{-2u}$, and both coordinate
gaps to the unknown site are larger than $e^{-2u}$ for each
pin. This follows from the joint and axis hypotheses on the
respective laws and \eqref{eq:archthird}. Translate the first
pin to zero. With notation as in Lemma~\ref{lem:threefacts}
I have $|a_1|>e^{-2u}$, $|d|\ge e^{-4u}/2$, and the linear
and quadratic equations there hold to error $O(e^{-t})$.
There cannot be three feasible first coordinates mutually
separated by $e^{-4u}$ or more, since interpolation would
give $|a_1 d|=O(e^{-t+8u})$. The first coordinate therefore
lies in at most two disks of radius $e^{-4u}$. The second
is then determined within $O(e^{-2u})$ on each disk by
the linear equation. This gives $O(1)$ coarse symbols, as
needed for the probability estimate in that lemma.

\paragraph{Strictness on the diffuse type.}
All distance observation alphabets have log cardinality
$O(b)$, since the two fine symbols leave only $O(1)$
squares possible by the bounded coordinates. The argument
with self-information, including the random choice of
representatives, therefore applies with only a constant
change in the tail bound. In its equality case I obtain
two sets of size at most $m=e^{h+o(b)}$, where $h\gg b$,
and at least $m^{2-o(1)}$ pairs with both coordinate gaps
exceeding $e^{-2u}$ and products in at most $m^{1/2+o(1)}$
squares at depth $t$. Each side has one point per used
coarse joint square. By separating the four real grid indices
modulo three, and retaining a most numerous pair of index classes,
I may assume both sets have mutual separations at least
$\delta=e^{-u}$ on their respective sides.

For one product square choose as value $d$ an actual counted
product in it. At each second site $c$, every counted first
site for that value is within $O(e^{-t+2u})$ of
$Q(x-c)=d$, by keeping one coordinate and solving for the
other. Lemma~\ref{lem:complexst} with $A=4$
and $\epsilon=1/100$ applies since $|d|\ge\delta^4$ and
$t/u\to\infty$. The number of pairs is at most
\[
          O\left(m^{1/2+o(1)}(m^{4/3+1/100}+m)\right).
\]
This contradicts the lower bound since the upper exponent
is bounded strictly below two. Consequently the copy
case is strict whenever the conditional entropy is bounded
below by a positive multiple of $b$.

\paragraph{Paying for rounding once.}
In Lemma~\ref{lem:wordgk} the list of distance observations
$D_1,\ldots,D_k$ is determined by the true distance, and
its conditional entropy given both words is $O(k)$.
Hence its entropy is at most the mutual information bound
there plus $O(k)=o(kb)$, by the chain rule. I also need
the lower bound by the sum of the conditional entropies
$g_j$ in the proof of Theorem~\ref{thm:wordentropy}. Let
$A_j$ record both fine symbols at step $j$. Then
\begin{align*}
 H(D_1,\ldots,D_k)
 &\ge\sum_j H(D_j\mid A_{<j},D_{<j})\\
 &=\sum_j g_j-\sum_j I(D_j;D_{<j}\mid A_{<j}).
\end{align*}
The last sum is at most $\sum_j H(D_j\mid A_j)=O(k)$.
Indeed
\[
 H(D_{\le j}\mid A_{\le j})
 \le H(D_{<j}\mid A_{<j})-I(D_j;D_{<j}\mid A_{<j})
                                    +H(D_j\mid A_j)
\]
by conditioning first on $D_j$, and the other terms telescope.
The two restrictions and the limiting argument in
Theorem~\ref{thm:wordentropy} now give the same $o(kb)$ bound.
The greedy choice of positions proves the claim.
\end{proof}

\begin{lemma}\label{lem:archchord}
Consider any list of distinct infinite places with depths
$t_v\to\infty$ uniformly, and marks $M_v$ given by the joint
grids at these depths. Suppose there is a record $U$ taking
$\exp(o(F(n)))$ possible values such that
$\sup_v H_\pi(M_v\mid U)=o(b)$, $b\to\infty$,
$b\le8\log\log n$. Then
\[
                    \sum_v w_v t_v\le B\exp(o(b)).
\]
\end{lemma}
\begin{proof}
Use the conditional sampling of Lemma~\ref{lem:historychord}.
At a specified place require that a leg has at least one
coordinate gap exceeding a fixed $\kappa>0$, and that
$h(\lambda_I)\le C B$. The fraction satisfying both conditions
is bounded below uniformly, by joint nonatomicity in
Theorem~\ref{thm:complexcompact}, domination of each pair
marginal and Markov's inequality, choosing $\kappa$ small
and $C$ large. The same relative entropy estimate gives
probability at least $\exp(-o(b))$ of both triangles meeting
the conditions and having all three marks agree, after excluding
equal rotations. In the coordinate witnessing the gap the
leg vectors have maximum norms bounded below by $\kappa/2$,
and corresponding differences are $O(e^{-t_v})$. The
projective chord is therefore at most $e^{-t_v/2}$ for
large $n$. As in that lemma the product formula, including
the total possible negative contribution of $\log2$, and
then expectation prove the claim.
\end{proof}

\section{Summing the depths at all places}
\label{sec:testselection}

Take the chosen realizations for a sequence of realizable
patterns of sizes tending to infinity. I do not impose any
bound on the degrees or ramification of their number fields.
Put
\[
   N=\log\log n,\quad \delta_*=\exp(-6N),\quad
   T_v^*=T_v(\delta_*),\quad B=\mathbb E_{I\in\mathcal I} h(\lambda_I).
\]
By Theorems~\ref{thm:analyticangle} and \ref{thm:heightdesign},
for an absolute constant $\gamma>0$ and all sufficiently
large $n$,
\begin{equation}\label{eq:finalB}
            B\ge e^{\gamma N},\qquad B\gg H/(\log n)^2 .
\end{equation}
Indeed $G(n)=F(n)^{1/(M+1)}$ has
$\log G(n)/N\to 1/(8M+8)$, and $|\mathcal I|\gg n^2$.
At any place $\Delta_v(t)$ denotes the largest relative
mass of $B_v(i,t)$ over sites $i$.

\begin{theorem}\label{thm:sumtest}
Fix $0<\xi<\min(1/10,\gamma/16)$. For every sequence of integers $b\to\infty$, $b\le6N$,
one has
\begin{equation}\label{eq:sumtest}
            \sum_v w_v T_v(e^{-b-1})\le B\exp((1-\xi)b)\quad\text{eventually}.
\end{equation}
\end{theorem}
\begin{proof}
Write $T_v=T_v(e^{-b-1})$. Omit places with $T_v=0$.
The set left is finite, since for a fixed configuration
only finitely many primes have any pair of sites with positive
joint order after normalization. Discard the finite places
satisfying both
\[
                  T_v\le b e^{2\sqrt b},\qquad
                  p\le e^{(1+\xi)b}.
\]
Also discard infinite places satisfying the first inequality.
Their combined contribution to the sum is at most
\[
    b e^{2\sqrt b}(1+e^{(1+\xi)b})=o(B e^{(1-\xi)b}),
\]
since the sum of the weights over any one rational place is
one and $2\xi b\le 12\xi N<\gamma N$. I show that the
remaining sum is at most $B\exp(o(b))$. If this fails there
is a subsequence on which the remaining sum is at least
$B\exp(c_0 b)$ for a fixed $c_0>0$.

\paragraph{Choosing the two resolutions.}
For each remaining place the entire configuration at depth
$T_v/10000$ has a cover of size $\exp(O(b))$ by
Theorem~\ref{thm:logquant}, since $e^{-b-1}\ge L(n)^{-1/8}$.
At an infinite place a ball meets only boundedly many grid
cells of comparable width in the normalized coordinates.

Take $J=\lfloor b^{1/4}\rfloor$ successive depth intervals
with disjoint interiors
\[
 [u_j,t_j],\qquad t_1=T_v/10000,\quad
 u_j=t_j e^{-b^{1/4}},\qquad t_{j+1}=u_j .
\]
In the infinite case use the nested grids of
Section~\ref{sec:archtests}. One can translate all grids by
one vector so that \eqref{eq:archthird} holds uniformly
at every $u_j$. Indeed choose the translation uniformly in
a unit real cube. Each grid has dyadic width dividing one,
so for a fixed pair with coordinate gap at most $e^{-2u_j}$
the probability of different squares in that coordinate is
$O(e^{-u_j})$ by the boundary strips in the two real directions.
Average over sites and sum over both coordinates and $j$,
using $u_j\ge T_v e^{-\sqrt b}/10000$ and $T_v>b e^{2\sqrt b}$
at the remaining infinite places. The resulting bound is
$o(1)$, so a translation with this bound exists at each place.

In either case the entropy increases of the joint symbols
from $u_j$ to $t_j$ sum to $O(b)$, by nesting and the cover.
For each coordinate the probabilities that an independent
pair shares its symbol at $u_j$ but has different symbols
at $t_j$ sum to at most one. Minimize the sum of these two
probabilities and the corresponding entropy increase divided
by $b$. The interval chosen has this sum $O(1/J)$. Write
$u_v=u_j$, $s_v=10u_v$, $t_v=t_j$. Thus
\[
                 T_v\le e^{o(b)} u_v,\qquad s_v=o(t_v)
\]
uniformly, and \eqref{eq:testplateau} or
\eqref{eq:archfirst}--\eqref{eq:archthird} hold, respectively.

\paragraph{The alternative at finite places.}
If $T_v>b e^{2\sqrt b}$ then $s_v/b\to\infty$ uniformly
in this part. Otherwise $p>e^{(1+\xi)b}$. Choose for $a$
a site in a joint ball of mass at least $e^{-b-1}$ at
depth $T_v$. At any pin the edges to this ball have identical
products modulo depth $T_v$ and use at least
$(n e^{-b-1}-1)/3$ different positive lengths. Different
product classes from different pins use disjoint sets of
lengths. Thus
\[
        |\{Q((Z_x,W_x)-a):x\in P\}|_{10s_v}
             \le 4e^{b+1}\le p\exp(-\xi b/2),
\]
since $10s_v\le T_v$. This proves \eqref{eq:testsparsepin}
with no condition on the smallest positive order at the place.

\paragraph{Removing large classes and selecting records.}
For each fixed $\epsilon>0$ the finite places with a joint
class of mass at least $\epsilon$ at depth $u_v$ have total
$w_v T_v$ at most $e^{o(b)} A_\epsilon=o(B)e^{o(b)}$ by
Corollary~\ref{cor:fixedvanish}. Choose $\epsilon\downarrow0$
sufficiently slowly and discard these places, retaining
total $w_vT_v$ at least $\tfrac12 B\exp(c_0 b)$.
This provides the uniform small-atom hypothesis at finite
places. Every axis at the coarse depth is contained in an ordinary
coordinate residue and has mass at most $1-\eta$ by
Theorem~\ref{thm:place}.

Apply Corollary~\ref{cor:historyselection} at finite places
and Theorem~\ref{thm:archtests} at infinite ones. In each
case this gives a common site record $U$ with at most
$\exp(o(F(n)))$ values and $\sup_v H_\pi(M_v\mid U)=o(b)$.
Lemma~\ref{lem:historychord} at finite places and
Lemma~\ref{lem:archchord} at infinite places yield
\[
           \sum_{\rm retained} w_v t_v\le B\exp(o(b)),
\]
since $b=O(N)=o(F(n))$ and $B\to\infty$.
This contradicts the retained lower bound since
$T_v\le e^{o(b)} t_v$.
\end{proof}

\section{Completion of the argument}
\label{sec:finalstep}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Continue with the chosen realizations of the supposed
sequence. Apply the determinant estimate of
Theorem~\ref{thm:jointdeficit} and the comparison in
Corollary~\ref{cor:heavyiso} at $\eta=\delta_*=(\log n)^{-6}$.
These estimates were proved uniformly down to this mass.
I obtain
\[
   \mathbb E_{I\in\mathcal I}|h(\lambda_I)-T_I(\delta_*)|
        \ll 1+H/(\log n)^3 + N/(\log n)^6=o(B)
\]
by \eqref{eq:finalB}, since $B\to\infty$ and
$H/(B(\log n)^3)\ll 1/\log n$. In particular,
\begin{equation}\label{eq:finalmean}
  \mathbb E_{I\in\mathcal I} T_I(\delta_*)=B+o(B).
\end{equation}

For a fixed place and depth, the integrand defining
$T_I(\delta_*)$ can only be nonzero if the two leaves are
within joint distance $e^{-t}$ and $0<t\le T_v^*$.
Each first leaf has at most $n\Delta_v(t)$ choices of the
second, and each ordered base admits at most two apices.
Since $|\mathcal I|\gg n^2$,
\begin{equation}\label{eq:finalintegral}
  \mathbb E_I T_I(\delta_*)\ll
                   \sum_v w_v\int_0^{T_v^*}\Delta_v(t)\,dt .
\end{equation}

Take a large fixed integer $b_0$. The part of the sum with
$\Delta_v(t)\ge e^{-b_0}$ is at most $A_{e^{-b_0}}=o(B)$
by Corollary~\ref{cor:fixedvanish}. For the rest use the
integer indices $b_0\le b\le 6N$ and the ranges
\[
                 e^{-b-1}\le\Delta_v(t)\le e^{-b}.
\]
They suffice since at depth at most $T_v^*$ the largest
mass is at least $e^{-6N}$. The contribution of one such
range is at most
\[
           e^{-b}\sum_v w_v T_v(e^{-b-1})\le B e^{-\xi b}
\]
by Theorem~\ref{thm:sumtest}. This is uniform for all
sufficiently large $b_0$ and all sufficiently large $n$,
since otherwise a diagonal sequence with $b\to\infty$ would
violate that theorem. The sum of $e^{-\xi b}$ over the
integers $b\ge b_0$ tends to zero as $b_0\to\infty$.

Divide by $B$ and take first the upper limit in $n$ and
then $b_0\to\infty$. The right side of \eqref{eq:finalintegral}
is $o(B)$, contrary to \eqref{eq:finalmean}. An unbounded
set of realizable sizes would give the sequence just excluded.
\end{proof}

\clearpage
\appendix
\section{An interval estimate for the multiplicities}\label{app:stability}

\begin{proof}[Proof of Theorem~\ref{thm:interval}]
Suppose there is a sequence on which the maximum excess
\[
       E=\max_{1\le a\le b\le 2n}
               \big(\#\{d:a\le m_d\le b\}-(b-a+1)\big)_+
\]
is $o(n)$. The restriction $b\le2n$ loses nothing since every multiplicity is at most $3n/2$. I check the changes required to run the proof along this sequence. All asymptotic assertions apply to subsequences as well. At the step of choosing algebraic coordinates, the entire partition into distance classes is preserved, so $E$ is unchanged.

\paragraph{Basic counts and the apex marginal.}
Order the multiplicities with repetitions as $r_1\le\cdots\le r_D$, $D=D(P)$. I have $r_i\ge i-E$. Since $\sum r_i=\binom n2$, summing for $i>E$ gives $D\le n-1+E$. In particular all arguments using $O(n)$ labels or the three-choice bound are unchanged.

For a subset of $m$ pins let $J$ be the number of ordered isosceles triples with apex in this subset. A label with multiplicity $r$ occurs at no more than $\min(m,2r)$ of the pins. Use the nonnegative function
\[
                  f(r)=\big(\min(m,2r)-mr/n\big)_+
\]
on positive integers. It is zero for $r\ge n$, bounded above by $m$, and each of its strictly positive superlevel sets is an interval or empty. Integrating the interval bound over the levels yields
\[
                 \sum_d f(m_d)\le\sum_{r=1}^{n-1} f(r)+mE .
\]
Since $\sum_d m_d=\sum_{r=1}^{n-1}r$, adding back the linear term gives
\[
                 \sum_d\min(m,2m_d)\le\sum_{r=1}^{n-1}\min(m,2r)+mE .
\]
At a pin a label seen $k$ times gives $\binom k2\ge(k-1)_+$ unordered pairs of incident edges. Consequently
\[
 J/2\ge m(n-1)-\sum_d\min(m,2m_d)
       \ge\sum_{r=1}^{n-1}(m-2r)_+-mE
       \ge m^2/4-O(m)-mE .
\]
Thus $|\mathcal I|\gg n^2$ and every positive limiting mass of pins receives positive apex mass. These are the two lower bounds used in Sections~\ref{sec:overview} and~\ref{sec:complexcompact}.

\paragraph{The finite-place marginal gap.}
In Theorem~\ref{thm:place} at most $3b(t)+E$ labels have sum order at most $2t$, as they all touch the $b(t)$ outsiders. Likewise at most $3a_i(t)+E$ labels have sum order at most $t$. The same two pin arguments give
\[
               b(2t)\le 19 b(t)+6E,\qquad
               b(t)\le 10 a_i(t)+3E .
\]
For the second bound take a site having zero $i$-order to a member of the largest $i$-class, hence to every member. Outside at most $9a_i(t)+3E$ of these neighbors, the opposite order is above $t$. The first bound uses the two pins having zero order in the respective coordinates to the joint core. For $b(t)\le n/20$ every site belongs to at least one of the two marginal classes of the core, since $9b(t)+3E<n-b(t)$. The exterior arms are therefore disjoint as before.

If a marginal minority starts at $o(n)$, so does $b(0)$. At the last dyadic cutoff $T$ with $b(T)\le n/20$ I have $19b(T)+6E>n/20$. Hence both terminal minorities are $\gg n$. Up to this cutoff
\[
                  a_i(2t)+E\le190\big(a_i(t)+E\big).
\]
A change of the left-hand cumulative count requires an occupied depth on the corresponding terminal arm. The counts augmented by $E$ still start at $o(n)$ and end at $\gg n$, so both arms have unboundedly many occupied depths. The label count $D=O(n)$ and the swapped comparison argument give the same contradiction. This proves a fixed marginal gap along the sequence, uniformly over places.

\paragraph{Compactness and the height estimates.}
Any $o(n)$ multiplicity threshold accounts for only $o(n)$ labels. Conversely any $k\gg n$ distinct labels account for $\gg n^2$ edges, by summing $r_i\ge i-E$ up to $k$. This justifies the escaping-label and missing-label arguments of Sections~\ref{sec:complexcompact} and~\ref{sec:analyticfamily}. On restricting to a fixed positive population in the hierarchy arguments only $O(n)$ labels are needed, with no hypothesis on the new multiplicities. In Lemma~\ref{lem:minimum} the length of the maximal family of pins stays bounded since the union of their lists has size at most $D$. All the height and determinant arguments thus apply.

\paragraph{The three bounds using sums of small multiplicities.}
Take $t$ integral, rounding any real upper cutoff down. For a subcollection of $k$ labels of multiplicity at most $t\le 2n$, its total multiplicity is at most
\[
              \sum_{j=1}^t\min(k,t-j+1+E)
       \ \le\ \sum_{j=1}^t\min(k,t-j+1)+o(n^2).
\]
Indeed count its labels of multiplicity at least $j$ and apply the interval assumption. Thus the bound $t(t+1)/2$ still holds up to $o(n^2)$, and for $k\le t$ one has the sharper $kt-k(k-1)/2+o(n^2)$. Exceptional subcollections of $o(n)$ labels always cost $o(n^2)$ edges.
\begin{itemize}
\item In Theorem~\ref{thm:crossiso} the first estimate gives at most $m^2/2+o(n^2)$ active edges after sending the tolerance to zero, with $m$ the matching size. The sharper estimate gives the same lower bound $n/2-o(n)$ on the number of active labels in the equality case. Then at most $n/2+o(n)$ other labels remain, as required by the incidence count at the end of that proof.
\item In the binary case of Theorem~\ref{thm:rescompact} the upper bound $\xi+(a/2+2\xi)^2/2$ on the limiting normalized visible edge count follows from the first estimate. The earlier limiting measure of labels now has mass at most one, sufficient for the same domination and conditioning arguments.
\item In the two-axis argument of Theorem~\ref{thm:axisdeep}, also used at infinite places, the bound $ab\le (b+\epsilon)^2/2+o(1)$ is unchanged by the first estimate.
\end{itemize}

\paragraph{Other uses of the label count.}
For Lemma~\ref{lem:seprank} one may divide the number of labels giving a difference by $2n$ instead of $n$ and use $6$ in place of $3$ in the frequency estimates. The cross comparison lower bound changes by at most a factor of two, absorbed in the absolute constant. In the list counts of Theorems~\ref{thm:deepcriterion} and~\ref{thm:sumtest}, a population of size $p n\to\infty$ gives at most $3D/(pn-1)\le 4/p$ lists for large $n$, as before. In the proof of Theorem~\ref{thm:axisdeep}, I obtain $I(i;D_{\rm true})\le\log 3+o(1)$, and the distance entropy bound in Lemma~\ref{lem:wordgk} is at most $\log n+o(1)$, using $D+1\le n+o(n)$. These changes preserve all conclusions. The uniform powers of $L(n)$ and $\log n$ are unaffected.

Consequently the argument in Section~\ref{sec:finalstep} again yields a contradiction. This proves the asserted interval bound. In that interval at most $b-a+1$ different multiplicities occur, proving the last assertion as well.
\end{proof}

\section*{Acknowledgments}

The author thanks Prof.~Eyvindur Palsson for his helpful suggestions.The author thanks Yuda Chen for his discussions and assistance provided to me regarding the relevant work. 
OpenAI's GPT-6.3 Astra Ultra model assisted in the search for the constructions
presented in this paper.

\bibliographystyle{plain}
\bibliography{Crescent_nonexistence}

\end{document}